\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Ig}{Ig}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Char}{char}
\DeclareMathOperator{\gon}{gon}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Alt}{Alt}
\setlist{nosep,leftmargin=*}
\newenvironment{romanlist}{\begin{enumerate}}{\end{enumerate}}
\newenvironment{alphlist}{\begin{enumerate}}{\end{enumerate}}
\newenvironment{arabiclist}{\begin{enumerate}}{\end{enumerate}}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Deciding finiteness of point classes of curve correspondences},pdfauthor={Axiom Math}}
\title{Deciding finiteness of point classes of curve correspondences}
\author{Axiom Math}
\subjclass[2020]{Primary 14H37, 14H30; Secondary 03D80, 12E05, 14Q05, 20B25}
\keywords{Curve correspondences, equivalence classes of points, common composites, intersections of function fields, decidability}
\date{}
\begin{document}
\begin{abstract}
We prove that one can decide whether the equivalence classes of points generated by finitely many separable correspondences between projective curves have uniformly bounded size, when the equations of the curves and maps are given in a common presentation of a finitely generated field. When the sizes are bounded, the classes in each connected component are the fibres of finite separable maps to a single curve, and these maps can be computed. As a consequence one can compute the intersection of the function fields pulled back by finitely many maps out of a curve, and the least degree of a common polynomial composite is bounded in terms of the characteristic and the degrees alone. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Two nonconstant functions on a curve may have a common composite, that is, a nonconstant function that factors through both. Such a function is constant on the fibres of both maps, so it takes the same value at any two points joined by a chain of fibres. The existence of a common composite therefore bounds, uniformly, the size of the sets swept out by these chains. The converse leads to a question about finite correspondences. How can one decide, from equations for the maps, whether chains of arbitrary length produce only boundedly many points?

Even on the projective line the answer depends on the arithmetic of the coefficients. Identify $x$ with $ux$ for a nonzero scalar $u$. The points $0$ and $\infty$ have singleton classes, and the class of any other point $x$ is $x\langle u\rangle$. For $u=2$ over $\overline{\mathbb Q}$ the class of a generic point is infinite. Over an algebraic closure of a finite field every nonzero scalar has finite order, but the orders are unbounded as $u$ varies. In higher genus a finite group of automorphisms gives classes of size equal to the order of the group, so a bound for classes must account for the large automorphism groups that occur in positive characteristic.

We prove that finiteness is decidable when the curves and maps are given in a common presentation of a finitely generated field, and that it is undecidable from weaker information about the coefficients. In the finite case we compute the classes as the fibres of a single map. Applying the decision to the fibres of finitely many maps out of one curve, we compute the intersection of the pulled-back function fields and bound the degree of common polynomial composites in terms of the characteristic and the degrees alone.

\subsection{The decision theorem}\label{sec:intro-decision}

Let $F_{\rm pr}$ be the prime field, of characteristic $\chi=0$ or a specified prime $p$. The input names a finite algebraically independent tuple $\mathbf t$ (possibly empty) and gives a basis, unit and multiplication table for a finite field extension $K/F_{\rm pr}(\mathbf t)$, with entries rational functions in $\mathbf t$. A tower with these data reduces to this case by expanding bases. We assume valid input, in particular that the table defines a field. Degrees over $F_{\rm pr}(\mathbf t)$ are total degrees. Put $k=\overline K$.

A \emph{diagram} consists of finitely many labelled smooth projective geometrically integral curves $C_i$ and finitely many spans
\[
 C_i\xleftarrow{\ a_e\ }D_e\xrightarrow{\ b_e\ }C_j
\]
of such curves, with both legs finite, nonconstant and separable, together with finitely many specified pairs of geometric points, the \emph{extra pairs}. The diagram is \emph{jointly presented} if the equations of the curves, charts for the morphisms and the coordinates of the points in the extra pairs are all given in the presentation of $K$, or with embeddings into one displayed finite extension of $K$, which we then absorb into $K$. Abstractly isomorphic fields without specified placements do not suffice. Over $\mathbb Q$, for instance, the reflections $x\mapsto a-x$ and $x\mapsto b-x$ with $a^2=b^2=2$ generate a group of order two if $a=b$, and an infinite group containing the translation $x\mapsto x+2a$ if $a=-b$.

Over every algebraically closed field $\Omega\supseteq k$ we form the disjoint union of the sets $C_i(\Omega)$, keeping separate copies even when two labelled curves coincide. We join $a_e(w)$ to $b_e(w)$ for every $w\in D_e(\Omega)$ and join the two points of each extra pair. A \emph{class} is a connected component of the resulting undirected graph. The diagram is \emph{finite} if one integer bounds the sizes of all classes over all $\Omega$. In particular the bound applies to the class of a geometric generic point, so finiteness is a stronger condition than finiteness of the individual classes of points over the algebraic closure of a finite field. The diagram is \emph{pure} if it has no extra pairs, and a \emph{block} is a connected component of the graph on the labels with one edge for each span.

\begin{theorem}\label{thm:decision}
There is an algorithm that decides finiteness for every jointly presented diagram. When the diagram is finite, the algorithm returns a uniform integer bound on the class sizes and chart equations for the full reduced relation on each pair of labels. The equations are over a jointly embedded finite extension and describe the geometric relation with its reduced structure. For a finite pure block the algorithm also constructs finite separable maps to a common smooth projective curve whose geometric fibres are exactly the classes. The input consists solely of the presented diagram. In particular, it need not include ramification data, a quotient, a group or a bound on the length of paths.
\end{theorem}

The extra pairs matter for the equations of the relation even though they do not affect finiteness. An extra pair can merge two special classes while leaving every generic class unchanged.

The joint presentation cannot be replaced by weaker information about the coefficients. We consider two models of computation over an algebraically closed field.

\begin{proposition}\label{prop:obstructions}
In every characteristic $\chi$, finiteness is undecidable in each of the following models, already for the relation $x\sim ux$ on the projective line, that is, for one smooth projective target and one arrow of bidegree $(1,1)$. This holds even if the question is only whether each class is finite, or only whether the class of a specified point is finite.
\begin{romanlist}
\item\label{item:opaque} Field elements are opaque, and the only operations are copying, field arithmetic, equality and first-order ring truth tests with parameters. No terminating algorithm of this kind decides finiteness on an algebraically closed field of characteristic $\chi$ containing an element transcendental over the field generated by finitely many named constants. In particular no such algorithm works on any one algebraically closed field of infinite transcendence degree, with any finite list of named constants.
\item\label{item:codes} For one fixed computable presentation of an algebraically closed field of characteristic $\chi$, no Turing algorithm decides finiteness, even with access to the codes of the coefficients and with computable witness search for first-order formulas. There is a computable sequence of inputs whose affirmative indices form exactly the diagonal halting set.
\end{romanlist}
\end{proposition}

In contrast, in fixed characteristic, arithmetic and equality on opaque elements suffice for the decision and the integer bound once a finite algebraically independent tuple is named and the coefficients are promised to be algebraic over the field it generates over the prime field. In particular one may name a finite transcendence basis of the ambient field. We prove this in Corollary~\ref{cor:named-basis} by searching for a joint presentation.

\subsection{Common functions}\label{sec:intro-common}

For maps out of a common source we allow inseparability. Removing the inseparable part of a map leaves its geometric fibres unchanged, so class sizes measure only separable degrees. Let $K$ be any field and let $X,D_1,\dots,D_s$, with $s\ge1$, be smooth projective geometrically integral curves over $K$, with nonconstant maps $f_i:X\to D_i$. Put
\[
 E\coloneqq K(X),\quad F_i\coloneqq f_i^*K(D_i),\quad F\coloneqq\bigcap_i F_i,\quad
 P_i\coloneqq[E:F_i]_{\rm insep},\quad P\coloneqq\max_i P_i,\quad k\coloneqq\overline K.
\]
For a subfield $L\subseteq k(X)$ we write $L^P$ for its subfield of $P$-th powers, and $kF$ is the compositum of $k$ and $F$ in $k(X)$. In characteristic zero all $P_i=1$. A step on $X_k$ joins two geometric points with the same image under some $f_i$, and the classes are the equivalence classes so generated. The \emph{generic class} is the class of a geometric generic point, over an algebraically closed field containing $k(X)$.

\begin{theorem}\label{thm:common-field}
For every field $K$, the intersection $F$ is larger than $K$ if and only if the generic class is finite. Suppose this class has size $n$. Then every class has size at most $n$, and there is a finite separable map $q:X_k\to Q$ whose fibres on geometric points are precisely the classes. Moreover,
\begin{equation}\label{eq:indices}
 kF=(q^*k(Q))^P,\qquad [E:F]_{\rm sep}=n,\qquad [E:F]_{\rm insep}=P.
\end{equation}
The intersection commutes with extension of constants, where each field after extension is generated together with the new constants. For jointly presented inputs there is a search that finds a nonconstant common function whenever one exists. Given such a function one can compute the entire intersection and its inclusions. If some $F_i$ is given as a rational field, one can also compute a rational generator of $F$.
\end{theorem}

Theorem~\ref{thm:decision} decides whether a nonconstant common function exists, so the search becomes a total algorithm. Theorem~\ref{thm:computing-field} returns $K$ when $F=K$, and otherwise the indices in \eqref{eq:indices}, an element $u\in F$ transcendental over $K$, a finite extension table for $F/K(u)$ and the inclusions. For polynomials the point at infinity is a singleton fibre of every map. Using this singleton fibre we remove the dependence of the degree bound on the field of definition. In the following corollary $X$ and the $D_i$ are the projective line, so that $F_i=K(f_i)$, and $n$ and $P$ are as in Theorem~\ref{thm:common-field}.

\begin{corollary}\label{cor:polynomial}
For any field $K$ and nonconstant $f_i\in K[x]$, either $F=K$ and $\bigcap_i K[f_i]=K$, or, with $d_*=nP$, there is a unique monic $\gamma$ of degree $d_*$ with $\gamma(0)=0$ in the common polynomial algebra, and
\[
 F=K(\gamma),\qquad \bigcap_i K[f_i]=K[\gamma].
\]
For each fixed characteristic and input degrees there is an effective uniform bound for $d_*$. A total test and construction need only the characteristic, arithmetic and equality in $K$.
\end{corollary}

The bound comes from a field-independent bound for the class size when some point is the whole of its fibre under every map, in positive characteristic (Theorem~\ref{thm:singleton}), and, in characteristic zero, from the cyclicity of inertia groups. Once the degree is bounded, comparison of coefficients gives a finite list of linear systems.

\subsection{Two coordinates}\label{sec:intro-coordinates}

On a plane curve the classes generated by the two projections are orbits of pairs under changes of one coordinate at a time. Let $C$ be algebraically closed of characteristic zero, let $K_0\subseteq C$ be a presented field, and let $\Psi\in K_0[X,Y]$ be absolutely irreducible and involve both variables. Let $Z$ be the normalization of the closure of $\{\Psi=0\}$ in $\mathbb P^1\times\mathbb P^1$, with coordinate maps $x,y$ and their different divisors $\Diff(x),\Diff(y)$, and let $F\coloneqq C(x)\cap C(y)\subseteq C(Z)$ be their common field in the sense of Theorem~\ref{thm:common-field}.

\begin{theorem}\label{thm:pair-orbits}
On the biprojective curve, pair orbits are generated by agreeing in either coordinate. If $F\ne C$, the exact maximum pair-orbit size is $n=[C(Z):F]$. If $F=C$, the \emph{number} of finite pair orbits is at most
\[
 1+\deg\Diff(x)+\deg\Diff(y).
\]
In particular this count holds without normality of the embedded curve.
\end{theorem}

In the first case Theorem~\ref{thm:separation} computes, for jointly presented coefficients, a generator of $F$ in both coordinates and a nonzero near-separated multiple of $\Psi$ of least degree, that is, a multiple of the form $a(X)d(Y)-b(X)c(Y)$. In the second case we count the finite orbits rather than the points in them.

For walks in the plane the relevant curve is a generic level curve of a Laurent polynomial, whose geometric components we keep separately.

\begin{theorem}\label{thm:walks}
Let $\Phi(X,Y)$ be a Laurent polynomial depending on both variables, with finite support and with weights in a presented field $K_0$ given with an embedding $K_0\subseteq\mathbb C$. For $x,y$ algebraically independent over $\mathbb C$, put $\lambda=\Phi(x,y)$. In an algebraic closure of $\mathbb C(x,y)$ let $\mathcal O$ consist of the pairs reachable from $(x,y)$ by preserving the level and one coordinate at each step.

There is an algorithm to decide whether $\mathcal O$ is finite. In the finite case it returns the entire pair graph, its size and its diameter. It also returns a generator of $\mathbb C(\lambda)(x)\cap\mathbb C(\lambda)(y)$ in both coordinates. The index of this field in $\mathbb C(x,y)$ is $|\mathcal O|$. In the infinite case the intersection is $\mathbb C(\lambda)$.
\end{theorem}

Corollary~\ref{cor:walk-diameter} bounds the diameter of a finite orbit in terms of the support and the arithmetic degree of the weights. For positive algebraic weights the support alone does not suffice.

\subsection{Method of proof}\label{sec:intro-method}

The difficulty in deciding finiteness is to certify a negative answer. Stabilization of the relations given by paths of bounded length certifies a positive answer, but an increasing sequence of such relations gives no stopping time. We therefore assume finiteness and seek a bound for the size of the generic class that depends only on the input. Once such a bound is known, a single test at a radius determined by the bound decides finiteness.

In the normal closure of the separable map whose fibres are the classes, the generic class is the set of embeddings of the source field, and a path is a sequence of embeddings. The fields generated by adjacent embeddings are the fields of the normalized move images, so their differents are computable from the input. The Galois group acts transitively on the resulting graph, of bounded valency, and the arithmetic symmetries that fix the initial embedding act on it by graph automorphisms fixing a vertex. We pass to a quotient graph on which a normal power of a simple group has few orbits. By comparing differents along paths we retain the original class size in the genus inequality even though the quotient graph may be much smaller.

The quotient graph is useful for three reasons. First, its vertex stabilizer can be estimated from the valency and the action of the normal power of a simple group, independently of the number of factors. Second, the arithmetic symmetries fixing the marked vertex bound the order of the acting group when the quotient curve has genus zero or one. Third, when the simple group is classical of large rank or alternating of large degree, a subgroup supported on few coordinates has a large centralizer, and the corresponding quotient curve gives a lower bound for the normalized genus. In the remaining cases the vertex stabilizer is bounded, hence so is the genus of the quotient curve, and an explicit bound for automorphism groups of curves of bounded genus at least two bounds the order of the group.

For the obstructions we follow a terminating computation on a transcendental coefficient. It uses finitely many tests, and a root of unity gives the same answers. For a fixed computable field we construct the field so that the orders of a computable sequence of elements encode the halting problem.

\subsection{Relation to previous work}\label{sec:intro-previous}

For separable self-correspondences Bellaïche \cite[Theorem~2.2.1]{Be} relates uniform finiteness to the existence of a nonconstant invariant rational function. Our question is how to terminate the search when no such function exists. In the coefficient problem the distinction between abstract fields and computable presentations is already important for roots of unity, as in Stoltenberg-Hansen and Tucker \cite{ST}. For pairs of polynomials Beals, Wetherell and Zieve \cite[Theorems~2.1, 3.1 and~4.1]{BWZ} establish descent and describe common composites. Corollary~\ref{cor:polynomial} answers their boundedness question for a fixed characteristic \cite[\S4]{BWZ}. For two presented complex algebraic maps whose pullback fields generate the source field, the indices in Theorem~\ref{thm:common-field} also decide the two intersection tests of Pakovich \cite[\S1]{P}.

The computation of near-separated multiples described after Theorem~\ref{thm:pair-orbits} solves the separation problems of Buchacher \cite[\S3]{B1}, and Theorem~\ref{thm:pair-orbits} proves the finite-orbit conjecture \cite[\S6, Conjecture~2]{B2}. Theorem~\ref{thm:pair-orbits} applies without normality of the embedded curve, in contrast to the setting of \cite[Theorems~1--2]{B3}. For walks, Bostan, Bousquet-Mélou and Melczer \cite[Proposition~3.6]{BBM} give a search that terminates for finite orbits in their setting, and Bonnet and Hardouin \cite[\S\S3--4]{BH} relate finite orbits to common fields and recover generators from a finite orbit. Theorem~\ref{thm:walks} supplies the decision for jointly presented weights.

\subsection{Organization and conventions}\label{sec:intro-organization}

Section~\ref{sec:paths} studies the relations given by paths of bounded length, reduces a diagram to correspondences on a single curve, and constructs the faithful group actions used later. Sections~\ref{sec:low-genus}, \ref{sec:stabilizers} and~\ref{sec:large-factors} prove the three group estimates, namely an order bound in genus zero and one under marked arithmetic symmetries, a bound for vertex stabilizers of normal powers of a simple group, and a genus bound for large classical and alternating factors. Section~\ref{sec:decision} combines them into a bound conditional on finiteness and proves Theorem~\ref{thm:decision}, and Section~\ref{sec:obstructions} proves Proposition~\ref{prop:obstructions}. Section~\ref{sec:common-fields} treats common fields and proves Theorem~\ref{thm:common-field}. Section~\ref{sec:stopping-composites} gives two stopping tests that avoid the general wild estimates and proves Corollary~\ref{cor:polynomial}, and Section~\ref{sec:two-coordinates} proves Theorems~\ref{thm:pair-orbits} and~\ref{thm:walks}.

Geometric points are taken over arbitrary algebraically closed extensions unless a field is specified.

\section{Path relations on curves}\label{sec:paths}

This section reduces the finiteness of a diagram to a test on balls of bounded radius and, in the finite case, replaces the generic class by a graph with a faithful group action on a curve.

Throughout, $K$ is finitely generated over $F_{\rm pr}$, $k=\overline K$, and the curves $C_i$ and the parameter curves $D_e$ of the arrows $C_i\xleftarrow{a_e}D_e\xrightarrow{b_e}C_j$ are smooth projective integral $k$-curves, with both legs of each arrow finite, nonconstant and separable. The arrows include reversals and identities. Over every algebraically closed $\Omega/k$, geometric points are tagged by their components. Extra pairs are omitted until explicitly reinserted. If the relation is intended on a singular model of a vertex, the branches over each point of that model must also be identified. We include these finitely many identifications on the normalization and then project. Normalizing a parameter curve loses no geometric endpoint pair, by surjectivity.

Two bounds have different roles. An \emph{affirmative bound} $N$ says that if the input is finite then all its classes have size at most $N$. Such a bound suffices for the decision in Proposition~\ref{prop:radius-test}. A \emph{low-genus order threshold} $T$, specified in Proposition~\ref{prop:crossing}, is used only for a genus conclusion about a quotient in the finite case. The constructions below assume no numerical estimates. These are supplied by Section~\ref{sec:low-genus}, which bounds the order of groups acting on curves of genus at most one with marked arithmetic symmetries, and by Proposition~\ref{prop:affirmative-bound}, which gives a class bound valid whenever the input is finite.

We use the correspondence between curves and function fields \cite[I, Theorem~6.9 and Corollary~6.12, and II, Proposition~6.8]{H}. Function fields of one variable over an algebraically closed field have smooth projective models, inclusions give unique nonconstant maps in the reverse direction, and such maps of smooth projective curves are finite and surjective. In particular a dominant map from a smooth projective curve to a projective integral curve lifts uniquely to the smooth model of the target, by the induced field map, equality at the generic point and separatedness. All curve fields below are finitely generated of transcendence degree one over $k$. For intermediate fields of finite index we use finiteness over the field generated by any transcendental element.

\subsection{Elimination}\label{sec:elimination}

We use the following elementary elimination to make all chart tests effective.

\begin{lemma}\label{lem:elimination}
Over algebraically closed fields a first-order ring formula is effectively equivalent to a Boolean combination of polynomial equalities in its free variables, parameters treated as variables. If $\Omega$ is algebraically closed and $F_{\rm par}\subset\Omega$, a formula in one variable with parameters in $F_{\rm par}$ that is true at an element transcendental over $F_{\rm par}$ is true outside a finite subset of $\Omega$.
\end{lemma}

\begin{proof}
Eliminate one existential variable $\theta$ at a time, using negation for universals and disjunctive normal form. A conjunction asks for a common zero of polynomials $g_i(\theta)$ with $\varpi(\theta)\ne0$, where $\varpi$ is the product of the inequation polynomials (the empty product is $1$). Branch on coefficient equalities to establish the actual degrees, including the zero-polynomial cases. If all $g_i$ vanish identically, the criterion is that $\varpi$ does not, since the field is infinite. Otherwise compute the monic greatest common divisor $g_0$ of the nonzero $g_i$ by Euclidean division, branching again on the degrees of remainders. All divisions are by known nonzero leading coefficients, so clearing denominators gives polynomial tests, and the tree is finite by degree decrease. A constant $g_0$ gives no solution. If $\deg g_0>0$, the criterion is
\[
 g_0\nmid \varpi^{\deg g_0}.
\]
Indeed, all roots of $g_0$ are roots of $\varpi$ exactly when $g_0\mid\varpi^{\deg g_0}$, since every multiplicity in $g_0$ is at most $\deg g_0$. The divisibility is tested by division. This eliminates $\theta$. Finally, in one free variable every nonzero polynomial over $F_{\rm par}$ in the output is nonzero at the transcendental element and vanishes at only finitely many points, while identically zero polynomials impose no exceptions.
\end{proof}

\subsection{From generic paths to a bounded-radius decision}\label{sec:bounded-radius}

For a fixed path length the possible endpoints form a closed relation, and separability allows us to count its generic points without multiplicities.

\begin{lemma}\label{lem:path-spaces}
For a fixed composable word of arrows from $C_i$ to $C_j$, the path space, the iterated fibre product of the parameter curves along the word, is finite flat over both ends and generically étale over each. Its reduced endpoint image in $C_i\times C_j$ is closed, finite flat and generically étale over each end, and so is the reduced union of the images of finitely many such words. Its geometric points are exactly the endpoint pairs of paths. Every special path is a specialization of a generic path, allowing extension of the valuation, and the reduced image is determined by the geometric generic endpoint set. Over any start the number of distinct endpoints is at most the generic number for that pair of components.
\end{lemma}

\begin{proof}
Over a smooth curve a finite dominant map from an integral curve is flat. At each closed point the finite module is torsion-free over a discrete valuation ring, hence free. For a word, append each parameter curve by base change of its first leg. Finite locally free maps are preserved by base change and composition, by tensoring a local basis and composing local trivializations. Reverse the word for the other end. A point over the generic start maps at each stage to a generic intermediate point, since closed points have finite inverse images under the finite legs. Hence each successive generic algebra arises by base change of a finite separable field extension, so it is a product of finite separable fields over the preceding ones. The empty word gives the diagonal.

Over an affine start the path algebra injects into its generic algebra by flatness. It is therefore reduced, with every component dominant. The kernels of the projections to the finitely many generic field factors intersect in zero, so every minimal prime is one of them. A special point lies on such a component, and a branch above it on the smooth model gives the asserted specialization. This applies also after extension of the algebraically closed constants.

For the image, take the disjoint union of the path spaces in question. Near a closed start all its endpoints lie in one affine chart of $C_j$, given by a hyperplane missing the finite fibre in a projective embedding. Shrink the start to an affine neighbourhood avoiding the image of the excluded locus, which is closed since the path space is finite over the start. On these affines the image algebra is the subalgebra of the finite path algebra generated over the start by the endpoint coordinates. It is finite as a submodule over a Noetherian ring, torsion-free, and reduced. The path algebra is finite integral over it, so the map onto the image is surjective, also on geometric points by base change and algebraic closedness. Locally over the start the image is closed in $C_i\times C_j$. The graph of a map from a finite scheme over the start to the separated curve $C_j$ is closed in their product, and the projection from that product to $C_i\times C_j$ is finite. This proves closedness, finiteness and flatness, and reversing the words gives the other end. The generic image algebra is geometrically reduced, as it injects after scalar extension into the split path algebra, hence finite étale. A flat closed subscheme over an integral curve is the scheme-theoretic closure of its generic fibre, as its local rings inject into their localizations at the generic base point, and the generic fibre is determined by its distinct geometric points. Finally, a finite locally free algebra of constant rank has geometric fibres of length equal to that rank, so at most that many distinct points, with equality on the geometric generic fibre.
\end{proof}

\begin{lemma}\label{lem:stabilization}
Without extra pairs, let $R_r$ be the reduced union of the endpoint images of all words of length at most $r$, the diagonals included. The following are equivalent.
\begin{romanlist}
\item The diagram is finite.
\item The geometric generic class on each starting component is finite.
\item For some $r$ the geometric generic lists \textup(of tagged points within distance $r$\textup) at radii $r$ and $r+1$ agree on all components.
\item The full relation is a reduced closed correspondence finite over both sides.
\end{romanlist} In the finite case the maximum class size on each starting component is its geometric generic size.
\end{lemma}

\begin{proof}
A finite generic class is exhausted at a finite radius by choosing one path to each member, and we take the maximum of these radii over the finitely many components. If the generic lists at radii $r$ and $r+1$ agree, Lemma~\ref{lem:path-spaces} gives $R_r=R_{r+1}$ everywhere, and appending one arrow, identities allowed, proves stationarity by induction. The resulting finite correspondence has the asserted fibre bound by Lemma~\ref{lem:path-spaces}, summed over the tagged ends. In general a finite correspondence has uniformly bounded fibre cardinalities, by bounding the numbers of module generators on a finite affine cover. Uniform bounds include the geometric generic points by definition.
\end{proof}

The lists are sets of points, not the fields they generate. In characteristic zero the translates $x+j$, $j\in\mathbb Z$, on the affine line generate only $k(x)$ but are all distinct.

\begin{proposition}\label{prop:radius-test}
Let the input be a finite presentation of $K$ \textup(for instance a basis and multiplication table of a finite extension of $F_{\rm pr}(\mathbf t)$\textup), finite equations and maps for a diagram over one jointly embedded finite extension, extra pairs allowed, and $N\in\mathbb Z_{\ge1}$. There is a terminating test with two unconditional outputs. The first is \emph{finite, bound $N$}, with equations for the entire reduced relation as a closed set with its reduced structure. The second is \emph{bound $N$ violated}, meaning that some geometric ball of radius $N$ (the tagged points joined to a start by at most $N$ edges) has at least $N+1$ members. If $N$ is an affirmative bound, the second output means that the diagram is not finite. Without extra pairs it suffices that $N$ bound the geometric generic sizes in the finite case, and the test may use generic lists alone. It requires no quotient, ramification, threshold or monodromy data.
\end{proposition}

\begin{proof}
Compute a formula for $R_N$ as the finite disjunction of word formulas, quantifying existentially over their lifts and intermediate points. Images through extra pairs are closed too, since a word through a fixed pair has only finitely many endpoint choices in either direction. Test for a start with $N+1$ pairwise distinct tagged endpoints satisfying this formula. All tests use finitely many affine charts, with inequations or inverse variables, and are effective by Lemma~\ref{lem:elimination}, treating coefficients as parameters and evaluating the resulting equalities in the presentation. In particular, existence over any algebraically closed extension is equivalent to existence over $k$. To output equations, enumerate finite lists of equations on the charts and test equality of their zero sets with the formula in the same way. This terminates by closedness and finite generation, allowing finite coefficient extensions as in item~\ref{item:tables} below. The equations specify the radical of the ideal they generate, not path multiplicities.

Until a ball fills its class, the next radius adds at least one vertex, the endpoint of the first edge leaving the ball on a path. Starting from one vertex, a class with more than $N$ members therefore exhibits $N+1$ of them by radius $N$. Without a witness all classes have at most $N$ members and $R_N$ exhausts each. A witness alone does not exclude finiteness (on $\mathbb P^1$ take multiplication by a root of unity of order larger than $N$ and prime to the characteristic). In the pure case Lemma~\ref{lem:path-spaces} bounds every ball of radius $N$ by the corresponding geometric generic size, computable as the sum of the reduced generic degrees.
\end{proof}

Two searches provide the auxiliary field extensions and smooth models used for paths and for the reduction to one curve.

\begin{alphlist}
\item\label{item:tables} Finite coefficient extensions can be searched without a black-box algebraic closure. In characteristic $p$ enumerate simple finite separable extensions of $F_{\rm pr}(\mathbf t^{1/p^r})$, $r\ge0$, and in characteristic zero only $r=0$. Enumerate also embeddings of the input table over $F_{\rm pr}(\mathbf t)$ into these fields, checking multiplication and unit. A unital map of fields is injective. Every finite tuple of algebraic coefficients occurs with the input up to embedding. After raising to a common $p^r$-th power its entries are separable over $F_{\rm pr}(\mathbf t)$ (remove the inseparable powers in their minimal polynomials), so the entries are separable over $F_{\rm pr}(\mathbf t^{1/p^r})$, and the primitive element theorem applies to the finite separable extension they generate. Equivalently, a generic linear combination distinguishes its finitely many embeddings over an infinite base, and over a finite base the multiplicative group is cyclic. The total degree of the displayed field over $F_{\rm pr}(\mathbf t)$ is the degree of the separable polynomial times $p^{r\#\mathbf t}$ in positive characteristic. Irreducibility of the defining polynomial is decidable by clearing denominators, removing content and Gauss's lemma. Over a finite prime field enumerate factors of bounded partial degrees. Over $\mathbb Q$ take primitive integral polynomials and substitute successive powers of one variable with exponents $1,\xi,\xi^2,\ldots$, where $\xi$ exceeds all partial degrees. Possible integral factors satisfy the same partial degree bounds, so they can be recovered from the finitely many univariate integral divisors by decoding and testing. They can be enumerated by interpolation at one more than the degree many integers avoiding zeros, trying all integer divisors of the values. These searches and tests can be interleaved. Two embeddings of a fixed input into an algebraic closure differ by an automorphism over $F_{\rm pr}(\mathbf t)$, so the tests do not depend on these choices.
\item\label{item:models} To use a reduced image from Lemma~\ref{lem:path-spaces} in another path it suffices to keep its equations. If distinct normalized component maps are wanted, the following exhaustive certificate search works. Enumerate finite lists of smooth projective integral curves with maps to the product whose images are pairwise distinct and cover exactly the computed set, each map having a rational inverse on a nonempty open subset of its image. Use projective equations, regular coordinate formulas on finite open covers and rational formulas for the inverses, and check compositions on nonempty opens, not merely generic injectivity on points. These tests, including equality of image sets, are first-order by charts. To certify a smooth integral source in $\mathbb P^u$, require a cover by affine principal opens on which the equations cut out locally the same set as $u-1$ polynomials with Jacobian of rank $u-1$ everywhere there. Also require a nonempty open subset isomorphic by specified formulas to a nonempty open subset of an irreducible affine plane curve, with complement of specified finite size at most. Absolute irreducibility of a plane polynomial is tested by excluding a factorization of bounded degrees over $k$. The local Jacobian condition gives smoothness of pure dimension one (the independent equations extend to formal local coordinates by recursively inverting their invertible linear part), and the cofinite integral open subset then gives irreducibility. Conversely, smooth embedded curves admit such local equations. To see this, choose independent conormals at the point. Their common zero germ is a smooth curve, and its closed curve subgerm of dimension one must be the whole germ. Shrink and take a finite cover. The plane open subset exists by taking a separating parameter and a primitive element of the function field and restricting the birational formulas. A separating parameter exists already by projection to a smooth vertex curve with a local uniformizer as rational parameter. A uniformizer has nonzero differential, hence is separating on a smooth curve over a perfect field. Equivalently, the generic sequence of differentials gives zero relative differentials for that finite field extension. So smooth projective models of the image components with their two maps supply certificates. Conversely, the verified maps have closed integral curve images by projectivity and nonconstancy, hence give exactly the components and their smooth models. Require nonconstancy of both legs, and enumerate all the finite data by the search in item~\ref{item:tables}. In this separable situation projection degrees can also be found by testing successive fibre-cardinality thresholds until the first failure, by Lemma~\ref{lem:path-spaces} or its finite flat proof for a single leg.
\end{alphlist}

\subsection{A single root and a smooth class curve}\label{sec:root}

We now express all paths in a connected block by paths returning to one chosen curve.

\begin{lemma}\label{lem:root}
In each pure block choose a vertex $X$, the \emph{root}. One can compute a symmetric list of arrows on $X$, the \emph{moves} on $X$, with finite separable legs whose classes are exactly the intersections of the old classes with $X$. Every old class in the block meets $X$. If the new classes have size at most $N_X$, then
\[
 N_X\sum_i \deg_1 \mathcal T_i
\]
bounds the classes of the block, where $\mathcal T_i$ is the full reduced endpoint image of a chosen word from $X$ to $C_i$, $\mathcal T_X$ is the diagonal, and degrees are over $X$. After reinsertion of $s$ extra pairs, the maximum of the block bounds times $2s+1$ suffices.
\end{lemma}

\begin{proof}
The $\mathcal T_i$ are surjective over both ends, since any geometric start can be continued along the word, and likewise backwards. For every old oriented arrow $e$ from $C_i$ to $C_j$, identities included, use the endpoint image of
\[
 \mathcal T_i,\quad e,\quad \mathcal T_j^{-1}.
\]
This is also the image of the concatenated original word, since each occurrence can be lifted independently with the prescribed endpoints. Lemma~\ref{lem:path-spaces} gives finite generically separable projections, also on the smooth models of the components. Keep distinct images, with reverses, omitting the diagonal if desired. No branch of any $\mathcal T_i$ is selected or discarded.

Each new move is an old path. For an old path between points of $X$, choose for each successive vertex a lift to $X$ via its $\mathcal T_i$, keeping the original ends. Consecutive choices are related by the indicated composite, which proves the assertion on intersections, also at branch points. The same lifting shows that every old class meets $X$, and that its points on $C_i$ lie over its part on $X$ via $\mathcal T_i$, and Lemma~\ref{lem:path-spaces} gives the bound by summation. Reinsertion affects only old classes meeting one of the at most $2s$ endpoints, and a merged class is a union of such classes. This gives the factor $2s+1$, or even $1+s$ for $s$ unoriented links by counting edges of a connected graph on old classes. Reinsertion cannot restore finiteness if it failed before.
\end{proof}

It suffices to test finiteness at each root. If all tests succeed, we use the transferred radius in Proposition~\ref{prop:radius-test} for the original diagram. Alternatively take each vertex in turn as root. For a block with $\nu$ vertices a common root bound $N$ gives $\nu N$ before reinsertion. The pure block and the full relation differ even for one extra pair, since joining two singleton classes gives a class of size two without changing the generic lists. So we construct the smooth class curve for the pure block and bound classes after reinsertion by the full relation.

For size bookkeeping, suppose that the block has $\nu$ vertices and a set $\mathcal E$ of oriented arrows, reversals and identities included, with all leg degrees at most $\bar e$. Tree words have length at most $\nu-1$, so each composite in the proof of Lemma~\ref{lem:root} has generic path degree at most $\bar e^{2\nu-1}$ in either direction, by multiplicativity of ranks, and the summed first degrees of its distinct image components cannot exceed this. Hence $d=\max(2,\#\mathcal E\,\bar e^{2\nu-1})$ bounds the sum of the first degrees of the distinct off-diagonal moves on the root. One can always use a finite extension of the presentation from the search in item~\ref{item:tables} and recompute its total degree over $F_{\rm pr}(\mathbf t)$. More precisely, suppose that the geometric diagram carries the coefficient action of a model over $K^{\rm perf}$, where $[K:F_{\rm pr}(\mathbf t)]\le a$, and fix a root and an ordered tuple of oriented tree arrows in its block. Counting tuples, their stabilizer in $\Aut(k/K)$ has index at most $\nu(\#\mathcal E)^{\nu-1}$. It contains the pointwise stabilizer of a finite separable normal extension of $K$ (take sufficiently high $p$-th powers of the defining coefficients first), so by the finite Galois correspondence it is $\Aut(k/K')$ for a separable extension $K'/K$ of degree at most that index. The action of $\Aut(k/K')$ preserves the root and its whole set of moves, since it preserves the chosen words and permutes the old arrows, so for this action one may use arithmetic degree at most $a\nu(\#\mathcal E)^{\nu-1}$. This counts conjugate choices, not the cost of an arbitrary purely inseparable presentation.

\begin{lemma}\label{lem:class-curve}
In a finite pure block there are a smooth projective integral curve $Q$ and finite separable maps $q_i:C_i\to Q$ such that, over every algebraically closed extension, the tagged union of the fibres over any one point of $Q$ is exactly one class. If $n_j$ is the number of distinct members on $C_j$ of a geometric generic class, independent of the starting component, then $\deg q_j=n_j$, and for every arrow
\[
 q_i a_e=q_j b_e,\qquad n_i\deg a_e=n_j\deg b_e.
\]
In fact the stable reduced relation on $C_i\times C_j$ equals $C_i\times_Q C_j$ as a scheme.
\end{lemma}

\begin{proof}
Let $R_{ij}$ be the stable relation. At a geometric generic point of an arrow both ends are generic and lie in the same class, so by Lemmas~\ref{lem:path-spaces} and~\ref{lem:stabilization} the generic cardinalities on each target agree across the arrow, and by connectivity across the block. They are positive, as the diagonal occurs at every vertex. The generic list on $C_j$ is a reduced divisor defined over the field of the start, since the finite étale generic algebra splits into distinct points permuted by its separable Galois group.

We encode the unordered divisors projectively, controlling collisions. Embed $C_j\subset\mathbb P^{u_j}$, let $\eta$ be a variable linear form, and for a start $x$ on $C_i$ record, up to scalars, the coefficients of
\[
 \Xi_{ij,x}(\eta)=\prod_{y\in |(R_{ij})_x|} \eta(y)^{\mu_y},
\]
where $\mu_y$ is the length of the geometric fibre at $y$. These forms of degree $n_j$ define a morphism to a projective coefficient space. To see this, locally choose a linear form $\eta'$ missing the entire finite fibre and shrink the start so that it misses all nearby fibres, as in the proof of Lemma~\ref{lem:path-spaces}. Take the determinant of multiplication by $\eta/\eta'$ on the finite locally free algebra of $R_{ij}$. Its coefficients are regular, and it equals one at $\eta=\eta'$. On a geometric fibre each local Artin factor contributes $(\eta(y)/\eta'(y))^{\mu_y}$, by its filtration with one-dimensional quotients. A change of $\eta'$ multiplies the determinant by a unit. This proves the assertion, including specialization with multiplicities. Unique factorization of forms recovers the unordered divisor, since projective points give proportional linear factors exactly when equal. Thus at \emph{every} start the support is the actual set of endpoints.

The product over $j$ gives list maps $f_i$, which agree along every arrow at its geometric generic point, where all lengths are one, hence everywhere by separatedness. They are nonconstant, since the list on $C_i$ contains the varying start and a constant form has only finitely many factors. By dominance of the legs and connectivity their image closures are one integral curve. Let $Q$ be its smooth projective model, with induced maps $q_i$. These agree along the arrows, generically by birationality and then everywhere by separatedness. Conversely, equality in $Q$ gives equality of the lists, because the map from the smooth model to the projective image is defined everywhere (scale projective coordinates at a discrete valuation to minimum valuation zero). Each start belongs to its own list, proving the assertion on fibres.

For separability, work over $L=k(Q)$ with the generic form on $C_i$, normalized by $\Xi(\eta')=1$ for a $k$-form $\eta'$ avoiding its factors. Over an algebraic closure of $L$ its $n_i$ factors are distinct, as they are over the geometric generic start. For a linear form $\eta_0$ over $k$ and an indeterminate $\theta$, the monic polynomial $\Xi(\theta\eta'-\eta_0)$ has as roots the ratios $\eta_0(y)/\eta'(y)$. Choose a basis of forms $\eta_0$ each separating these finitely many points in the affine chart. Each forbidden equality is a proper linear condition and $k$ is infinite, so avoid them and the span of the previous choices successively. Every such polynomial is separable. Over the geometric generic start the start is one of the factors, so its coordinate ratios, which generate $k(C_i)$, are separable over $L$. The argument involves no division by $n_i$ or $n_i!$. The generic fibre count gives $\deg q_i=n_i$, and composition gives the identity of degrees. Finally, $C_i\times_Q C_j$ is finite flat over $C_i$ by base change, with geometrically reduced generic fibre by separability of $q_j$, and over a geometric generic start its points are exactly the list. By flatness both it and $R_{ij}$ are the scheme-theoretic closure of this generic fibre.
\end{proof}

In characteristic $p$, for example, the move $x\mapsto x+1$ on $\mathbb P^1$ and its inverse give $\prod_{i\in\mathbb F_p}(y-x-i)=y^p-y-(x^p-x)$ on the affine chart. The separable quotient $x^p-x$ has degree $p$ but a single point of multiplicity $p$ over infinity, so reducedness of the total relation and of special fibres are different assertions.

\subsection{Marking the normal closure and taking a faithful crossing}\label{sec:marking}

We retain one distinguished embedding in the normal closure, so that coefficient automorphisms act by graph symmetries fixing a vertex.

\begin{lemma}\label{lem:normal-closure}
On a finite pure root $X$ let $M=k(X)$, $L=q^*k(Q)$, $n=[M:L]$, and let $\widetilde M/L$ be the normal closure of this separable extension. Then $L$ is exactly the field of $f\in M$ equalizing the two pullbacks on every root move. The generic class is the vertex set $\mathcal V=\Hom_L(M,\widetilde M)$, marked by the inclusion $v$. After deletion of loops and repetitions the moves give a connected simple undirected graph $\Gamma$ on $\mathcal V$, of valency at most $d$ if $d\ge2$ bounds the sum of the first degrees of the distinct oriented off-diagonal moves. The group $G=\Gal(\widetilde M/L)$ acts faithfully and transitively on $\Gamma$, and faithfully on the smooth projective curve $Y$ of $\widetilde M$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:class-curve} the geometric generic class of the inclusion is the full separable fibre, which consists of the indicated embeddings. Evaluate edges over an algebraic closure of $\widetilde M$. All intermediate vertices of a connecting path lie in this fibre, giving connectedness, and Lemma~\ref{lem:path-spaces} gives the valency bound. Postcomposition by $G$ preserves the edge equations over $k$, is transitive by normality, and is faithful since the images of $M$ generate $\widetilde M$. On curves a field automorphism acts by \emph{inverse pullback}, so the action is a faithful left action. Members of $L$ equalize the moves. Conversely, the values of an equalizing function agree at neighbouring embeddings, all these points being generic, hence at all embeddings. Thus $g(f)=f$ for all $g\in G$, and $f\in L$. So every nonconstant equalizing rational function factors through $Q$. Conversely, any such function already implies finiteness, since its finite map to $\mathbb P^1$ is constant on classes, although its fibres need not be classes.

For later use, by the Galois correspondence the fixed field of $G_x$ is $x(M)$, and that of $G_x\cap G_y$ for an ordered edge $(x,y)$ is $x(M)y(M)$. This is the field of the corresponding reduced move image, generated by its two generic coordinates. Pairs on the same integral move are conjugate. They induce two $L$-embeddings of that field in $\widetilde M$, conjugate by normality. Conversely conjugation preserves the move, and distinct integral images cannot share a generic pair. Thus directed edge orbits correspond to the distinct directed move images, whose smooth models have these fixed fields.
\end{proof}

\begin{lemma}\label{lem:marked-lifts}
Suppose that the root and its set of moves are defined over $K^{\rm perf}$, or carry the coefficient action as in the paragraph before Lemma~\ref{lem:class-curve}, after enlarging $K$ if necessary. For every $\sigma\in\Aut(k/K)$ there are a $\sigma$-semilinear lift on $Y$ normalizing $G$ and a graph automorphism fixing $v$ inducing exactly the same conjugation on $G$. The group generated by $G$ and the marked permutations is finite, and the lifts are constructed without a section of the arithmetic action.
\end{lemma}

\begin{proof}
The coefficient action $\sigma_M$ restricts to $\sigma$ on $k$ and preserves $L$ setwise by the equalizer description, as the set of moves is permuted. In characteristic $p$ the action fixes $K^{\rm perf}$ since purely inseparable roots are unique. Extend $\sigma_M$ to an automorphism of an algebraic closure of $M$. To do so, extend embeddings successively by roots, taking a maximal extension by unions of chains. Its algebraically closed image contains $M$, hence the whole algebraic closure. The extension permutes the $L$-conjugate copies of $M$, by composing on the right with $\sigma_M^{-1}$ and on the left with the extension, so it preserves $\widetilde M$. Let $\widetilde\sigma$ be its restriction, which extends the coefficient action $\sigma_M$ on $M=k(X)$. Then
\[
 p_\sigma(i)=\widetilde\sigma\circ i\circ\sigma_M^{-1}
\]
is $L$-linear as an embedding, fixes the inclusion as a vertex, and preserves adjacency by applying the coefficient action to the move equations. For $g\in G$,
\[
 p_\sigma(g i)=(\widetilde\sigma g\widetilde\sigma^{-1})p_\sigma(i),
\]
and the conjugate fixes $L$ pointwise. On $Y$ the field operation $\widetilde\sigma$ gives the semilinear map with pullback $\widetilde\sigma^{-1}$, by the curve correspondence applied to the constant-twisted model. In this convention a $\sigma$-semilinear action on points has inverse pullback restricting to $\sigma$ on constants, which gives the displayed conjugation. With the opposite convention one reindexes both lifts by $\sigma^{-1}$. All permutations lie in $\Sym(\mathcal V)$ and normalize $G$. Different extensions for one $\sigma$ differ on the left by an element of $G_v$, so invariance of a $G$-invariant partition does not depend on the choice.
\end{proof}

\begin{lemma}\label{lem:orbit-graph}
Let $\mathcal P$ be the orbits on $\mathcal V$ of a normal subgroup of $G$, preserved as a partition by the marked lifts, and let $D$ be the kernel of $G$ on $\mathcal P$. Then $J=G/D$ acts faithfully and transitively on the connected simple orbit graph, of valency at most $d$, and faithfully on $W=Y/D$, the smooth model of $\widetilde M^D$. The compatible marked lifts descend. For nested such partitions, with the data of the finer one marked by a star,
\[
 \delta(W,J)\coloneqq \frac{2g(W)-2}{|J|}\ \le\ \delta(W_*,J_*).
\]
\end{lemma}

\begin{proof}
The defining subgroup is contained in $D$, while $D$ preserves every block, so its orbits are exactly the blocks. Join distinct blocks if some original edge joins them, so that projecting paths gives connectivity. From \emph{each} representative of a block every neighbouring block is reached by one edge. An element of $D$ moves the source of a witnessing edge to that representative and preserves its target block. This proves the valency bound. The permutation action is faithful by construction, the curve action since $\Gal(\widetilde M^D/L)=G/D$. Every marked lift normalizes $D$ by the conjugation formula and invariance of the partition, so it restricts to $\widetilde M^D$, acts on the blocks fixing the marked block, and induces the same conjugation on $J$ in both actions.

For nested partitions $D_*\subseteq D$, since fixing every finer block fixes every union of them. The map $W_*\to W$ is separable Galois of degree $|D/D_*|=|J_*|/|J|$, and Riemann--Hurwitz for a finite separable map of smooth projective curves \cite[IV, Propositions~2.2--2.3 and Corollary~2.4]{H} gives
\[
 2g(W_*)-2=|D/D_*|\,(2g(W)-2)+\deg\Diff(W_*/W).
\]
Indeed the map of differential line bundles is generically nonzero by separability, with effective zero divisor the different, and taking degrees gives the formula, wild ramification included. Divide by $|J_*|$ and drop the nonnegative term.
\end{proof}

\begin{proposition}\label{prop:crossing}
Fix an integer $T\ge1$. For the genus assertion only, assume the following \emph{order hypothesis} over the chosen $K$.
\begin{quote}
Whenever a finite group acts faithfully on a smooth projective connected $k$-curve of genus at most one and faithfully and transitively on a finite connected simple graph of valency at most $d$, and for every $\sigma\in\Aut(k/K)$ there are a $\sigma$-semilinear curve automorphism and a graph automorphism fixing one common marked vertex, both normalizing the group and inducing the same conjugation, the group has order at most $T$.
\end{quote}
Start from any arithmetically invariant normal orbit graph as in Lemma~\ref{lem:orbit-graph} with more than $T$ vertices, with data $W_*,J_*$. There is a further such graph with $m>T$ vertices, faithful group $J$, curve $W$ and a nontrivial normal subgroup $A=S^\kappa$ of $J$ for a finite simple group $S$ \textup(possibly cyclic of prime order\textup). For $H$ the marked vertex stabilizer in $J$, $h=|H|$, $B=A\cap H$ and $t$ the number of $A$-orbits,
\[
 t\le T,\qquad [J:A]=\frac{th}{|B|}\le Th,\qquad
 |S|^\kappa\le |J|=mh\le nh,\qquad
 \delta(W,J)\le\delta(W_*,J_*).
\]
Under the order hypothesis $g(W)\ge2$, and in particular $0<\delta(W,J)\le\delta(W_*,J_*)$. When $n>T$ one may start with $\Gamma$ itself and $W_*=Y$, $J_*=G$.
\end{proposition}

\begin{proof}
Let $E_*$ be the finite permutation group generated on the starting graph by $J_*$ and all marked permutations. By Lemmas~\ref{lem:marked-lifts} and~\ref{lem:orbit-graph} it normalizes $J_*$. Inside $J_*$ take a descending chain
\[
 J_*=U_0>U_1>\cdots>1
\]
of $E_*$-normal subgroups, each maximal among proper $E_*$-normal subgroups of the preceding term. They form the part at and below $J_*$ of a chief series of $E_*$ through $J_*$. The orbit counts go from one to more than $T$. Let $U_i$ be the first term with $m>T$ orbits. This partition is preserved by $E_*$. Pulled back to the original graph it gives the orbits of the inverse image of $U_i$ in $G$, since the original kernel is transitive within each starting block by Lemma~\ref{lem:orbit-graph}. Thus it is an arithmetically invariant normal orbit partition of the original action.

Let $D^\sharp$ be the \emph{entire} permutation kernel of $J_*$ on the new blocks. It contains $U_i$ and is normal in $E_*$, since $J_*$ is normal and the partition is invariant. Take $J=J_*/D^\sharp$ and $W=W_*/D^\sharp$, not necessarily the quotients by $U_i$. By Lemma~\ref{lem:orbit-graph} these are precisely the faithful data of the pulled-back partition, with the stated comparison of normalized genera and all compatibility properties. Thus $|J|\ge m>T$ excludes genus zero or one under the order hypothesis.

Since $U_i\subseteq U_{i-1}$, the image $A$ of $U_{i-1}$ has as many orbits on the new blocks as $U_{i-1}$ on the starting vertices. Hence $t\le T<m$ and $A\ne1$. In fact $U_{i-1}\cap D^\sharp=U_i$. Indeed, the intersection is $E_*$-normal between consecutive terms, and it is not $U_{i-1}$, because a subgroup of $D^\sharp$ fixes every new block, so has $m$ orbits on them, whereas $U_{i-1}$ has $t<m$. Consequently $A\cong U_{i-1}/U_i$ is characteristically simple, since a characteristic subgroup would be $E_*$-normal. We recall the finite argument. In a nontrivial finite characteristically simple group take a minimal nontrivial normal subgroup and all its automorphic images. Their product is characteristic, hence the whole group. Build it by adding only images not contained in the product so far. Each added image meets the preceding product trivially by minimal normality, and commutes with it since their commutators lie in the intersection. Thus it is a direct product of isomorphic factors. A normal subgroup of a factor is normal in the whole group, so minimal normality makes each factor simple.

Finally $J$ is transitive and $A$ normal, so all $A$-orbits have size $|A|/|B|$. Thus $m=t|A|/|B|$ and $|J|=mh$, giving $[J:A]=th/|B|$. The other inequalities follow from $m\le n$ and $A\subseteq J$. The singleton partition has trivial kernel by Lemma~\ref{lem:normal-closure}, giving the indicated starting choice.
\end{proof}

\section{Order bounds in genus zero and one}\label{sec:low-genus}

This section bounds the order of a group acting on a curve of genus at most one and on a finite graph, compatibly with arithmetic symmetries. Let $F_{\rm pr}$ be the prime field of characteristic $\chi$ (either $0$ or $p>0$), let $[K:F_{\rm pr}(\mathbf t)]\le a$ for a finite transcendence basis $\mathbf t$ and an integer $a\ge1$, and put $k=\overline K$. Ordinary conjugates are images under $\Aut(k/K)$. A $\sigma$-semilinear automorphism of a curve is given on geometric points by coefficient conjugation by $\sigma$ followed by a $k$-isomorphism from the conjugate curve back to the curve.

\begin{theorem}\label{thm:low-genus}
Let $J$ act faithfully by $k$-automorphisms on a smooth connected projective $k$-curve $W$ of genus at most one. Suppose that $J$ also acts faithfully and transitively by automorphisms of a finite connected simple graph $\Gamma$ of maximum degree at most the integer $d\ge2$, and mark a vertex $v$. For every $\sigma\in\Aut(k/K)$ suppose there are a $\sigma$-semilinear automorphism $w_\sigma$ of $W$ and a graph automorphism $g_\sigma$ fixing $v$, both normalizing the respective copies of $J$, such that
\[
 w_\sigma x w_\sigma^{-1}=\alpha_\sigma(x)=g_\sigma xg_\sigma^{-1}\qquad(x\in J)
\]
under the two identifications. Then $|J|\le T_\chi(a,d)$ as below. If $J$ contains a cyclic subgroup of index at most two and the pairs can be chosen with $|\{\alpha_\sigma:\sigma\in\Aut(k/K)\}|\le2$, then $|J|\le C_\chi(a)$, independently of $d$. No compatibility of the chosen lifts under multiplication is required.

Put $\omega=6$ if $\chi=0$ and $\omega=24$ otherwise, and let $\mathcal L(d)$ be the maximal order of a permutation of $d$ letters, the maximal lcm of the parts of a partition of $d$. For positive integer arguments (also $r=0$ in $M_d(r)$) put
\[
\begin{aligned}
 M_d(r)&=1+d\sum_{i=0}^{r-1}(d-1)^i,& D_t&=a\omega\,d^{t-1}M_d(2t-1),\\
 Z_0(u)&=2(au)^2,&Z_p(u)&=p^{au}-1,\\
 E_0(D)&=\lcm\{1,\dots,129(5^D-1)(3D)^6\},\\
 R_p&=\left\lceil\sqrt{48(p^2+1)/(p-1)}\right\rceil,&P_p(D)&=48D^3R_p,\\
 E_p(D)&=\max\{4p^D,P_p(D)\},\\
 B_0&=6E_0(D_6)^2,& B_p&=24d^{23}E_p(D_{24})^{24d},\\
 A_d(h)&=d!\,h^{d+\lfloor\log_2 h\rfloor},& L_d(h)&=\mathcal L(d)h^{1+\lfloor\log_2 h\rfloor},\\
 Y_0(h)&=Z_0(2A_d(h)),&Y_p(h)&=Z_p(2L_d(h)),\\
 F_d&=ad\mathcal L(d),& h_*&=\max\{8^3,(2d)^3\},\\
 A_p^{\rm aff}&=(p^{F_d}-1)d^{2(F_d-1)}p^{dF_d},& A_p^{\rm proj}&=(2Y_p(h_*)+1)^3.
\end{aligned}
\]
Then
\[
\begin{aligned}
 T_\chi(a,d)&=\max\{60,B_\chi,2\chi,2Y_\chi(2), A_p^{\rm aff}, A_p^{\rm proj}\},\\
 C_\chi(a)&=2\max\{\chi,Z_\chi(4),\omega E_\chi(2\omega a)\},
\end{aligned}
\]
omitting the last two terms of $T_\chi$ in characteristic zero. One may replace $P_p(D)$ throughout by $48D^2 R_p$. All these bounds are monotone in the degree and size arguments used below ($E_0$ even for the divisibility order).
\end{theorem}

Finiteness of the graph is essential unless imposed on $J$ instead. For $K=\mathbb Q$ the integers act regularly on the two-way infinite path and by $z\mapsto2^nz$ on $\mathbb P^1_k$, with coefficient conjugations and identity graph maps as lifts for every $\sigma$, even in the cyclic assertion.

\subsection{Arithmetic preliminaries}\label{sec:low-genus-arithmetic}

We bound the order of a torsion element by the number of its conjugates, taken over the possibly imperfect field $K$.

\begin{lemma}\label{lem:conjugates}
The fixed field of $\Aut(k/K)$ is $K^{\rm perf}$, interpreted as $K$ in characteristic zero. For a tuple in $k$ with at most $u$ ordinary conjugates, in characteristic $p$ its entries raised to a common sufficiently large $p$-power lie in a separable extension of $K$ of degree at most $u$, and in characteristic zero the tuple itself does. A root of unity of orbit size at most $u$ has order at most $Z_\chi(u)$. In characteristic $p$ there is a single $\sigma_0\in\Aut(k/K)$ acting on $\overline{\mathbb F}_p$ by $z\mapsto z^{p^{a_0}}$, where $K\cap\overline{\mathbb F}_p=\mathbb F_{p^{a_0}}$ and $a_0\le a$.
\end{lemma}

\begin{proof}
Every $K$-embedding into $k$ of a finite subextension extends to an automorphism of $k$, so an element is fixed exactly when it is purely inseparable over $K$. In characteristic $p$, every irreducible polynomial has the form $f_0(y^{p^e})$ with $f_0$ separable irreducible and $e\ge0$, by extracting the common $p$-th power of the exponents while the derivative vanishes. Taking $e$ maximal over the tuple, the $p^e$-th powers of its entries are separable, and the orbit size is preserved by injectivity. The resulting tuple generates a separable extension whose degree equals that size. In characteristic zero separability is automatic.

For a finite extension $F_{\rm pr}'\subset k$ of $F_{\rm pr}$ we have $[F_{\rm pr}'(\mathbf t):F_{\rm pr}(\mathbf t)]=[F_{\rm pr}':F_{\rm pr}]$ by algebraic independence, clearing denominators in a putative linear relation. A root of unity $\zeta$ of order $n$ is separable over $K$ (in characteristic $p$, $p\nmid n$), so if it has at most $u$ conjugates then $[F_{\rm pr}(\zeta):F_{\rm pr}]\le[K(\zeta):F_{\rm pr}(\mathbf t)]\le au$. In characteristic zero this degree is $\varphi(n)$ by cyclotomic irreducibility. For a prime power $\ell^s$ the ratio $\ell^s/\varphi(\ell^s)^2=\ell^{2-s}/(\ell-1)^2$ is at most one except at $2$, where it is two, so multiplication gives $n\le2\varphi(n)^2\le Z_0(u)$. In characteristic $p$, $\zeta$ lies in a field with at most $p^{au}$ elements, so $n\le Z_p(u)$.

The same degree argument bounds every finite constant subextension of $K$ by $a$, so their compositum $K\cap\overline{\mathbb F}_p$ has degree $a_0\le a$. On each finite field $\mathbb F\subset k$ containing $\mathbb F_{p^{a_0}}$, the image of $\Aut(k/K)$ has fixed field exactly $\mathbb F_{p^{a_0}}$, since an element purely inseparable over $K$ and separable over $F_{\rm pr}$ lies in $K$. By the Galois correspondence the image is all of $\Gal(\mathbb F/\mathbb F_{p^{a_0}})$. The conditions of agreeing with $z\mapsto z^{p^{a_0}}$ on these fields thus have the finite intersection property in the compact group $\Aut(k/K)$, which restriction to a separable closure identifies with the absolute Galois group. This gives $\sigma_0$.
\end{proof}

\begin{lemma}\label{lem:elliptic-torsion}
Suppose $[L:F_{\rm pr}(\mathbf t)]\le D$, $E/L$ is an elliptic curve, and $P\in E(L)$ has finite order $n$. In characteristic zero, $n\mid E_0(D)$. In characteristic $p$, if the given equation is defined over algebraic constants in $L$, then $n\le4p^D$, and if $j(E)$ is transcendental over $F_{\rm pr}$, then $n\le48D^2R_p$.
\end{lemma}

\begin{proof}
In characteristic zero take a primitive element of $L/\mathbb Q(\mathbf t)$ and its monic minimal polynomial. Inverting finitely many nonzero polynomials in the base coordinates makes the coefficients regular and gives a finite free algebra of rank $[L:\mathbb Q(\mathbf t)]$ over this open base. Clearing denominators in the power basis, any finite list of elements of $L$, including inverses of specified nonzero elements, becomes regular in that algebra after further such localization. Apply this to a short Weierstrass equation, the inverse of its discriminant, and the points $iP$ for $0\le i<n$. That these points are distinct and satisfy $iP+P=(i+1)P$ modulo $n$ amounts to finitely many equalities and nonvanishing conditions, by the addition formulas in their cases (identity, opposite points, tangent, secant), so the same localization suffices. A nonempty open subset of affine space over the infinite field $\mathbb Q$ has a rational point. Its fibre algebra has dimension $[L:\mathbb Q(\mathbf t)]$, hence has a residue field of degree $D'\le D$. This gives an elliptic curve with a point of exact order $n$ over a number field of degree $D'$, also when there are no variables.

Parent \cite[Corollaire 1.8]{Pa} bounds the order $\ell^s$ of a rational point of prime-power order on an elliptic curve over a number field of degree $D'$ by $65(3^{D'}-1)(2D')^6$ for $\ell\ne2,3$, by $65(5^{D'}-1)(2D')^6$ for $\ell=3$, and by $129(3^{D'}-1)(3D')^6$ for $\ell=2$. Apply this to the multiple of order $\ell^{v_\ell(n)}$ for each prime $\ell\mid n$. Each bound is at most $129(5^D-1)(3D)^6$, so every prime-power divisor of $n$ divides $E_0(D)$, and so does $n$.

In characteristic $p$ with $E$ defined over the constants, the field of constants of $L$ has size $Q\le p^D$, by the degree argument in the proof of Lemma~\ref{lem:conjugates}. On a model over that field all torsion coordinates are algebraic over it, since $[n]$ is finite of degree $n^2$ \cite[III.4, III.6]{S}. Thus $P$ is rational over the constants, and Hasse's bound \cite[V.1.1]{S} gives $n\le Q+1+2\sqrt Q\le4p^D$.

Now let $j=j(E)$ be transcendental over $F_{\rm pr}$. Extend $\{j\}$ to a transcendence basis by greedily adding independent elements of $\mathbf t$, so that exactly one variable $t_i$ is omitted. Let $\Lambda$ be the algebraic closure of $F_{\rm pr}(\mathbf t\setminus\{t_i\})$ in an algebraic closure of $L$. Both $j$ and $t_i$ are transcendental over $\Lambda$, and
\[
 [\Lambda L:\Lambda(t_i)]\le [L:F_{\rm pr}(\mathbf t)]\le D,
\]
by scalar extension of a spanning set, also for inseparable $L$. Thus $\Lambda L$ is the function field of a smooth projective integral curve $Y$ over the algebraically closed field $\Lambda$ (normalize the projective line in $\Lambda L$). The function $t_i$ shows that its gonality $\gon(Y)$, the least degree of a nonconstant map to the line, is at most $D$.

Write $n=n_0q$ with $p\nmid n_0$ and $q=p^e$. We use the following modular facts, with the numbering of version~2 of \cite{Po}. By \S1.3, the full prime-to-$p$ level parametrizes bases with fixed primitive Weil pairing, modulo isomorphism, and the Igusa level $q>2$ parametrizes ordinary curves with a generator of the kernel of Verschiebung $V_q:E^{(q)}\to E$. In the group $\mathbb Z_p^\times\times\prod_{\ell\ne p}\SL_2(\mathbb Z_\ell)$ take the inverse image of a subgroup containing the sign in just the prime-to-$p$ factor or just the $p$-factor. For open subgroups of index $I$ in that factor, the corresponding quotient curves $Y'$ have geometric gonality bounded by
\[
 \gon(Y')\ge\sqrt{\frac{(p-1)I}{12(p^2+1)}}\quad\text{\cite[Corollary~3.3]{Po}},\qquad
 \gon(Y')>I/12\quad\text{\cite[Corollary~4.2]{Po}}.
\]
The second bound is needed only at full Igusa level, of index $\varphi(q)/2$ by reduction modulo $q$ up to sign. The induction in the proof of \cite[Corollary~4.2]{Po} works for $q>25$ and $e>1$, not just $p>25$. For $2<q\le25$ we have $\varphi(q)<24$ and $\gon(Y')\ge1$, and for $q=p>25$ the lower bound $(p+13)/24$ suffices. For $q>25$ and $e>1$, $q/p>2$ and $q\notin\{25,9,8,4\}$, so the gonality is $p$ times that at level $q/p$, as is the totient. These two inputs are \cite[Theorem 4.1(i),(ii), quoting Schweizer, Lemma 1.5(d,e)]{Po}.

For $n_0>2$, $qP$ has exact order $n_0$. The kernel of $[n_0]$ over $\Lambda L$ is finite étale, since multiplication is finite and its differential at the origin is multiplication by the unit $n_0$, hence invertible everywhere by translation. So its geometric points are separable even over this possibly imperfect field. Over a separable closure of $\Lambda L$ complete $qP$ to a basis of $E[n_0]$ with fixed primitive pairing in $\Lambda$ (prime-to-$p$ torsion is free of rank two over $\mathbb Z/n_0$, with perfect Weil pairing \cite[III.6, III.8]{S}). All choices differ by the stabilizer of the first vector, so the image in the quotient by its sign enlargement is defined over $\Lambda L$. Indeed, the choices are separable and the image is Galois invariant. This gives a modular map to $X_1(n_0)$, dominant because $j$ is nonconstant. The index is the number of primitive vectors modulo sign. The determinant-one action is transitive by completing a primitive column using Bézout, and the local integral matrices reduce onto this action (lift a primitive column locally and complete it to determinant one, changes of complement being shears). No primitive vector equals its negative for $n_0>2$. Counting locally and using $\prod_{m=2}^M(1-m^{-2})=(M+1)/(2M)$,
\[
 I=\tfrac12 n_0^2\prod_{\ell\mid n_0}(1-\ell^{-2})\ge n_0^2/4.
\]

For $q>2$, $E$ is ordinary because supersingular $j$ lies in $\mathbb F_{p^2}$ \cite[V.3.1]{S}. The relative Frobenius $F_q:E\to E^{(q)}$ is purely inseparable of degree $q$, and $V_qF_q=[q]$ \cite[III.4, III.6]{S}. Consequently $F_q(n_0P)$ is rational over $\Lambda L$, has order $q$ by geometric injectivity, and generates $\ker V_q$, since this kernel has degree $q$ and now has $q$ distinct points. This gives a dominant map to $\Ig(q)$, again by nonconstant $j$.

Both maps are rational maps from $Y$ to the modular curves extended from $\overline{\mathbb F}_p$ to $\Lambda$. For geometrically integral curves a dominant rational map bounds the target gonality by the source gonality, with no separability requirement, and extending an algebraically closed base does not change gonality \cite[Proposition 1.1(vii),(ii)]{Po}. Hence the targets have geometric gonality at most $D$, and
\[
 n_0\le D\sqrt{48(p^2+1)/(p-1)},\qquad q\le 2\varphi(q)<48D
\]
for the respective levels $>2$, since $\varphi(p^e)=p^e(1-1/p)$. The bounds $n_0\le DR_p$ and $q<48D$ include the levels $1,2$ directly, and multiplication proves the claim.
\end{proof}

\subsection{Short moves and elliptic translations}\label{sec:low-genus-translations}

Short paths bound the number of conjugates of the translations that generate the action in genus one.

\begin{lemma}\label{lem:short-moves}
In the graph action of Theorem~\ref{thm:low-genus} let $H=J_v$, and let $\Sigma\subset J$ consist of one element $s$ carrying $v$ to each neighbour of $v$. Then $H$ is core-free (it contains no nontrivial normal subgroup of $J$), $J=\langle H,\Sigma\rangle$, and
\begin{equation}\label{eq:short-index}
 [H:H\cap sHs^{-1}]\le d \qquad(s\in\Sigma).
\end{equation}
If $U\triangleleft J$ is abelian of index $m$, $V=U\cap H$ and $t$ is the number of $U$-orbits, then $t\le m$, $|V|\le d^{t-1}$, and $U$ is generated by $V$ and at most $td$ elements displacing $v$ by at most $2t-1$.
\end{lemma}

\begin{proof}
The core of $H$ fixes all vertices by transitivity, so it is trivial. The orbit of $v$ under $\langle H,\Sigma\rangle$ is closed under taking neighbours, hence is all of $\Gamma$, and including $H$ gives $J$. The $H$-orbit of $sv$ consists of neighbours of $v$, which gives \eqref{eq:short-index}. The $U$-orbits correspond to the cosets of $UH$, so $t\le m$, and their simple quotient graph is connected. Along a rooted spanning tree choose representatives $x_1=v,\ldots,x_t$, each adjacent to an earlier one, by translating an edge by $U$ so that its parent endpoint is the chosen parent. Thus $\dist(v,x_i)\le t-1$. By commutativity the stabilizer in $U$ is constant on each $U$-orbit, so the stabilizers of the $x_i$ intersect trivially. Starting with $V$, intersect successively with the stabilizers of $x_2,\ldots,x_t$. The preceding intersection fixes the parent, so each step has index at most $d$, which proves $|V|\le d^{t-1}$.

For each neighbour $y$ of each $x_i$, lying in the orbit of $x_j$, choose $u\in U$ with $ux_j=y$. Then $\dist(v,uv)\le(t-1)+1+(t-1)$. Let $U'$ be generated by these at most $td$ choices and $V$. The union of the sets $U'x_i$ is closed under neighbours by construction, so equals $\Gamma$. In the orbit of $v$ this gives $U'v=Uv$, whence $U'=U$ since $V\le U'$.
\end{proof}

\begin{lemma}\label{lem:genus-one}
In Theorem~\ref{thm:low-genus}, if $g(W)=1$ then $|J|\le B_\chi$. For any translation in $J$ with at most $m'$ distinct images under the chosen $\alpha_\sigma$, its order divides $E_0(a\omega m')$ in characteristic zero and is at most $E_p(a\omega m')$ in characteristic $p$.
\end{lemma}

\begin{proof}
Choose a geometric origin. We use the following facts on elliptic curves \cite[III.1.4(b,c), X.5.1, III.10.1 and Appendix A]{S}. The invariant $j$ classifies geometric isomorphism classes, a curve exists over the field of its $j$, and every geometric automorphism factors uniquely as a translation times an origin-preserving automorphism, the latter a group automorphism. The pointed automorphism group has order at most $\omega$, and is $\{1,[-1]\}$ for $j\notin\{0,1728\}$. An unpointed isomorphism can be adjusted by a translation to preserve origins. Thus the lifts force $\sigma j=j$, so $j\in K^{\rm perf}$ by Lemma~\ref{lem:conjugates}. Identify $W$ over $k$ with a model $E$ over $F_{\rm pr}(j)$, a constant model when $j$ is algebraic over $F_{\rm pr}$.

Write $\tau_P$ for translation by $P$. In these coordinates each lift is a coefficient action followed by a pointed automorphism $\varepsilon_\sigma$ and a translation. Hence
\[
 \alpha_\sigma(\tau_P)=\tau_{\varepsilon_\sigma(\sigma P)}.
\]
The translations in $J$ therefore form a subgroup $U$ stable under all lifts, abelian and normal in $J$, of index at most $\omega$ by projection to the pointed group. If $\tau_P$ has at most $m'$ images, $P$ has at most $\omega m'$ ordinary conjugates, allowing all inverse pointed automorphisms, rational or not. The coefficients are fixed. By Lemma~\ref{lem:conjugates}, in characteristic $p$ raise the coordinates \emph{and the coefficients} to a common $p$-power so that the tuple lies in an extension of $K$ of degree at most $\omega m'$, with no powering in characteristic zero. This gives total degree at most $a\omega m'$ over $F_{\rm pr}(\mathbf t)$. The power map is an automorphism of $k$, preserving the order on the transformed equation and the constant or nonconstant alternative, so Lemma~\ref{lem:elliptic-torsion} proves the second assertion.

With $t,V$ as in Lemma~\ref{lem:short-moves}, a translation of displacement at most $2t-1$ has images of the same displacement, since $g_\sigma$ fixes $v$. There are at most $M_d(2t-1)$ possible endpoints by breadth-first counting (at most $d$ first steps and $d-1$ further choices on a shortest path), with $|V|$ translations per endpoint. Since $t\le m\le\omega$, this gives $a\omega m'\le D_t\le D_\omega$ for every generator of Lemma~\ref{lem:short-moves}, including every element of $V$. In characteristic zero $U$ therefore lies in the translations by $E[E_0(D_\omega)]$, of size $E_0(D_\omega)^2$ by \cite[III.6]{S} for torsion of invertible order. In characteristic $p$, commutativity gives $|U|\le|V|E_p(D_\omega)^{td}$. Multiplying by $[J:U]\le\omega$ proves both bounds.
\end{proof}

For transcendental $j$ one can replace $\omega$ by $2$ in this calculation, use $48D^2R_p$ in positive characteristic, and drop the factors $d^{t-1}$ in $D_t$ and $d^{\omega-1}$ in the group bound, because conjugation acts on $U$ by identity or inversion, so $V$ is normal in $J$ and trivial by core-freeness.

\subsection{The projective line}\label{sec:low-genus-projective}

In genus zero we distinguish groups preserving a point or a pair of points from groups with neither property. Identify $W$ with $\mathbb P^1_k$ (a geometric point gives a degree-one function by Riemann--Roch). Its automorphisms are projectivities, since a rational function with rational inverse has degree one, so the lifts are coefficient conjugations followed by projectivities.

\begin{lemma}\label{lem:projective-orders}
With $H$ and $\Sigma$ as in Lemma~\ref{lem:short-moves}, if $|H|\le h$ then the marked graph automorphisms normalizing $J$ induce at most $A_d(h)$ different conjugations on $J$, each of order at most $L_d(h)$. In genus zero every element of order $n>1$ prime to the characteristic (of any order in characteristic zero) satisfies $n\le Y_\chi(h)$. More generally, if there are at most $m'$ images of such an element under the chosen conjugations, then $n\le Z_\chi(2m')$, without any bound on the stabilizer.
\end{lemma}

\begin{proof}
Enlarging a subgroup one generator at a time at least doubles it, so $H$ has a generating set of size at most $\lfloor\log_2 h\rfloor$. A marked normalizer preserves $H$ and permutes the neighbours of $v$. There are at most $h^{\lfloor\log_2 h\rfloor}$ images of the generating tuple, at most $d!$ neighbour permutations, and, once the latter is given, at most $h$ choices for the image of each $s\in\Sigma$ in the prescribed coset. Lemma~\ref{lem:short-moves} gives the count. For a single normalizer let $l$ be its permutation order on the neighbours and $l'$ the order of its conjugation restricted to $H$. Then $l\le\mathcal L(d)$ and $l'\le|\Aut(H)|\le h^{\lfloor\log_2 h\rfloor}$. The $ll'$-th power of its conjugation fixes $H$ pointwise and takes each $s$ to $sh_s$ with $h_s\in H$, so its $i$-th iterate takes $s$ to $sh_s^{\,i}$. Iterating this power $|H|$ times fixes all generators, which proves the order bound.

By Jordan form a nonidentity projectivity of finite order $n$ is conjugate either to $z\mapsto\zeta z$ with $\zeta$ a primitive $n$-th root of unity, or to $z\mapsto z+1$, possible only in positive characteristic and then of order $p$. The former has two fixed points and unordered tangent multipliers $\{\zeta,\zeta^{-1}\}$, unchanged under geometric conjugation and acted on entrywise by coefficient conjugation. Thus $m'$ images give at most $2m'$ ordinary conjugates of $\zeta$, and Lemma~\ref{lem:conjugates} proves the last assertion and, with $m'\le A_d(h)$, the bound $Y_0(h)$. In characteristic $p$ take the lift of $\sigma_0$ from Lemma~\ref{lem:conjugates}, and let $l''\le L_d(h)$ be the order of its induced conjugation. Its $l''$-th power centralizes $J$, hence preserves the multiplier pair, so $\zeta^{p^{2a_0 l''}}=\zeta$. This gives $n\le p^{2a_0 l''}-1\le Y_p(h)$.
\end{proof}

\begin{lemma}\label{lem:pgl2-subgroups}
For a finite subgroup $G\le\PGL_2(k)$ one of the following holds:
\begin{arabiclist}
\item\label{item:pgl2-small} $|G|\le60$,
\item\label{item:pgl2-pair} $G$ preserves an unordered pair of distinct points and contains a cyclic subgroup of index at most two,
\item\label{item:pgl2-affine} $\chi=p>0$ and, up to conjugacy, $G=U\rtimes C$ acts by $z\mapsto cz+u$, where $0\ne U\subset k$ is finite additive and $C\subset k^\times$ is finite cyclic preserving $U$,
\item\label{item:pgl2-projective} $\chi=p>0$ and, up to conjugacy, $G=\PSL_2(q)$ or $\PGL_2(q)$ in the natural coordinates for a power $q\ge4$ of $p$.
\end{arabiclist}
\end{lemma}

\begin{proof}
For $p\mid |G|$ use \cite[Theorem 6.1]{Fa} over the algebraically closed field $k$ of characteristic $p$, which lists the two projective families, affine groups as in \ref{item:pgl2-affine}, dihedral groups of order $2n$ for odd $n>1$ in characteristic two, and $\Alt_5$ in characteristic three. The projective cases $q=2,3$ have order at most $24$ by counting invertible matrices modulo scalars. A dihedral group here preserves the fixed pair of its normal cyclic rotation subgroup, by the Jordan form calculation in the proof of Lemma~\ref{lem:projective-orders}.

In the tame case assume $n=|G|>60$. Point stabilizers are cyclic, since in coordinates with the point at infinity the slope homomorphism is injective (there are no nontrivial translations), and a finite subgroup of a field's multiplicative group is cyclic. Count pairs of a nonidentity element and one of its fixed points. There are $2(n-1)$ such pairs, and grouping the finitely many points by orbits with stabilizer orders $e_i>1$ yields $\sum_i(1-1/e_i)=2-2/n$. There are two or three terms. With two, $1/e_1+1/e_2=2/n$ forces both orders to be $n$, giving two common fixed points. With three in increasing order, $\sum_i1/e_i=1+2/n$ forces $e_1=2$ and $e_2\le3$. If $e_2=3$ then $e_3\le5$ and $2/n\ge1/30$, which is impossible. Thus $e_2=2$ and $e_3=n/2$. The cyclic stabilizer of order $n/2$ is normal, and its generator's two fixed points are preserved as a pair by $G$. Conversely the kernel of the action on any invariant pair lies in the scalings, hence is cyclic of index at most two.
\end{proof}

\begin{lemma}\label{lem:affine-case}
If $J$ has form~\ref{item:pgl2-affine} of Lemma~\ref{lem:pgl2-subgroups} in Theorem~\ref{thm:low-genus} on the projective line, then $|J|\le A_p^{\rm aff}$.
\end{lemma}

\begin{proof}
Write elements as $(u,c)$, with multiplication $(u,c)(u',c')=(u+cu',cc')$. Put $B=\im(H\to C)$ and $V=U\cap H$. If $B\ne1$, a lift $(u,\eta)$ in $H$ of a generator $\eta$ of $B$ fixes the finite point $u/(1-\eta)$, which belongs to $U$ since $1-\eta$ acts injectively on the finite group $U$ into itself. Translating this point to zero preserves the split form of $J$, and then $H=V\rtimes B$, as also holds if $B=1$. For $s=(u_s,c_s)\in\Sigma$, the $V$-orbit of $sv$ gives
\begin{equation}\label{eq:affine-index}
 [V:V\cap c_sV]=[c_sV:V\cap c_sV]\le d,
\end{equation}
since $sHs^{-1}\cap U=c_sV$ and the two groups have equal size. Both are linear over the field $\mathbb F_p(B)$, because the finite subring generated by $B$ is a field and $B$ normalizes $V$.

If $|B|>d$, any proper intersection in \eqref{eq:affine-index} would have index at least $|\mathbb F_p(B)|>d$. Thus $V$ is normalized by $\Sigma$ and $H$, so it is trivial by Lemma~\ref{lem:short-moves}. Now $H=B$, and \eqref{eq:short-index} gives a nonidentity element in every $H\cap sHs^{-1}$. Its unique finite fixed point is both $0$ and $s(0)$, so all generators fix $0$, contradicting $U\ne0$. This proves $|B|\le d$.

The unique Sylow $p$-subgroup $U$ of $J$ has unique common fixed point $\infty$. The chosen lift of $\sigma_0$ from Lemma~\ref{lem:conjugates} therefore fixes $\infty$ and acts on slopes by $c\mapsto c^{p^{a_0}}$, as geometric affine conjugation leaves slopes unchanged. On the set of $U$-orbits the action factors through the regular action of $C/B$, the orbits corresponding to the cosets of $UH$. The corresponding graph lift preserves this quotient and its marked orbit. The elements taking that orbit to adjacent distinct orbits generate $C/B$ by connectivity and regularity, and there are at most $d$ of them, since by $U$-transitivity within the orbit of $v$ all adjacent orbits meet the neighbours of $v$. The lift permutes these generators. Thus, with $r=|C/B|$, the permutation order gives $\ord_r(p)\le a_0\mathcal L(d)$, with order one for modulus one. On reducing units from modulus $|C|=r|B|$ to modulus $r$ the kernel has at most $|B|$ elements by counting residue representatives. Hence
\[
 f=[\mathbb F_p(C):\mathbb F_p]=\ord_{|C|}(p)\le |B|\ord_r(p)\le F_d,
\]
where the first equality follows by testing when Frobenius fixes a generator of $C$.

Put $y_1=1$ and construct a basis $y_1,\ldots,y_m$ of $\mathbb F_p(C)$ over $\mathbb F_p(B)$ by adding an element $y_i=c_sy_j$ ($s\in\Sigma$, $j<i$) outside the current span. If none is available, the span is stable under all move slopes and $B$, hence contains $C$ by Lemma~\ref{lem:short-moves} and finiteness, and is all of $\mathbb F_p(C)$. In particular $m\le f$. By $\mathbb F_p(B)$-linearity the intersection $\bigcap_i y_i^{-1}V$ is exactly $\{x:\mathbb F_p(C)x\subset V\}$, a subgroup of $V$ invariant under $C$ and centralized by $U$, hence trivial. When $y_i^{-1}V$ is adjoined, the preceding intersection lies in $y_j^{-1}V$, so the cost is at most $[V:V\cap c_s^{-1}V]\le d$ by \eqref{eq:affine-index}. Therefore $|V|\le d^{m-1}$. In the linear span $\sum_iy_iV=\mathbb F_p(C)V$, the preceding sum contains $y_jV$, so the increase factor is at most $[c_sV:c_sV\cap V]\le d$, and $|\mathbb F_p(C)V|\le d^{2(m-1)}$.

All translation entries of $J$ lie in $\mathbb F_p(C)V+\sum_{s\in\Sigma}\mathbb F_p(C)u_s$, since this group contains the entries of the generators and is stable under multiplication by slopes and their inverses. This gives $|U|\le d^{2(f-1)}p^{df}$, and multiplying by $|C|\le p^f-1$ proves the assertion.
\end{proof}

\begin{lemma}\label{lem:projective-case}
In case~\ref{item:pgl2-projective} of Lemma~\ref{lem:pgl2-subgroups} for $J$ in Theorem~\ref{thm:low-genus} on the projective line, $|H|\le h_*$ and $|J|\le A_p^{\rm proj}$.
\end{lemma}

\begin{proof}
The group $J$ preserves no point, since it contains opposite unipotents with distinct unique fixed points. It preserves no pair, since its translation subgroup of order $q$ cannot act faithfully on two points and its nonidentity elements cannot fix two points individually. Apply Lemma~\ref{lem:pgl2-subgroups} to $H$. Orders at most $60$ need no further work. If $H$ preserves a pair, some move $s\in\Sigma$ displaces it by generation. Then $I=H\cap sHs^{-1}$ acts on the original and displaced pairs, and the kernel of both actions fixes at least three distinct points, hence is trivial. Thus $|I|\le4$ and $|H|\le4d$ by \eqref{eq:short-index}. If $H$ is affine with nonzero translations, some move displaces its unique common fixed point, and the corresponding $I$ fixes both points, hence meets the translation subgroup trivially. By \eqref{eq:short-index} that subgroup has order $l\le d$, and the multiplier group acts freely on its nonzero elements, so $|H|\le l(l-1)\le d(d-1)$.

For projective $H$ over a field of size $u$, counting independent columns and dividing by scalars gives $|\PGL_2(u)|=u(u^2-1)$, and $\PSL_2(u)$ is the kernel of the determinant modulo squares, of index $\gcd(2,u-1)$. Thus $u\le8$ gives $|H|\le8^3$. For $u\ge9$ take coordinates for $H$ as in \ref{item:pgl2-projective}. The fixed points of its nonidentity $p$-elements form exactly $\mathcal P=\mathbb P^1(\mathbb F_u)$. The unique eigenline is rational by Frobenius invariance, and the translates of $\infty$ by $\PSL_2(u)$ give all rational points by translations and $z\mapsto-1/z$. The stabilizer of $\mathcal P$ in $\PGL_2(k)$ is precisely $\PGL_2(u)$, since every ordered triple of distinct points of $\mathcal P$ can be taken to $(\infty,0,1)$ over $\mathbb F_u$ by a fractional linear transformation, uniquely even over $k$. The same argument applied to a triple and its preimage shows that $|\mathcal P\cap s\mathcal P|\ge3$ implies $s\mathcal P=\mathcal P$. If every move preserved $\mathcal P$, then $J\le\PGL_2(u)$ and $H\supseteq\PSL_2(u)$ would be normal in $J$, contradicting core-freeness. Choose a displacing move $s$.

Now $I=H\cap sHs^{-1}$ preserves $\mathcal P\cap s\mathcal P$, of size at most two. If $p\mid |I|$, an element of order $p$ has its unique fixed point in both sets, and a second intersection point would also be fixed because the first one is. Thus the intersection is a singleton and $I$ lies in its stabilizer in $\PGL_2(u)$, of order $u(u-1)$. Otherwise, by the tame part of Lemma~\ref{lem:pgl2-subgroups}, $|I|\le60$ or $I$ has a cyclic subgroup of index at most two. A nonidentity tame element of $\PGL_2(u)$ has order dividing $u-1$ or $u+1$, since Frobenius fixes or interchanges the two eigenvalues of a representing matrix, so raises their ratio to itself or its inverse. Hence $|I|\le\max\{60,2(u+1)\}\le u(u-1)$ for $u\ge9$. In both cases
\[
 d\ge[H:I]\ge\frac{u(u^2-1)}{2u(u-1)}=\frac{u+1}{2},
\]
so $u\le2d-1$ and $|H|\le u(u^2-1)<(2d)^3$. In every case $|H|\le h_*$. The image of the determinant-one diagonal matrices in $J$ is cyclic of order $(q-1)/\gcd(2,q-1)\ge(q-1)/2$, prime to $p$ and nontrivial for $q\ge4$. Lemma~\ref{lem:projective-orders} applied to a generator gives $q\le2Y_p(h_*)+1$, so $|J|\le q(q^2-1)\le A_p^{\rm proj}$.
\end{proof}

\subsection{Proof of the order bound and cyclic block systems}\label{sec:low-genus-proof}

We combine the bounds in the two genera and then remove the dependence on valency in the nearly cyclic case.

\begin{proof}[Proof of Theorem~\ref{thm:low-genus}]
The graph action makes $J$ finite. Lemma~\ref{lem:genus-one} settles genus one. For genus zero apply Lemma~\ref{lem:pgl2-subgroups}. Besides the bounded case and Lemmas~\ref{lem:affine-case} and~\ref{lem:projective-case}, it remains to treat a cyclic subgroup $R$ of index at most two. Then $R$ is normal and $H\cap R$ is characteristic in the cyclic group $R$, hence normal in $J$ and trivial by core-freeness. Thus $|H|\le2$. A generator of $R$ is trivial, or has order $p$ in positive characteristic, or has order at most $Y_\chi(2)$ by Lemma~\ref{lem:projective-orders}. This gives the remaining terms of $T_\chi$.

Under the additional hypothesis of at most two chosen conjugations, take any cyclic subgroup $R$ of index at most two. In genus zero a generator of $R$ has at most two images, so $|R|\le\max\{\chi,Z_\chi(4)\}$ by Lemma~\ref{lem:projective-orders} and the unipotent case. In genus one, with $U$ the translation subgroup, $[R:R\cap U]\le\omega$ and a generator of $R\cap U$ has at most two images, so $|R\cap U|\le E_\chi(2\omega a)$ by Lemma~\ref{lem:genus-one}. Multiplication by $[J:R]\le2$ gives $C_\chi(a)$.
\end{proof}

\begin{corollary}\label{cor:cyclic-blocks}
In Theorem~\ref{thm:low-genus} suppose a block partition is preserved by $J$ and the chosen marked graph maps, and on the blocks they all preserve one cyclic order up to reversal. Then the order of the faithful block image of $J$, and hence the number of blocks, is at most $C_\chi(a)$.
\end{corollary}

\begin{proof}
For one or two blocks the claim follows from the size of their symmetric group. Otherwise join successive blocks in the cyclic order to form a cycle. Its automorphisms are rotations and reflections, since the image of one vertex and of one of its neighbours determines all others along the cycle. The block image of $J$ therefore contains a cyclic subgroup of index at most two and is transitive, and there are at most two marked permutations, since the chosen maps fix the block containing $v$. The permutation kernel $J_0\triangleleft J$ is stable under the chosen conjugations by compatibility, so the lifts preserve $k(W)^{J_0}$ and induce semilinear automorphisms of its smooth projective model. The action of $J/J_0$ there is faithful by the fixed-field theorem for a finite automorphism group. The quotient has genus at most one, because the finite extension is separable, so pullback injects regular differentials (injectivity at the generic point by separability, regularity by pullback). Apply the second assertion of Theorem~\ref{thm:low-genus} to this curve and the cycle.
\end{proof}

\section{Vertex stabilizers for normal powers of a simple group}\label{sec:stabilizers}

We bound the vertex stabilizers of a vertex-transitive graph of bounded valency with a normal power of a simple group.

Let $\Gamma$ be a finite connected simple undirected graph of maximum valency at most $d$, and let $J\le\Aut(\Gamma)$ be vertex-transitive. Suppose that $1\ne A=S^\kappa\triangleleft J$ for a finite simple group $S$ and an integer $\kappa\ge1$, and that $A$ has $t\le T$ orbits on vertices, where $d\ge2$ and $T\ge1$ are integers. Fix a vertex $v$ and write $H=J_v$, $h=|H|$ and $B=A_v$. Logarithms in this section are binary. Set
\[
z=\lceil\log d\rceil,\qquad
\mathcal B(M)=d^{T-1}M^{2dTz},\qquad
\mathcal D(M)=d^{T(1+d)}\mathcal B(M)^{dT}
             =d^{T(1+dT)}M^{2d^2T^2z}.
\]
Let $b_d\ge\max(60,d)$ be an integer bounding the orders of all nonabelian finite simple groups whose prime divisors are all at most $d$. An explicit choice is made in Section~\ref{sec:small-orbit}.

\begin{theorem}\label{thm:stabilizer}
Let $x_1=v,\ldots,x_t$ be representatives of the $A$-orbits chosen along a lifted spanning tree of the orbit graph, parents first, as constructed in Lemma~\ref{lem:tree-representatives}. Put $B_i=A_{x_i}$ and $C_*=\bigcap_i B_i$. Then
\[
 |C_*|\le M^{2dTz},\qquad |B|\le\mathcal B(M),\qquad h\le\mathcal D(M),
\]
where one may take $M=1$ if $A$ is abelian and $M=|S|$ otherwise. If $S$ is nonabelian and every image of every $B_i$ under a coordinate projection $A\to S$ is proper, $M$ may be any common upper bound for the orders of these images. If $S$ is nonabelian and embeds in $\PGL_n(F)$ for a field $F$ and a vector-space dimension $n\le l$, with $l\ge1$ an integer, one may take
\[
 M=M_l=\max\{b_d,l!, (a_l d^{2T(2l-2)})^{2l-1}\},\qquad\text{where }
 a_l=(l^3b_d)^{\lceil\log l\rceil}.
\]
In particular $\log M_l=O_{d,T}(l^2)$.
\end{theorem}

\subsection{Graph and projection estimates}\label{sec:graph-projection}

Lifting a spanning tree of the orbit graph (the $A$-orbits, two joined when some edge connects them) lets us compare all point stabilizers in one direct product.

\begin{lemma}\label{lem:tree-representatives}
Choose representatives $x_1=v,\ldots,x_t$ of the $A$-orbits along a lifted spanning tree of the orbit graph, parents first. Label each neighbour of $x_i$ in the orbit of $x_j$ by a move $(i,f,j)$ with $f\in A$ and $f x_j$ that neighbour, taking $f=1$ in both directions on the lifted tree. Let $\mathcal F$ be the list of these moves, with repetitions, and $U=\langle\mathcal F\rangle$. Then
\[
 |\mathcal F|\le dt,\qquad A=UB_i\quad(1\le i\le t),\qquad
 |B_i|=|B|,\qquad [B:C_*]\le d^{t-1}.
\]
All prime divisors of the orders of sections of vertex stabilizers in $J$ are at most $d$.
\end{lemma}

\begin{proof}
The orbit graph is connected. An edge between two orbits can be moved by $A$ to start at any prescribed vertex of the first, so the spanning tree lifts recursively. Each neighbour requires one label, also when $i=j$. Every neighbour of $u x_i$ ($u\in U$) is $u f x_j$ for a listed move $(i,f,j)$. Thus $\bigcup_i U x_i$ is nonempty and closed under adjacency, hence is the whole vertex set. Since $U\le A$, this gives $A x_i=U x_i$ and therefore $A=U B_i$. Normality of $A$ and transitivity of $J$ make all stabilizers in $A$ conjugate in $J$. In the pointwise stabilizer of $x_1,\ldots,x_{i-1}$ the orbit of $x_i$ has at most $d$ elements, since its parent is fixed. Multiplying gives the claimed index.

For the prime bound let $H_j$ be the pointwise stabilizer in $J$ of the ball of radius $j$ about a vertex $y$, so $H_0=J_y$. The actions of $H_j$ on the neighbour sets of vertices at distance $j$ have common kernel $H_{j+1}$. Hence $H_j/H_{j+1}$ embeds in a product of symmetric groups of degrees at most $d$. The last ball contains all vertices, with trivial kernel. The prime bound follows by multiplying orders, and passes to subgroups and their quotients.
\end{proof}

\begin{lemma}\label{lem:core-free-projections}
In Lemma~\ref{lem:tree-representatives} with $S$ nonabelian, there is an ordered list of surjective coordinate projections $\pi_q:A\to Q_q$ onto single factors or pairs of factors, with joint kernel $1$, such that for each $q$ some $i=i(q)$ has $\pi_q(B_i)$ core-free in $Q_q$ (containing no nontrivial normal subgroup of $Q_q$) and of order at most $|S|$. If every single-coordinate image is proper, only single coordinates are needed, with the common order bound of Theorem~\ref{thm:stabilizer}.
\end{lemma}

\begin{proof}
For a coordinate $c$, use it alone if some image of some $B_i$ there is proper. Simplicity then gives core-freeness. Otherwise every $B_i$ maps onto $S$ in coordinate $c$. The subgroup $S_c$ supported on $c$ is not contained in every $B_i$, since otherwise, being normal in $A$, it would fix every $A x_i$ pointwise. Choose $R=B_i$ not containing $S_c$. Since $R$ projects onto $S$ in coordinate $c$, the intersection $R\cap S_c$ is normal in $S_c$, hence trivial. Deleting $c$ therefore identifies $R$ with a subgroup $P$ of the remaining product, and reading the omitted coordinate defines an epimorphism $\phi:P\to S$.

A factorization argument also handles proper images among the remaining coordinates. Let $P\le G_1\times G_2$ map onto a nonabelian simple group. The kernels on $P$ of the two projections are commuting normal subgroups, so their images under the epimorphism are commuting normal subgroups of the simple group, and one of them is trivial. The epimorphism therefore factors through the corresponding projection. Splitting off one coordinate at a time shows that $\phi$ factors through the image of $P$ in a single remaining coordinate $c'$, since the empty product cannot surject. This image is a subgroup of $S$ mapping onto $S$, so equals $S$, and the induced map is an automorphism $\alpha$. Thus the pair $(c',c)$ projects $R$ onto $\{(s,\alpha(s)):s\in S\}$. An element $(s,\alpha(s))$ of a normal subgroup of $S^2$ contained in this graph satisfies $usu^{-1}=s$ for every $u\in S$, by conjugating the first entry alone. Since $Z(S)=1$, the pair image is core-free, and its order is $|S|$. Taking these tests for all coordinates in any fixed order gives joint kernel $1$.
\end{proof}

\begin{lemma}\label{lem:intersection-bound}
If $A$ is abelian, then $C_*=1$. If $S$ is nonabelian and the witnesses in Lemma~\ref{lem:core-free-projections} have orders at most $M$, then
\[
 |C_*|\le M^{2|\mathcal F|\lfloor\log d\rfloor}\le M^{2dTz}.
\]
\end{lemma}

\begin{proof}
For abelian $A$, stabilizers are constant on each $A$-orbit, so $C_*$ fixes every vertex. Otherwise write ${}^gL=gLg^{-1}$ and form the same filtration for every subgroup $L\le A$:
\[
 A^{(q)}=\bigcap_{p<q}\ker\pi_p,\qquad E_q(L)=\pi_q(L\cap A^{(q)}),\qquad \Upsilon_{q,i}=E_q(B_i).
\]
The successive kernels $L\cap A^{(q+1)}$ on $L\cap A^{(q)}$ end at $1$, so $|L|=\prod_q |E_q(L)|$. Also $A^{(q)}\triangleleft A$, hence $\Upsilon_{q,i}\triangleleft\pi_q(B_i)$ and $E_q({}^fL)={}^{\pi_q(f)}E_q(L)$.

For a move $(i,f,j)$ put $P=B_i$, $R={}^f B_j$ and $I=P\cap R$. Filtering $I$ gives $E_q(I)\le E_q(P)\cap E_q(R)$. Consequently
\[
 \prod_q[\Upsilon_{q,i}:\Upsilon_{q,i}\cap{}^{\pi_q(f)}\Upsilon_{q,j}]
 \le\prod_q\frac{|E_q(P)|}{|E_q(I)|}=[P:I]\le d,
\]
since $[P:I]$ counts the $P$-orbit of the neighbour $f x_j$. Exchanging $P$ and $R$ bounds the reverse product by $[R:I]\le d$, the orbit of $x_i$ at the other endpoint. Each stage with $\Upsilon_{q,i}\ne{}^{\pi_q(f)}\Upsilon_{q,j}$ contributes a factor of at least two to one of the products. So at most $2\lfloor\log d\rfloor$ stages per move have unequal groups.

At a stage with equal transported groups for every move, the tree identities make all $\Upsilon_{q,i}$ one subgroup $\Upsilon_q$. The remaining equalities show that $\pi_q(U)$ normalizes $\Upsilon_q$, and so does $\pi_q(B_i)$ by normality of $A^{(q)}$. Since $A=UB_i$, this gives $\Upsilon_q\triangleleft Q_q$, and the core-free witness forces $\Upsilon_q=1$. At every stage $E_q(C_*)\le\Upsilon_{q,i}$ for every $i$, so $|E_q(C_*)|\le M$ by that stage's witness. The product formula for $C_*$ now gives the result.
\end{proof}

\begin{lemma}\label{lem:stabilizer-bound}
With the hypotheses and choices of $M$ of Lemma~\ref{lem:intersection-bound},
\[
 |B|\le d^{t-1} M^{2dTz}\le\mathcal B(M),\qquad
 h\le d^{t(1+d)-1}|B|^{|\mathcal F|}\le\mathcal D(M).
\]
\end{lemma}

\begin{proof}
The first assertion follows from Lemmas~\ref{lem:tree-representatives} and~\ref{lem:intersection-bound}. The representatives and their neighbours form a connected set of at most $t(1+d)$ vertices. Order them starting at $v$, each adjacent to an earlier one. The pointwise stabilizer $H'$ of this set in $H$ has index at most $d^{t(1+d)-1}$ by multiplying successive orbit sizes. For $g\in H'$ and a move $(i,f,j)$ the conjugate $gfg^{-1}$ lies in $A$ and sends $x_j$ to $f x_j$, since $g$ fixes both. Exactly $|B_j|=|B|$ elements of $A$ do so. The tuple of these conjugates determines $g$. Two elements of $H'$ with equal tuples differ by an element centralizing $U$, which fixes each $U x_i$ pointwise and is the identity. Thus $|H'|\le |B|^{|\mathcal F|}$. The relaxations use $|\mathcal F|\le dT$ and $t\le T$.
\end{proof}

\subsection{A line with small orbit}\label{sec:small-orbit}

We make $b_d$ explicit and bound an orbit of lines in terms of the dimension and the primes dividing a projective group.

An admissible $b_d$ comes from the classification-based enumeration of Zavarnitsine \cite[\S2]{Z}, ``The algorithm,'' first unnumbered paragraph. For a finite set $\Pi$ of at least two primes it lists candidates with prime spectrum in $\Pi$: the sporadic groups, the alternating groups of degrees at least five below the next prime after $\max\Pi$, and the groups of Lie type with defining prime $s\in\Pi$, field exponent at most $\tau_s=\max_{p\in\Pi\setminus\{s\}}\ord_p(s)$ and Lie rank at most $\max(8,\tau_s)$. Take $u=\max(13,d)$ and for $\Pi$ all primes through $u$, so the relevant spectra lie in $\Pi$ and $\tau_s\le\max_{p\in\Pi}(p-1)<u$. Enlarge the list by all sporadic groups (orders as in the individual entries of Conway et al.\ \cite{Atlas}) and the small simple derived exceptions such as ${}^2F_4(2)'$, whether or not their primes lie in $\Pi$, and allow exponent and absolute rank up to $u$, twisted types included. The maximum of $60$, $d$ and the orders in this enlarged list is an admissible $b_d$, with no filtering by prime divisors.

For a numerical overestimate of the Lie orders, note that the defining prime and exponent are at most $u$, so the Steinberg scale $Q$ is at most $u^u$. For Suzuki and Ree groups this scale is the square root of the conventional field size. There are at most $4u^2+248$ roots, by the classical root counts $r(r+1)$, $2r^2$, $2r(r-1)$ in rank $r$ and the exceptional bound $240$. For a connected simple simply connected group with its Steinberg map, Geck and Malle \cite[\S\S1.6.1 and 1.6.4, Theorem~1.6.5 and Remark~1.6.6(a)]{GM} give the order of the fixed-point group as
\[
 Q^{N_+}\det(QI-\phi_0^{-1})\sum_{w\in\mathcal W^F}Q^{\ell(w)},
\]
where $N_+$ counts positive roots, $\phi_0$ has finite order on the character space of rank $r$, and $\mathcal W$ is the Weyl group. The determinant has absolute value at most $(u^u+1)^u$, the lengths are at most $N_+\le4u^2+248$, and $|\mathcal W|\le(4u^2+248)!$ by the faithful permutation of roots. Hence $(4u^2+248)!\,u^{2u(4u^2+248)}(u^u+1)^u$ bounds all the Lie orders, including the small derived subquotients, and one may take
\begin{equation}\label{eq:cutoff}
 b_d=\max\bigl\{(4u^2+248)!\,u^{2u(4u^2+248)}(u^u+1)^u,\ u'!,\ 60,\ d,\ |S'|\bigr\},
\end{equation}
where $u'$ is the first prime above $u$ and $S'$ runs through the sporadic groups.

\begin{lemma}\label{lem:small-orbit-line}
Let $V$ be a nonzero vector space of dimension at most $l$ over an algebraically closed field $\Omega$. If $G\le\GL(V)$ is finite and all prime divisors of the order of its projective image are at most $d$, then there is a one-dimensional subspace $L$ with $[G:G_L]\le a_l$.
\end{lemma}

\begin{proof}
First restrict to a minimal nonzero invariant subspace. Its projective image is a quotient of the original one, as scalars restrict to scalars, and a line requires no further index. We may thus suppose the action irreducible of dimension $n>1$, renaming its linear image $G$ and its projective image $P$. We shall pass, at index cost at most $n^3 b_d$, to a subgroup preserving a nonzero subspace of dimension at most $n/2$.

Here $P\ne1$, since otherwise every line is invariant. Let $\mathfrak N$ be a minimal nontrivial normal subgroup of $P$. If $\mathfrak N$ is abelian, the subgroup killed by any prime dividing $|\mathfrak N|$ is characteristic and nontrivial, so $\mathfrak N$ is elementary abelian. If $\mathfrak N$ is nonabelian, choose a minimal nontrivial normal subgroup $R$ of $\mathfrak N$. Its distinct $P$-conjugates are minimal normal in $\mathfrak N$, hence commute pairwise (their commutators lie in their trivial intersections), and their product is $\mathfrak N$ by minimality in $P$. Thus $R$ is nonabelian, and its center is trivial by minimality in $\mathfrak N$. Each conjugate meets the product of the others inside its center, so the product is direct. Every normal subgroup of $R$ is then normal in $\mathfrak N$, so $R$ is simple, and $P$ permutes these factors by conjugation.

Suppose $\mathfrak N$ elementary abelian of prime exponent $p$. Commutators of lifts in $G$ of $x,y\in \mathfrak N$ are scalars. They do not depend on the lifts, and since they are central the pairing is multiplicative in each entry, alternating and invariant under $P$. Its values are $p$th roots of unity.
\begin{itemize}
\item If $\Char\Omega=p$, the pairing is trivial. For each $x$ there is a unique representative in $\GL(V)$ with $p$th power $1$. Any lift has a scalar $p$th power, and a nonzero scalar has a unique $p$th root. These representatives commute, and by uniqueness they form a group normalized by $G$. They have a common nonzero fixed vector. To find one, take successive fixed spaces for generators, which are stable under the remaining generators and nonzero since $(\tilde x-1)^p=0$ for each such representative $\tilde x$. Their common fixed space is $G$-invariant, hence all of $V$, contradicting $\mathfrak N\ne1$.
\item Otherwise the radical of the pairing is $P$-invariant, hence all of $\mathfrak N$ or trivial. Each lift $\tilde x$ is semisimple, since $\tilde x^p$ is a nonzero scalar and the corresponding polynomial has distinct roots. If the radical is $\mathfrak N$, the lifts commute and admit a simultaneous eigenspace decomposition (diagonalize successively on the invariant eigenspaces). There are at least two summands, since not all lifts are scalar. The group $G$ permutes them because the preimage of $\mathfrak N$ is normal, and transitively because a sum over one orbit is invariant. Therefore fixing one summand costs index at most $n$, and its dimension is at most $n/2$.
\item If the radical is trivial, the lifts $\tilde x$ of distinct $x\in \mathfrak N$ are nonzero eigenvectors for distinct characters of $\mathfrak N$ acting by conjugation on $\End(V)$, the characters being given by the pairing. These vectors are independent by simultaneous diagonalization, so $|\mathfrak N|\le n^2$. Any nonidentity $x\in \mathfrak N$ has at most $n^2$ conjugates in $P$.
\end{itemize}

In the nonabelian case write $\mathfrak N=R^m$ as above. Since $|R|$ divides $|P|$, we have $|R|\le b_d$. Choose a prime $p\mid|R|$ different from $\Char\Omega$, possible because a nonabelian simple group does not have prime-power order, a nontrivial finite $p$-group having nontrivial center by the class equation. Taking an element of order $p$ in each factor gives $E\cong C_p^m$. Such elements exist by cyclically rotating the $p$-tuples of elements of $R$ with product $1$. Their number $|R|^{p-1}$ is divisible by $p$, so the number of constant tuples is divisible by $p$ and exceeds one. The same argument applies in the abelian case above. The conjugation action of $P$ on $\End(V)$ is faithful because only scalars commute with all matrix units. Thus $E$ acts faithfully, and simultaneously diagonalizing its commuting operators of exponent $p$ embeds it in $(\mu_p)^{n^2}$ of $p$th roots of unity. Hence $m\le n^2$. An element $x$ of order $p$ in one factor has its $P$-conjugates in the union of the factors, at most $n^2 b_d$ of them.

In both cases still requiring a dimension reduction, some $x\in P$ has a nonscalar semisimple lift $\tilde x\in G$ and at most $n^2b_d$ conjugates in $P$. The conjugates of $\tilde x$ in $G$ lying over one conjugate of $x$ are scalar multiples of one another with equal determinant, so there are at most $n$ of them. Hence $[G:C_G(\tilde x)]\le n^3b_d$. The centralizer preserves a smallest eigenspace of $\tilde x$, of dimension at most $n/2$ since $\tilde x$ has two or more eigenvalues.

Pull back the subgroup at each restriction and repeat. Its projective group is a quotient of a subgroup of the preceding one and satisfies the same prime bound. Each paid step at least halves the dimension, so at most $\lceil\log l\rceil$ steps of index at most $l^3 b_d$ suffice, and none if $l=1$.
\end{proof}

\subsection{Bounding projected stabilizers by short translates}\label{sec:short-translates}

We bound projected stabilizers using short translates of a line.

\begin{lemma}\label{lem:irreducible-model}
A nonabelian finite simple group $S$ with a faithful projective representation of degree at most $l$ over a field has one of degree $n\le l$ over the algebraic closure $\Omega$ of that field whose linear lift acts irreducibly.
\end{lemma}

\begin{proof}
Extending scalars preserves projective faithfulness. A matrix scalar over $\Omega$ was scalar already. In degree $m$ the preimage of $S$ in $\SL_m(\Omega)$ maps onto $S$ by rescaling determinants, with scalar kernel of order at most $m$, so it is finite. Take a composition series of its module. Each constituent defines a projective action of $S$, because the kernel acts by scalars. If every such action were trivial, the lift would be block upper triangular in an adapted basis with scalar diagonal blocks. This group is solvable. The diagonal quotient is abelian, and the kernel is upper unitriangular, the filtration by vanishing superdiagonals having additive successive quotients. A solvable group cannot map onto $S$, since $[S,S]=S$. Therefore some constituent has nontrivial projective action, which is faithful by simplicity. Its linear image is irreducible, as is any lift with the same projective image, since scalar multiples preserve the same subspaces.
\end{proof}

\begin{lemma}\label{lem:word-index}
In Lemma~\ref{lem:tree-representatives}, let $\rho:A\to S$ be a coordinate projection and fix $r$. For $\Delta=\rho(B_r)$, the symmetric set
\[
 \mathcal X=\Delta\cup\rho(\mathcal F)\cup\rho(\mathcal F)^{-1}
\]
generates $S$. A word $w$ of length at most $j$ in $\mathcal X$ satisfies $[\Delta:\Delta\cap{}^w\Delta]\le d^{2Tj}$.
\end{lemma}

\begin{proof}
Generation follows by projecting $A=UB_r$. For a move $(i,f,s)$ follow the tree from $x_r$ to $x_i$, then the edge to $f x_s$, and then the $f$-translate of the tree path from $x_s$ to $x_r$. This walk ends at $f x_r$ and has length at most $2(t-1)+1$. Reversing and translating by $f^{-1}$ gives the inverse case. The $B_r$-orbit of the endpoint is bounded by the number of walks of this length starting at $x_r$, which is at most $d^{2T}$. Thus $[B_r:B_r\cap{}^f B_r]\le d^{2T}$, and likewise for $f^{-1}$. Projection cannot increase the bound. The projected intersection lies in the intersection of the images, and passing to an image cannot increase an index. Generators in $\Delta$ have index one. Finally, for subgroups $L_1,L_2,L_3$ of a finite group,
\[
 [L_1:L_1\cap L_3]\le [L_1:L_1\cap L_2]\,[L_2:L_2\cap L_3],
\]
as one sees by intersecting all three and injecting the cosets of the triple intersection in $L_1\cap L_2$ into the cosets of $L_2\cap L_3$ in $L_2$. Apply this along the conjugates of $\Delta$ by successive prefixes of $w$, using invariance of indices under conjugation.
\end{proof}

\begin{lemma}\label{lem:translates}
Let $S$ be a nonabelian finite simple group acting faithfully and projectively irreducibly in degree $n\le l$ over an algebraically closed field $\Omega$, and suppose that $|S|>l!$. For any symmetric generating set $\mathcal X$ and any line $L$, one can choose at most $2l-1$ translates $wL$ by words $w$ of length at most $2l-2$ in $\mathcal X$ whose common stabilizer in $S$ is $1$.
\end{lemma}

\begin{proof}
Write $\mathcal L_j$ for the translates by words of length at most $j$. Their spans increase until full. Equality with the next span gives invariance under the generators, hence under $S$. Starting in dimension one, the span is full by $j=l-1$. Choose $n$ basis lines from $\mathcal L_{l-1}$ and put
\[
 E_j=\{\Lambda\in\End_\Omega(V):\Lambda L'\subseteq L'\text{ for every } L'\in\mathcal L_j\}.
\]
These decreasing spaces contain the scalars, and for $j\ge l-1$ they are diagonal in the chosen basis, of dimension at most $n$. Suppose $E_j=E_{j+1}$ for such $j$. For every generator $x$ with linear representative $\tilde x$,
\[
 E_{j+1}\subseteq\tilde x E_j\tilde x^{-1},
\]
because $x\mathcal L_j\subseteq\mathcal L_{j+1}$. Equality of dimensions gives invariance of $E_j$ under conjugation by $S$. In particular every element of $E_j$ preserves every translate of $L$. Group the basis vectors by equality of their diagonal entries for all $\Lambda\in E_j$. The spans of the classes are exactly the simultaneous eigenspaces for the distinct joint eigenvalue functions, and conjugation invariance shows that $S$ permutes them, since $\Lambda\tilde x=\tilde x(\tilde x^{-1}\Lambda\tilde x)$. This permutation action on at most $l$ spaces is trivial, since otherwise simplicity would embed $S$ into a group of order at most $l!$. Irreducibility then leaves one class, so $E_j$ is scalar. Thus the dimension drops strictly at every step from $l-1$ on until the scalars are reached. At most $l-1$ drops are possible, so $E_{2l-2}=\Omega\cdot1$.

Starting with just the basis lines, the preserving space is diagonal of dimension $n$. Whenever it is larger than the scalars, some line of $\mathcal L_{2l-2}$ cuts it down strictly, since the space preserving all of $\mathcal L_{2l-2}$ is scalar. Add at most $n-1$ such lines. Any element of $S$ fixing each selected line has a scalar representative, and so is the identity by faithfulness.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:stabilizer}]
Lemmas~\ref{lem:tree-representatives}--\ref{lem:stabilizer-bound} prove the bounds for $M=1$, $M=|S|$ and proper images. For the projective assertion, if $|S|\le\max(b_d,l!)$ take the bound with $M=|S|\le M_l$. Otherwise every $\Delta=\rho(B_r)$ is proper. Its prime divisors are at most $d$ by Lemma~\ref{lem:tree-representatives}, so $\Delta=S$ would imply $|S|\le b_d$. Take the finite determinant-one preimage of $\Delta$ in the representation of Lemma~\ref{lem:irreducible-model}. Lemma~\ref{lem:small-orbit-line} applies, the projective image being $\Delta$, and gives a line $L$ with $[\Delta:\Delta_L]\le a_l$, since the scalar kernel fixes every line. Apply Lemma~\ref{lem:translates} with the generating set $\mathcal X$ of Lemma~\ref{lem:word-index}. For each chosen line $wL$,
\[
 \begin{aligned}
 [\Delta:\Delta_{wL}]&\le [\Delta:\Delta\cap{}^w\Delta_L]\\
 &=[\Delta:\Delta\cap{}^w\Delta]\,[\Delta\cap{}^w\Delta:\Delta\cap{}^w\Delta_L]\\
 &\le d^{2T(2l-2)}[{}^w\Delta:{}^w\Delta_L]\le d^{2T(2l-2)}a_l.
 \end{aligned}
\]
The map from $\Delta$ to the product of the coset spaces is injective since the common stabilizer is trivial. Thus $|\Delta|\le(d^{2T(2l-2)}a_l)^{2l-1}$ for every coordinate and representative, as the proper-image case of Lemma~\ref{lem:intersection-bound} requires. Finally
\[
 \log M_l=\max\bigl\{\log b_d,\log(l!),
 (2l-1)[\lceil\log l\rceil(3\log l+\log b_d)+2T(2l-2)\log d]\bigr\}.
\]
Here $\log(l!)\le l\log l$ and $\log^2(2l)=O(l)$, so this is $O_{d,T}(l^2)$.
\end{proof}

\section{Large simple factors and curve quotients}\label{sec:large-factors}

We bound the vertex stabilizer and the genus of a curve quotient when a normal subgroup with few orbits is a power of a classical group of large rank or an alternating group of large degree, and deduce a bound for the number of vertices. Logarithms are binary. For a prime $s$ and a positive integer or finite group $X$, $|X|_s$ denotes the $s$-part of $X$ or of its order, and $|X|_{s'}=|X|/|X|_s$. Group actions are on the left, and ${}^uX=uXu^{-1}$.

Let $J$ act faithfully and transitively on a finite connected simple graph with $m$ vertices and valency at most an integer $d\ge2$. Write $H=J_v$ and $h=|H|$. Suppose that $A=S^\kappa\triangleleft J$, with $S$ nonabelian finite simple and $\kappa\ge1$, and that $A$ has $t\le T$ orbits, $T$ a positive integer. These are the \emph{graph hypotheses}. Let $n\ge m$. For the genus assertions assume also that $J$ acts faithfully on a smooth projective connected curve $W$ over an algebraically closed field, and put $\delta=(2g(W)-2)/|J|$. The characteristic of this field may differ from the defining characteristic of $S$. Put
\[
 z=\lceil\log d\rceil,\quad \vartheta\coloneqq d^{2T},\quad
 c=3dT\lceil\log(\vartheta\,\vartheta!)\rceil+27d,\quad
 C(x)=T(1+d)z+dT\bigl((T-1)z+2dTzx\bigr).
\]
For any $\beta\ge1$ put $w=\lceil\log\beta\rceil$, $c_1=c+w$, $c_2=C(c_1)$ and $c_3=C(4z+w)$. The proof of the decision theorem takes $\beta=1$, and any $\beta\ge1$, for instance $b_d$ of \eqref{eq:cutoff}, is allowed.

\begin{theorem}\label{thm:large-factors}
In each case below $g(W)\ge2$ when the curve is present.
\begin{enumerate}
\item If $S$ is classical of absolute rank $r\ge12$ with parameter $q$, a power of a prime $s$, of type $A_r$, ${}^2A_r$, $B_r$, $C_r$, $D_r$ or ${}^2D_r$, then $h\le q^{c_2r}$ and
\begin{equation}\label{eq:classical}
 \delta^{-1}\le Tq^{(c_2+144)r},\qquad \log_q n\ge r^2/32-c_2r.
\end{equation}
\item If $S=\Alt_b$ with $b\ge10$, then $h\le 2^{c_3 b}$ and
\begin{equation}\label{eq:alternating}
 \delta^{-1}\le T2^{(c_3+10)b},\qquad \log n\ge (b/2)\log(b/3)-c_3b.
\end{equation}
\item If $r\ge512(c_2+144)$, or in the second family $b\ge3\cdot 2^{18(c_3+10)}$, then $h\le n$ and $\delta^{-1}\le Tn^{1/8}$. If moreover
\begin{equation}\label{eq:comparison}
 n\delta\le 2g-2+\tfrac12 R\ell^2,\qquad \ell=1+\lfloor\log h\rfloor,\quad g,R\ge0,\quad \mathcal N=2+2g+R,
\end{equation}
then
\begin{equation}\label{eq:large-bound}
 n\le (256T\mathcal N)^{4/3}.
\end{equation}
\end{enumerate}
The bounds for $h$ and the lower bounds for $n$ use only the graph hypotheses. The bounds for $\delta^{-1}$ and \eqref{eq:large-bound} use the curve action, and \eqref{eq:large-bound} also uses \eqref{eq:comparison}.
\end{theorem}

Lemmas~\ref{lem:orbit-representatives}--\ref{lem:centralizer-genus} prove the graph and genus assertions, and Lemma~\ref{lem:path-comparison} gives \eqref{eq:comparison} for the graph of symmetric separable moves, realized with the crossing in Lemmas~\ref{lem:normal-closure}--\ref{lem:orbit-graph} and Proposition~\ref{prop:crossing}. The threshold $T$ is arbitrary, since the conditions concern only the type and size of the factor at the crossing.

\subsection{An estimate independent of multiplicity}\label{sec:multiplicity}

We first remove the number of simple factors from the stabilizer estimate.

\begin{lemma}\label{lem:orbit-representatives}
Under the graph hypotheses choose $x_1=v,\ldots,x_t$ representing the $A$-orbits along a spanning tree in the orbit graph, each new representative adjacent to its parent. Set $B_j=A_{x_j}$, $B=B_1$ and $C_*=\bigcap_j B_j$. Then
\[
 [J:A]=th/|B|\le Th,\qquad |S|^\kappa\le mh\le nh,\qquad [B:C_*]\le d^{t-1}.
\]
There is a list of at most $dt$ labelled edges $x_i\sim f x_j$, with $f\in A$, whose labels generate a group $U$ with $A=UB_j$ for every $j$. For each label $f$ and every $j$ one has $[B_j:B_j\cap{}^fB_j]\le\vartheta$. All primes dividing $h$ are at most $d$.
\end{lemma}

\begin{proof}
All $A$-orbits have size $|A|/|B|$ by normality and transitivity, and $|J|=mh$. A tree edge lifts from the chosen parent by translating some edge by $A$. Fixing the new vertices successively, each step has index at most $d$. At each $x_i$ list one label for each neighbour, using the identity for tree adjacencies. The union of the sets $Ux_j$ is closed under adjacency, hence is the whole graph, and as $U\le A$ this gives $Ux_j=Ax_j$.

For $x_i\sim f x_l$ and arbitrary $j$, walk from $x_j$ to $x_i$ in the tree, traverse the edge, and follow the $f$-translate of the tree path from $x_l$ to $x_j$. This walk of length at most $2t-1$ has at most $d^{2t-1}\le\vartheta$ images under $B_j$. Their endpoints form the orbit of $fx_j$, of size $[B_j:B_j\cap{}^fB_j]$. Finally, the pointwise stabilizers of the balls about $v$ decrease from $H$ to $1$. The stabilizer of the ball of radius $i$ acts on the neighbour sets of its vertices with kernel the next one, so each successive quotient embeds in a product of symmetric groups of degrees at most $d$.
\end{proof}

\begin{lemma}\label{lem:projection-bound}
In Lemma~\ref{lem:orbit-representatives} let $M\ge1$ bound the orders of all individual coordinate projections of all $B_j$. Then
\[
 |C_*|\le M^{2dTz},\qquad |B|\le d^{T-1}M^{2dTz},\qquad
 h\le \mathcal D(M)= d^{T(1+d)}(d^{T-1}M^{2dTz})^{dT}.
\]
In particular $M=|S|$ works. If all the projections are proper one may use a smaller common upper bound. If even one is full, the hypothesis already forces $M\ge |S|$.
\end{lemma}

\begin{proof}
The representatives are those of Lemma~\ref{lem:tree-representatives}, so Theorem~\ref{thm:stabilizer} applies. If one image is full, $M\ge |S|$ and its unrestricted estimate applies, and otherwise its version for proper images applies.
\end{proof}

\subsection{Displacing a normal prime subgroup}\label{sec:displacing}

We compare a subgroup with conjugates in order to bound its normal subgroup of prime-power order.

\begin{lemma}\label{lem:displacing}
Let $V$ have dimension $l\ge1$ over an algebraically closed field of characteristic $s>0$. Suppose that $\Delta\le\PGL(V)$ is finite and that $\Delta,\tau_1,\ldots,\tau_e$ together leave no nonzero proper subspace invariant. For an integer $\vartheta_0\ge1$ suppose that $[\Delta:\Delta\cap{}^{\tau_i}\Delta]\le\vartheta_0$ for every $i$. Then, for $P=O_s(\Delta)$,
\[
 |P|\le(\vartheta_0\,\vartheta_0!)^{el},\qquad |\Delta|\le(\vartheta_0\,\vartheta_0!)^{el}|\Delta|_{s'}^3.
\]
\end{lemma}

\begin{proof}
For one conjugator $\tau$ write $\Delta'={}^\tau\Delta$ and $E=\Delta\cap\Delta'$, whose two indices agree. The kernel $E_0$ of the action of $\Delta'$ on $\Delta'/E$ lies in $E$ and has index at most $\vartheta_0!$ in $\Delta'$. Now $P\cap E\le O_s(E)$, and $O_s(E)\cap E_0\le O_s(E_0)\le O_s(\Delta')={}^\tau P$ by normality and characteristicity. Intersecting first with $E$, then with $E_0$, gives $[P:P\cap{}^\tau P]\le\vartheta_0\,\vartheta_0!$.

Lift each finite projective $s$-group to its unique $s$-group of determinant one. The preimage of determinant one surjects, the field being algebraically closed, with central kernel of $l$-th roots of unity, of order prime to $s$, and its Sylow $s$-subgroup times this kernel has the full order. By uniqueness the lift is compatible with subgroups, intersections and conjugation. We use lifted groups for pointwise stabilizers below, and linear representatives of the conjugators.

For a finite linear group $\mathcal Q$ and a subspace $V_1$ put $\psi_{\mathcal Q}(V_1)=\log[\mathcal Q:\mathcal Q_{(V_1)}]$, the subscript denoting pointwise fixation. This function is increasing and submodular,
\[
 \psi_{\mathcal Q}(V_1+V_2)+\psi_{\mathcal Q}(V_1\cap V_2)\le \psi_{\mathcal Q}(V_1)+\psi_{\mathcal Q}(V_2),
\]
since the pointwise group of the sum is the intersection and that of the intersection contains the set product. For $\mathcal Q'\le \mathcal Q$ the difference $\psi_{\mathcal Q}(V_1)-\psi_{\mathcal Q'}(V_1)=\log[\mathcal Q:\mathcal Q']-\log[\mathcal Q_{(V_1)}:\mathcal Q'_{(V_1)}]$ is increasing, since for $V_1\subseteq V_2$ the cosets for $V_2$ inject into those for $V_1$.

For $\xi\ge0$ let $u_{\mathcal Q}(\xi)$ be the minimum of $\psi_{\mathcal Q}(V_1)-\xi\dim V_1$. Submodularity and modularity of dimension make the minimizers closed under sums, so there is a unique largest one $V_{\mathcal Q}$, invariant under the normalizer and equivariant under conjugation. For $\mathcal Q'\le \mathcal Q$ put $V_1=V_{\mathcal Q}$ and $V_2=V_{\mathcal Q'}$ at the same $\xi$. The increment of the $\mathcal Q'$-objective from $V_2$ to $V_1+V_2$ is at most its increment from $V_1\cap V_2$ to $V_1$, hence by monotonicity of the difference at most the corresponding nonpositive $\mathcal Q$-increment, and maximality gives $V_{\mathcal Q}\subseteq V_{\mathcal Q'}$.

The minimum $u_{\mathcal Q}$ is continuous and piecewise linear, vanishes at $0$, has slope $-\dim V_{\mathcal Q}$ off finitely many breaks, and eventually equals $\log|\mathcal Q|-\xi l$. Subtracting and integrating gives
\[
 \int_0^\infty(\dim V_{\mathcal Q'}-\dim V_{\mathcal Q})\,d\xi=\log[\mathcal Q:\mathcal Q'].
\]
The lifted $P$ fixes a nonzero vector. If $P\ne1$, a central element of order $s$ has an invariant nonzero fixed space, and we induct there on the quotient by that element. Testing a fixed line gives $V_P\ne0$ for $\xi>0$, and $V_P$ is $\Delta$-invariant. Unless $V_P=V$, some $\tau_i$ moves it, and then $V_{P^{(i)}}\supseteq V_P+\tau_iV_P$ for $P^{(i)}=P\cap{}^{\tau_i}P$ has larger dimension. Therefore
\[
 l-\dim V_P\le l\sum_{i=1}^e(\dim V_{P^{(i)}}-\dim V_P).
\]
Integrating, using $V_{\mathcal Q}=V$ for $\mathcal Q=1$ and $\xi>0$, we get $\log|P|\le l\sum_i\log[P:P^{(i)}]\le le\log(\vartheta_0\,\vartheta_0!)$.

Finally, by Mazurov and Zenkov \cite[Theorem~2]{MZ} every finite group has, for each prime $s$, at most three Sylow $s$-subgroups whose intersection is $O_s$. For $\Delta$, the cosets of the intersection inject into the product of the three coset sets, so $[\Delta:P]\le |\Delta|_{s'}^3$.
\end{proof}

\subsection{The numerical group estimates}\label{sec:numerical}

For classical groups we use the natural representation, and for alternating groups the action on letters.

\begin{lemma}\label{lem:classical-data}
For the classical groups of Theorem~\ref{thm:large-factors}, $S$ has a faithful irreducible projective representation over $\overline{\mathbb F}_s$ of dimension at most $2r+1$. It contains an embedded $\SL_u(q)$ for $3\le u\le\lfloor r/2\rfloor$, supported on at most $2u$ natural coordinates. For any prime $p\ne s$, with $m_S$ the largest element order and $f=\log_s q$,
\[
\begin{gathered}
 q^{r^2/32}\le |S|_{s'},\quad |S|\le q^{18r^2},\quad |S|_p\le q^{9r},\quad |S|_{s'}\ge |S|_s,\\
 m_S\le q^{9r},\quad |\Out(S)|\le12(r+1)f\le q^{2r}.
\end{gathered}
\]
\end{lemma}

\begin{proof}
We use the models of Li and Xia \cite[\S\S2.1--2.2.1 and remark~(ii) after Theorem~1.1]{LX} and Malle and Testerman \cite[Theorem~24.17 and Proposition~24.21]{MT}. In this rank range $S$ is a projective special linear or unitary group in dimension $r+1$, a projective symplectic group in dimension $2r$, or a projective $\Omega$ in dimension $2r+1$ ($q$ odd) or $2r$ (both signs), and for even $q$ we use $B_r(q)\simeq C_r(q)$. The unitary space is over $\mathbb F_{q^2}$, all others over $\mathbb F_q$. The Witt indices are $\lfloor(r+1)/2\rfloor$ for unitary, $r$ for symplectic and odd orthogonal, and $r,r-1$ for plus and minus even orthogonal groups. The first three come from the antidiagonal Hermitian matrix, a paired symplectic basis and the form $\sum_i x_i y_i+z^2$ in odd characteristic, and the signs specify the others. The orthogonal model uses the derived isometry group projectively. No simplicity exception of low rank occurs.

In the linear case act on $u$ coordinates. In the form cases choose $u$ hyperbolic pairs, and act by $\Xi\in\SL_u(q)$ on one side, by $\Xi^{-\top}$ on the other and trivially on the complement. This preserves the cross pairing (the field involution fixes $\Xi$), and in the quadratic case $x^{\top}y$ on the hyperbolic space, also in characteristic two. The image has determinant one and is perfect, as elementary transvections generate by row reduction and $[I+aE_{ij},I+E_{jk}]=I+aE_{ik}$ for distinct indices, with $[x,y]=xyx^{-1}y^{-1}$. It therefore lies in the derived group in the orthogonal case as well. A nonzero unused complement excludes every nonidentity scalar. This proves the block assertion, also for $q=2$.

For the irreducible model take the determinant-one preimage of the natural projective group over $\overline{\mathbb F}_s$. Its composition factors on the natural module give projective actions of $S$, since the kernel acts by scalars. If all were projectively trivial, the preimage would be block triangular with scalar diagonal blocks, hence solvable (the strictly upper unitriangular kernel is nilpotent), contradicting the nonabelian simple quotient. A nontrivial projective constituent is faithful by simplicity and irreducible by construction.

For $u=\lfloor r/2\rfloor$ the $s'$-part of the block order is $\prod_{i=2}^u(q^i-1)$, by counting ordered bases and dividing by $q-1$ for the determinant. Even after losing a factor $q-1$ it is at least $q^{u(u-1)/2-1}$, since $q^i-1\ge q^{i-1}$, and the exponent is at least $(r-1)(r-3)/8-1\ge r^2/32$ for $r\ge12$. For the other lower bound, by Mazurov and Zenkov \cite[Theorem~1]{MZ} a nonabelian finite simple group has two Sylow subgroups with trivial intersection at each prime dividing its order. Here $s$ divides the block order, and the set product has $|S|_s^2\le |S|$ elements.

The natural matrix group makes $S$ a section of $\GL_{3r}(q^2)$ by field extension and padding, so $|S|\le(q^2)^{(3r)^2}$. For $e_p=\ord_p(q^2)$ and $j_p=\lfloor3r/e_p\rfloor$, the $p$-part of the general linear order is
\[
 \prod_{i=1}^{3r}|q^{2i}-1|_p=|q^{2e_p}-1|_p^{j_p}\,|j_p!|_p\le q^{6r}2^{3r}\le q^{9r}.
\]
Only multiples of $e_p$ contribute. Raising $q^{2e_p}$ to an exponent prime to $p$ preserves the valuation of its difference from $1$ by the geometric sum, and raising to the power $p$ adds exactly one by the binomial expansion (for $p=2$, $e_p=1$ and $q^2\equiv1\pmod4$). Also $v_p(j_p!)\le j_p/(p-1)$ and $p\le 2^{p-1}$.

Every element of $S$ lifts to a matrix in $\GL_{3r}(q^2)$. The roots of each distinct irreducible factor $\varphi$ of its characteristic polynomial have order dividing $q^{2\deg\varphi}-1$, so the semisimple part has order at most $q^{2\sum\deg\varphi}\le q^{6r}$. The unipotent part is killed by the first power of $s$ at least $3r$, by the binomial identity for Jordan blocks, which is at most $3rs\le q^{3r}$. Orders do not increase under quotients.

Li and Xia \cite[\S2.2, Table~2.1]{LX} give in these ranks the outer orders
\[
\begin{array}{c|c}
 A_r,{}^2A_r & 2f\gcd(r+1,q-1),\quad 2f\gcd(r+1,q+1)\\
 C_r, B_r\ (q\text{ odd for }B_r)& f\gcd(2,q-1),\quad 2f\\
 D_r,{}^2D_r&2f\gcd(4,q^r-1),\quad 2f\gcd(4,q^r+1).
\end{array}
\]
Here $r\ge12$ excludes the rows for $A_1$, even-field $C_2$ and split $D_4$ with triality, and for even-field $B_r$ we use the row of $C_r$. These orders are at most $12(r+1)f\le q^{2r}$, as $12(r+1)\le2^r$ by induction from $12$, and $f\le q$.
\end{proof}

\begin{lemma}\label{lem:large-stabilizer}
Under the graph hypotheses, $h\le q^{c_2r}$ in the classical case and $h\le2^{c_3b}$ in the alternating case. The respective lower bounds for $\log_q n$ and $\log n$ in \eqref{eq:classical} and \eqref{eq:alternating} follow.
\end{lemma}

\begin{proof}
For a coordinate projection $\pi:A\to S$ put $\Delta=\pi(B_j)$. With $\Delta$, the projected labels of Lemma~\ref{lem:orbit-representatives} generate $S$, since $A=UB_j$. For each label $f$,
\[
 [\Delta:\Delta\cap{}^{\pi(f)}\Delta]\le [\Delta:\pi(B_j\cap{}^fB_j)]\le [B_j:B_j\cap{}^fB_j]\le\vartheta.
\]
Since $B_j$ lies in a conjugate of $H$, all primes dividing $|\Delta|$ are at most $d$. In the classical case Lemma~\ref{lem:classical-data}, used for at most $d$ primes, gives $|\Delta|_{s'}\le q^{9rd}$. In the irreducible model of $S$ from that lemma, $\Delta$ and the projected labels act jointly irreducibly. Lemma~\ref{lem:displacing} with $\vartheta_0=\vartheta$, $e\le dt\le dT$ and $l\le2r+1$ gives
\[
 |\Delta|\le(\vartheta\,\vartheta!)^{dT(2r+1)}q^{27rd}\le q^{cr}.
\]
This remains true for $\Delta=S$. Hence $M=q^{c_1r}$ is valid in Lemma~\ref{lem:projection-bound}, and $\log_q\mathcal D(M)\le C(c_1)r$ since $\log_q d\le z$ and $r\ge1$. Now $q^{r^2/32}\le |S|\le nh$ gives the lower bound in \eqref{eq:classical}.

In the alternating case $|\Delta|$ divides the part of $b!$ supported on primes $p\le d$. For such primes $v_p(b!)\le b/(p-1)$, while $v_p(d!)\ge\lfloor d/p\rfloor\ge d/(2p)$. Thus
\[
 \sum_{p\le d}\frac{\log p}{p-1}\le\frac4d\sum_{p\le d}v_p(d!)\log p
 =\frac4d\log(d!)\le4\log d,
\]
so $|\Delta|\le d^{4b}$, again even if $\Delta=S$. Lemma~\ref{lem:projection-bound} with $M=2^{(4z+w)b}$ gives $\log h\le C(4z+w)b$. Both choices of $M$ are at least $\beta$, so if $|S|\le\beta$ one may instead use $M=|S|$ in Lemma~\ref{lem:projection-bound}. The top $\lceil b/2\rceil$ factors of $b!$ are at least $b/2$, and for $b\ge10$ the remaining factorial absorbs the divisor $2$, so $nh\ge b!/2\ge (b/3)^{b/2}$, as required.
\end{proof}

\subsection{Centralizers and the genus estimate}\label{sec:centralizers}

To estimate the genus we choose a subgroup supported on a small part of a single simple factor and count its conjugation maps.

\begin{lemma}\label{lem:centralizer-genus}
Let a finite group $J$ act faithfully on a smooth projective connected curve $W$ over an algebraically closed field. If $L\le J$ contains two commuting perfect subgroups with nontrivial images in $L/Z(L)$, then $g(W/C_J(L))\ge2$ and
\[
 0<\delta^{-1}\le [J:C_J(L)]/2.
\]
If moreover $L\le A$ under the graph hypotheses, then $[J:C_J(L)]\le Th[A:C_A(L)]$.
\end{lemma}

\begin{proof}
As $L$ normalizes $C_J(L)$, it acts on the quotient, with kernel $C_J(L)\cap L=Z(L)$ by the fixed-field theorem for the faithful action of $C_J(L)$ on the function field. Thus the quotient carries two commuting nontrivial perfect automorphism groups. In genus zero, on the projective line, the centralizer of a nonidentity projective linear transformation permutes its one or two fixed points, the eigenlines of a nonscalar matrix. A one-point stabilizer is affine, hence solvable, and the setwise stabilizer of a pair has an abelian subgroup of index at most two. So a nonidentity element of the first group has solvable centralizer, excluding the second.

In genus one choose an origin $O$. The translations form a normal abelian subgroup with quotient the automorphisms fixing $O$, since $P\mapsto[P-O]$ identifies the points with $\Pic^0$ by Riemann--Roch (each class of degree one has exactly one effective divisor) and such automorphisms respect this group law. A finite group of automorphisms fixing $O$ is solvable, even in wild characteristic. Its action on the completed local ring at $O$ is faithful, as the function field embeds in the completed fraction field. The linear coefficient on a local parameter maps to the multiplicative group. Among substitutions $u\mapsto u+O(u^i)$, $i\ge2$, the coefficient of $u^i$ maps additively with kernel the next term. This filtration terminates on a finite group by faithfulness. Hence finite automorphism groups in genus one are solvable, again a contradiction.

The quotient map is separable of degree $|C_J(L)|$, and Riemann--Hurwitz with nonnegative different gives $2g(W)-2\ge |C_J(L)|(2g(W/C_J(L))-2)\ge2|C_J(L)|$. Finally $C_J(L)\cap A=C_A(L)$, and $[J:A]\le Th$ by Lemma~\ref{lem:orbit-representatives}.
\end{proof}

We apply Lemma~\ref{lem:centralizer-genus} to the two families. In a single classical factor take for $L$ the block $\SL_6(q)$ of Lemma~\ref{lem:classical-data}. The two triples of indices yield commuting subgroups $\SL_3(q)$, each nonabelian and perfect by the elementary commutator calculation, so neither lies in $Z(L)$. On the natural module, in a basis $e_i$ adapted to the block with dual forms $e_j^*$, each lifted block element has the form
\[
 I+\sum_{i,j\in I_0} a_{ij}\, e_i\otimes e_j^*,\qquad |I_0|\le12.
\]
Conjugation on $L$ by an element of $S$ with lift $\tilde y$ is determined by the data $\tilde ye_i$, $e_j^*\tilde y^{-1}$ on these indices, and these maps number $[S:C_S(L)]$. Since the natural dimension is at most $3r$, there are at most $(q^2)^{24\cdot3r}=q^{144r}$ possible data. The other factors of $A$ centralize $L$, so $[A:C_A(L)]=[S:C_S(L)]$, with no factor for permutations. Lemmas~\ref{lem:large-stabilizer} and~\ref{lem:centralizer-genus} give $\delta^{-1}\le Thq^{144r}/2$, proving \eqref{eq:classical}.

In one alternating factor let $L$ be the product of the alternating groups on two disjoint five-letter sets. These groups are perfect, since $3$-cycles generate (pair the transpositions of an even word, splitting a disjoint pair by a repeated transposition joining their supports), and the commutator of $(12)(45)$ and $(23)(45)$ is a $3$-cycle, whose relabellings give every $3$-cycle. Both images modulo the center are nontrivial. Fixing the ten letters pointwise centralizes $L$, so $[A:C_A(L)]\le b^{10}\le2^{10b}$, and Lemmas~\ref{lem:large-stabilizer} and~\ref{lem:centralizer-genus} give \eqref{eq:alternating}.

\subsection{Exact input for the path comparison}\label{sec:path-comparison}

The comparison for the original class depends on the length of paths detecting the full kernel on blocks.

\begin{lemma}\label{lem:path-comparison}
Suppose that a finite group $G$ acts faithfully on a smooth projective connected curve $Y$ over algebraically closed constants and transitively on the $n$ vertices of a connected simple graph $\Gamma$. For a vertex $x$ put $g=g(Y/G_x)$. For a directed edge $(y,y')$ take the two maps from $Y/(G_y\cap G_{y'})$ to $Y/G_y$ and $Y/G_{y'}$. Let $R$ bound the sum of their different degrees over directed edge orbits, counting both projections. On the graph of orbits of a normal subgroup of $G$ let $D$ be the full permutation kernel on blocks, $J=G/D$, $W=Y/D$, $\delta=(2g(W)-2)/|J|$, and $h$ the order of a block stabilizer in $J$. Then \eqref{eq:comparison} holds, even with $\ell(\ell-1)$ in place of $\ell^2$.
\end{lemma}

\begin{proof}
The blocks are the $D$-orbits, since $D$ contains the original normal subgroup and preserves each block. So each quotient adjacency is visible from every vertex of its source block, by translating an edge by $D$. Discarding loops and repeated edges gives a connected graph with a faithful transitive action of $J$.

Write $\mathcal K_i(v)$ for the pointwise stabilizer in $J$ of the ball of radius $i$ about $v$. If $\mathcal K_{i+1}(v)=\mathcal K_i(v)$, then $\mathcal K_i(v)\le\mathcal K_i(v')$ for every neighbour $v'$. The orders agree by transitivity, so the plateau holds at every vertex, and by connectedness it is a common subgroup fixing all vertices. Each nontrivial step thus drops by a factor of at least two, and at radius $\ell$ the stabilizer is trivial. Starting with the stabilizer of the block of $x$, fix further vertices of this ball, each decreasing the current group, until it is trivial. This takes at most $\lfloor\log h\rfloor=\ell-1$ vertices and gives that many paths of length at most $\ell$, lifted from $x$ by visibility.

For $\sigma\ne1$ let $\iota(\sigma)$ be the sum over its fixed points $\mathfrak p$ on $Y$ of $\ord_{\mathfrak p}(\sigma(u)-u)$ for a local parameter $u$, and set $\iota(1)=0$. Then $\mathfrak d(E)=\sum_{\sigma\in E}\iota(\sigma)$ is the different degree of $Y\to Y/E$. At a point with stabilizer $I\le E$ the completed extension is totally ramified with group $I$, the residue field being algebraically closed, and the norm $u_0$ of $u$ is a parameter below. The polynomial $\prod_{\sigma\in I}(\theta-\sigma(u))$ has coefficients in the power series ring below, with constant term $\pm u_0$. Differentiating at $\theta=u$ with respect to $u$ shows that $du_0/du$ is the product of $u-\sigma(u)$ over $1\ne\sigma\in I$ times a unit, since the partial derivative in $u_0$ has constant term $\pm1$ at $\theta=u_0=0$. Its order is the local different exponent, since the cokernel on completed differentials is generated by $du$ modulo $(du_0/du)\,du$, and the chain rule gives the tower rule. Riemann--Hurwitz follows by taking degrees of the divisor of a pulled-back meromorphic differential, which adds these exponents to the pullback divisor.

Applying it to $D$ and $G_x$, with $n=|G|/|G_x|$, gives
\[
 n\delta-(2g-2)=\frac{\mathfrak d(G_x)-\mathfrak d(D)}{|G_x|}
 \le\frac1{|G_x|}\sum_{\sigma\in G_x\setminus D}\iota(\sigma).
\]
This does not require $D\le G_x$. Each such $\sigma$ moves a chosen endpoint block, hence the endpoint of its lifted path. Charge $\sigma$ to the first edge $(y,y')$ of that path from a fixed to a moved vertex. By the tower rule the total weight at an edge occurrence is at most
\[
 \mathfrak d(G_y)-\mathfrak d(G_y\cap G_{y'})=|G_y\cap G_{y'}|\deg\Diff\bigl(Y/(G_y\cap G_{y'})\to Y/G_y\bigr).
\]
Divide by $|G_x|=|G_y|$. Reversal permutes the directed orbits and exchanges the two projection degrees, so the first-projection sum is at most $R/2$, self-reverse orbits included, and there are at most $\ell(\ell-1)$ occurrences.
\end{proof}

Here $n$ is the number of vertices of $\Gamma$, which in the proof of the decision theorem is the generic class size, not the number of blocks, and the path comparison enters only \eqref{eq:large-bound}.

\subsection{Cutoffs and conclusion}\label{sec:cutoffs}

For large rank or degree the lower bounds for $n$ dominate the other estimates.

\begin{proof}[Proof of Theorem~\ref{thm:large-factors}]
The first two assertions were proved after Lemma~\ref{lem:centralizer-genus}. For the third, compare the exponents in \eqref{eq:classical} and \eqref{eq:alternating}. For $r\ge512(c_2+144)$ and $b\ge3\cdot2^{18(c_3+10)}$, respectively,
\[
 r/32-c_2\ge16(c_2+144)-c_2\ge8(c_2+144),\qquad
 \tfrac12\log(b/3)-c_3\ge9(c_3+10)-c_3\ge8(c_3+10).
\]
So \eqref{eq:classical} or \eqref{eq:alternating} and Lemma~\ref{lem:large-stabilizer} give $h\le n$ and $\delta^{-1}\le Tn^{1/8}$. For $x\ge0$, $(1+x)^2 2^{-x/8}$ is maximized at $x=16/\ln2-1$, with value $256\cdot2^{1/8}/(\mathrm e^2(\ln2)^2)<256$, since $\mathrm e>5/2$, $\ln2>1/2$ and $2^{1/8}<3/2$. As $\ell\le1+\log n$, this gives $\ell^2\le256 n^{1/8}$. Using \eqref{eq:comparison} gives
\[
 n\le Tn^{1/8} \mathcal N\ell^2\le256T\mathcal N n^{1/4},
\]
which proves \eqref{eq:large-bound}. The exponent $1/8$ may be replaced by any $\eta>0$ by imposing $r/32\ge c_2+(c_2+144)\max(1,1/\eta)$ or $\frac12\log(b/3)\ge c_3+(c_3+10)\max(1,1/\eta)$, respectively.
\end{proof}

In these two families Lemma~\ref{lem:centralizer-genus} excludes genus zero and one. In the proof of the decision theorem (Section~\ref{sec:decision}) the other simple factors are handled by combining the vertex-stabilizer bounds of Section~\ref{sec:stabilizers} with an upper bound for the genus of the quotient curve.

\section{The decision theorem}\label{sec:decision}

This section proves Theorem~\ref{thm:decision}. We compute from the input an integer $N$ bounding every class if the diagram is finite, and then decide by one test at radius $N$. Section~\ref{sec:paths} passes from paths to a curve with a faithful group action, and Sections~\ref{sec:low-genus}--\ref{sec:large-factors} prove the three estimates for this action that yield $N$. Throughout we use the given transcendence basis and the elimination procedure of Lemma~\ref{lem:elimination}.

\subsection{Computing the parameters}\label{sec:parameters}

A path through several labelled curves can be studied on one curve by recording its returns to one label. We bound the degrees, genera and differents of the resulting maps.

\begin{lemma}\label{lem:parameters}
For each pure block one can compute a root curve $X$, distinct integral directed moves in $X\times X$ off the diagonal, closed under transposition, and integers $a,d,\bar g,\bar R$ with the following properties. The root diagram is defined over a joint extension $K'$ with $[K':F_{\rm pr}(\mathbf t)]\le a$. The integer $d\ge2$ bounds the sum of the first degrees of the normalized moves, $\bar g$ bounds $g(X)$, and $\bar R$ bounds the sum of the degrees of \emph{both} differents over all these directed moves. If $N$ bounds the class sizes of the root, then $N\sum_i\deg_1 \mathcal T_i$ bounds the class sizes of the block, where $\mathcal T_i$ is the full tree path relation from $X$ to $C_i$.
\end{lemma}

\begin{proof}
Apply Lemmas~\ref{lem:path-spaces}--\ref{lem:root}, testing chart formulas by Lemma~\ref{lem:elimination}, and include the reversed arrows and the identities. We keep every component of every tree path, compose a tree path, one arrow and a reversed tree path, and retain the distinct integral images other than the whole diagonal. These have separable projections, and their smooth models keep every special endpoint. The degree of a separable projection is the largest number of distinct geometric points in a fibre. Finite flatness gives the upper bound and the \'etale locus attains it. We find it by testing successive lower bounds until the first failure. The certificates of item~\ref{item:models} in Section~\ref{sec:bounded-radius} include birational plane models for $X$ and for the normalized moves. By item~\ref{item:tables} there, all these data lie over one finite extension, obtained by extending the previous table at each step, and its displayed total degree is $a$.

For an integral plane curve of degree $e_0$, the genus of its smooth model is at most $(e_0-1)(e_0-2)/2$. Indeed, its Hilbert polynomial is $\binom{j+2}2-\binom{j-e_0+2}2=e_0 j+1-(e_0-1)(e_0-2)/2$, and normalization adds to the structure sheaf a sheaf of nonnegative finite length, which raises the Euler characteristic by that length. If the smooth model of a move has genus at most $g^+$, separable Riemann--Hurwitz bounds the different degree of each of its legs by $2g^+-2$ plus twice the degree of the leg, because the target genus is nonnegative. Summing these bounds gives $\bar R$. No finiteness assumption was used.
\end{proof}

\subsection{The finite case and the order of the stabilizer}\label{sec:finite-case}

The graph on a finite generic class can have a large vertex stabilizer. We pass to a quotient on which a normal product of simple groups has few orbits, keeping an estimate for the original class size.

\begin{lemma}\label{lem:crossing-quotient}
Fix the parameters of Lemma~\ref{lem:parameters}, and compute $T=T_\chi(a,d)$ by Theorem~\ref{thm:low-genus}. If the root is finite with geometric generic size $n>T$, there are a finite connected simple graph with $T<m\le n$ vertices and valency at most $d$, a group $J$ acting faithfully and transitively on it, and a faithful action of $J$ on a smooth projective connected curve $W$ of genus at least two. For some finite simple group $S$ there is a normal subgroup $1\ne A=S^\kappa\triangleleft J$ with at most $T$ orbits. Write $h=|J_v|$, $\ell=1+\lfloor\log_2 h\rfloor$ and $\delta=(2g(W)-2)/|J|$. Then
\begin{equation}\label{eq:class-comparison}
 |J|=mh\le nh,\qquad n\delta\le 2g(X)-2+\tfrac12\bar R\ell(\ell-1).
\end{equation}
\end{lemma}

\begin{proof}
Lemmas~\ref{lem:class-curve} and~\ref{lem:normal-closure} give the exact separable class map, the curve $Y$ of its normal closure, the Galois group $G$ and the graph $\Gamma$ on the $n$ embeddings. A directed edge orbit represented by $(y,y')$ has smooth model $Y/(G_y\cap G_{y'})$, because its two coordinates generate the compositum of the two vertex fields. So $\bar R$ budgets this graph, not a parametrizing span of possibly higher degree.

Apply Lemmas~\ref{lem:marked-lifts} and~\ref{lem:orbit-graph} and Proposition~\ref{prop:crossing} with the singleton starting partition and coefficient field $K'$. For \emph{every} $\sigma\in\Aut(k/K')$ the lift to $Y$ is $\sigma$-semilinear, and its conjugation on $G$ agrees with that of a graph lift fixing the inclusion vertex. Take a chief series below $G$ relative to the finite permutation group generated by $G$ and these lifts. At the first term with more than $T$ orbits, let $D$ be the \emph{full} block kernel in $G$, and put $J=G/D$, $W=Y/D$. The preceding term supplies $A$. The lifts descend, with the same conjugations on the quotient, and fix the block of the inclusion. If $g(W)\le1$, all hypotheses of Theorem~\ref{thm:low-genus} hold and $|J|\le T$, impossible since $|J|\ge m>T$. Finally, Lemma~\ref{lem:path-comparison}, applied upstairs to $Y$, $G$ and this block partition, gives \eqref{eq:class-comparison}, since $Y/G_x$ is the smooth model of $x(k(X))$ and so $g(Y/G_x)=g(X)$. The elements charged in the proof of Lemma~\ref{lem:path-comparison} lie in $G_x\setminus D$, whether or not $D\le G_x$.
\end{proof}

\begin{lemma}\label{lem:stabilizer-alternative}
From $d$ and $T$ one can compute an integer $\bar h$ such that in Lemma~\ref{lem:crossing-quotient} either $h\le\bar h$ or
\begin{equation}\label{eq:large-case}
 n\le (256T\mathcal N_*)^{4/3},\qquad \mathcal N_*=2+2\bar g+\bar R.
\end{equation}
\end{lemma}

\begin{proof}
Use the constants of Section~\ref{sec:large-factors} with $\beta=1$. Explicitly, put
\[
\begin{aligned}
 z&=\lceil\log_2 d\rceil,\quad \vartheta\coloneqq d^{2T},\quad c=3dT\lceil\log_2(\vartheta\,\vartheta!)\rceil+27d,\\
 C(x)&=T(1+d)z+dT((T-1)z+2dTzx),\quad c_2=C(c),\quad c_3=C(4z),\\
 r_0&=512(c_2+144),\qquad b_0=3\cdot2^{18(c_3+10)}.
\end{aligned}
\]
If $S$ is classical of absolute rank $r\ge r_0$, or alternating of degree $b\ge b_0$, then by Lemma~\ref{lem:crossing-quotient} the hypotheses of Theorem~\ref{thm:large-factors} hold, including the comparison \eqref{eq:comparison} with $g=\bar g$ and $R=\bar R$, because $g(X)\le\bar g$ and $\ell(\ell-1)\le\ell^2$. Its conclusion \eqref{eq:large-bound} is then \eqref{eq:large-case}. The defining characteristic of $S$ and the characteristic of the curve are unrelated.

Otherwise we use the classification of finite simple groups \cite{GLS} in the form of Li and Xia \cite{LX}, \S\S2.1--2.2.1 and Remark~2.1, by which a nonabelian finite simple group is alternating, one of the $26$ sporadic groups, or of Lie type, the Tits group included. Put
\begin{equation}\label{eq:stabilizer-cutoff}
 l=\max(248,2r_0+1),\qquad
 \bar h=\mathcal D\big(\max\{1,b_0!,b_d,M_l\}\big),
\end{equation}
where $\mathcal D$ and $M_l$ are those of Theorem~\ref{thm:stabilizer}, and $b_d$ is the cutoff of Section~\ref{sec:small-orbit}, taken, as in the enumeration there, to include all sporadic groups and the finitely many small derived exceptions regardless of their primes. Theorem~\ref{thm:stabilizer} applies with $M=1$ if $S$ is cyclic of prime order, whatever the prime, with $M=|S|\le b_0!$ for alternating groups of degree below $b_0$, and with $M=|S|\le b_d$ for the groups in the finite lists. For the remaining classical groups the natural projective degree is at most $2r_0+1$, using the symplectic model for $B_r$ over fields of even order and the image of the derived group in the orthogonal cases.

For the other Lie types take the simply connected group with its Steinberg map and use Malle and Testerman \cite{MT}, Corollary~24.13, Theorem~24.17 and Proposition~24.21. Outside the small exceptions the fixed group is perfect and simple modulo its center, which is the fixed part of the algebraic center, and its image under the compatible central isogeny to the adjoint group is the quotient by this fixed kernel. The exceptions to perfection and to simplicity modulo the center are $\SL_2(2)$, $\SL_2(3)$, $\SU_3(2)$, $\Sp_4(2)$, $G_2(2)$, ${}^2B_2(2)$, ${}^2G_2(3)$, ${}^2F_4(2)$, and their simple derived groups lie in the finite list used in \eqref{eq:stabilizer-cutoff}. We may therefore restrict to $S$ the projectively faithful action of the ambient adjoint group on its Lie algebra, whose dimensions $14,52,78,133,248$ for $G_2,F_4,E_6,E_7,E_8$ are the rank plus the number of roots. The twisted groups use the same ambient groups or $B_2$ and $D_4$, of dimensions $10$ and $28$ (root data and types as in Geck and Malle \cite[\S\S1.2 and 1.4--1.6]{GM}). These cover the Suzuki groups, both Ree families and triality. The torus has both zero and nonzero root weights, so the projective action is nontrivial even in bad characteristic, and its reduced kernel is normal, with trivial identity component by simplicity, hence finite. A connected group centralizes a finite normal subgroup, since its conjugacy orbits there are connected, and the adjoint center is trivial, so the kernel is trivial on geometric points. Lemma~\ref{lem:irreducible-model} passes to an irreducible constituent, so the projective bound of Theorem~\ref{thm:stabilizer} with $M_l$ applies in defining characteristic, uniformly in the field size and in $\kappa$. All cases in \eqref{eq:stabilizer-cutoff} use the same increasing function $\mathcal D$.
\end{proof}

\begin{lemma}\label{lem:bounded-genus}
Let $W$ be a smooth projective connected curve of genus $g$ with $2\le g\le U$ over an algebraically closed field. Every finite group acting faithfully on $W$ has order at most
\[
 C_U=(6U)^{25U^2}.
\]
\end{lemma}

\begin{proof}
Let $\mathcal K$ be a canonical divisor, and put $s_W=5g-5$ and $e_W=6g-6$. By Riemann--Roch and duality $3\mathcal K$ has $s_W$ independent sections and separates subschemes $\mathcal Z$ of length two, since $\mathcal Z-2\mathcal K$ has negative degree when $\deg\mathcal Z\le2$. Its complete linear system embeds $W$ in $\mathbb P^{s_W-1}$ with degree $e_W$. Every automorphism acts projectively through this system, and faithfully because the map is an embedding.

Forms of degree $e_W$ cut out $W$ set-theoretically. For a point outside $W$, take a hyperplane through it not containing $W$, a second hyperplane through it avoiding the finitely many points of the first intersection, and a third linear form nonzero at the point. They define a plane projection on $W$ and at the point, and the image of $W$ misses that of the point. This image is a curve, since a constant map would pull $\mathcal O(1)$ back to a trivial bundle instead of one of degree $e_W$, and pulling back a general line shows that its degree is at most $e_W$. Its plane equation, pulled back and multiplied if necessary by a power of the third form, is a form of degree $e_W$ vanishing on $W$ but not at the point. Fix a finite basis of the forms of degree $e_W$ vanishing on $W$.

In the projective space of matrices, of dimension $s_W^2-1$, require each of these forms to vanish on $W$ after substitution of the matrix. Restriction to $W$ imposes linear conditions on a form, so these are homogeneous equations of degree $e_W$ in the matrix entries. On the invertible open they say exactly that $W$ is preserved, since an inclusion of integral curves is an equality here. This stabilizer has dimension zero. Indeed, give it its reduced structure. Its tangent space at the identity acts by global vector fields on $W$, which vanish because the tangent bundle has degree $2-2g<0$. The tangent space acts on $W$ because each transformed equation vanishes at each point of $W$ identically on the reduced stabilizer, so differentiation gives tangent vectors to $W$. An infinitesimal matrix inducing the zero field maps every line of $W$ into itself, so $W$ lies in the union of its projective eigenspaces, hence in one by irreducibility, and the matrix is scalar because $W$ spans. Translation gives dimension zero everywhere.

The number of isolated solutions is at most $e_W^{s_W^2-1}$. Starting with the ambient space, at each step retain the components already in the common locus, and intersect each other component with one general linear combination of the equations vanishing identically on none of them, which exists because the field is infinite. A proper hypersurface cut of degree $e_W$ of an integral projective component of positive dimension has sum of component degrees at most $e_W$ times its degree, by the difference of Hilbert polynomials for multiplication by the form (component multiplicities are positive), and a point not in the locus is removed. After $s_W^2-1$ cuts every isolated solution is among the point components, as no retained component of positive dimension contains it. This holds even in the presence of components of singular matrices. The group embeds in the stabilizer, so its order is at most $e_W^{s_W^2-1}\le(6U)^{25U^2}=C_U$.
\end{proof}

\begin{proposition}\label{prop:affirmative-bound}
For the root of Lemma~\ref{lem:parameters} compute
\[
 L_0=1+\lfloor\log_2\bar h\rfloor,\qquad \mathcal N_0=2+2\bar g+\bar R L_0^2,
 \qquad U=2+\bar h\mathcal N_0,
\]
\begin{equation}\label{eq:affirmative-bound}
 N=\max\{T,\ \lceil(256T\mathcal N_*)^{4/3}\rceil,\ \mathcal N_0C_U\}.
\end{equation}
If the root is finite, then all its geometric classes have size at most $N$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:stabilization} the maximal class size is the geometric generic size $n$, and we may assume $n>T$ and that \eqref{eq:large-case} fails. Then Lemmas~\ref{lem:crossing-quotient} and~\ref{lem:stabilizer-alternative} give $h\le\bar h$, hence $\ell\le L_0$, and \eqref{eq:class-comparison} with $g(X)\le\bar g$ gives $n\delta\le\mathcal N_0$. Since $m\le n$,
\[
 2g(W)-2=\frac{mh}{n}\,n\delta\le\bar h\mathcal N_0.
\]
Consequently $2\le g(W)\le U$, and Lemma~\ref{lem:bounded-genus} gives $|J|\le C_U$. Hence $\delta\ge2/C_U$ and $n\le\mathcal N_0C_U/2$. This last step uses the factor $n$, not merely $m$, in \eqref{eq:class-comparison}. The quantities in \eqref{eq:affirmative-bound} are computed without knowing whether the system is finite, approximating logarithms by comparison with powers of two and the fractional power by comparison of integer cubes.
\end{proof}

\subsection{Executing the decision}\label{sec:executing}

A bound conditional on finiteness gives a radius at which one test separates finite systems from infinite ones.

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
For each pure root, use Proposition~\ref{prop:radius-test} to test whether some starting point has $N+1$ distinct tagged endpoints within distance $N$, counting the starting point itself. By Lemma~\ref{lem:path-spaces} we may equivalently test the geometric generic ball. A positive test rules out finiteness by Proposition~\ref{prop:affirmative-bound}. Conversely, in a class of size greater than $N$ each ball with at most $N$ vertices has an edge to its complement, so the next ball has at least one more vertex. Starting with one vertex at radius zero, we find at least $N+1$ vertices by radius $N$.

The same argument gives stabilization on the generic fibre. If the list has at most $N$ members at radius $N$, two successive lists coincide. Composition then gives equality at every larger radius, and Lemma~\ref{lem:path-spaces} gives equality after specialization. With no moves the list is constant from radius zero. Thus the test terminates, even for a diagram with an infinite class.

Suppose that all pure roots pass the test. In each block use its own value of $N$ in Lemma~\ref{lem:parameters}, and take the maximum of the resulting block bounds, or $1$ for an empty diagram. For $s$ extra pairs, multiply this maximum by $2s+1$. Indeed, a new class is a union of old classes, and if it contains more than one of them, each contains one of the $2s$ endpoints. Adding edges cannot make an infinite system finite.

Apply Proposition~\ref{prop:radius-test} at this final bound to the original diagram with all the extra pairs, since an extra pair may be invisible on the generic fibre. Taking the reduced structure removes path multiplicities, although individual special fibres may be nonreduced.

For a finite pure block, Lemma~\ref{lem:class-curve} guarantees that the required maps exist. Enumerate smooth projective integral models and nonconstant maps as in item~\ref{item:models}, testing equality of fibres by Lemma~\ref{lem:elimination}. For each map test also for a point where the tangent map is nonzero, using smooth local charts. This is equivalent to nonvanishing of the generic differential, hence to separability, by the exact sequence of differentials of fields over the perfect field $k$. The search terminates because the maps exist. With arbitrary extra pairs the output is the reduced relation itself.
\end{proof}

\subsection{Scope and coefficient models}\label{sec:scope}

We extend the input convention and identify the information about the coefficients on which the decision depends.

The curves may also be given by reduced projective models, provided that the maps on the normalized geometric components are nonconstant and separable. Split the components and normalize as in item~\ref{item:models}, using for a vertex the same certificates for a smooth model together with a birational map to the given model. A map from a smooth component to a singular target lifts to the normalization of the target by the function-field correspondence, and we find the lift by testing its composite with the normalization map.

Normalizing a source is surjective and preserves all pairs of endpoints. At a singular vertex we also identify any two branches above the same point. Since normalization is an isomorphism off a finite set, only finitely many pairs are added, and we enumerate them and certify completeness by Lemma~\ref{lem:elimination}. Each class downstairs is then the image of a class upstairs, whose size is at most that of the former times the largest fibre of normalization, so the two systems are finite together. Equations downstairs are obtained by projecting the closed relation along the finite normalization maps.

\begin{corollary}\label{cor:named-basis}
In fixed characteristic, even for opaque elements of an algebraically closed field, arithmetic and equality suffice for the decision and the integer bound if a finite algebraically independent tuple $\mathbf t$ is named and the input coefficients are promised to be algebraic over $F_{\rm pr}(\mathbf t)$. In particular this holds with a named finite transcendence basis of the ambient field.
\end{corollary}

\begin{proof}
We enumerate the finite extension tables over $F_{\rm pr}(\mathbf t)$ as in item~\ref{item:tables}. For each table we enumerate tuples of coordinate vectors for \emph{all} the coefficients, interleaving the searches so that every candidate is tested, and ask whether some field elements representing the basis satisfy the multiplication and unit identities and give the supplied coefficients in these coordinates. Lemma~\ref{lem:elimination} decides this existential ring formula with the named parameters by arithmetic and equality alone. Algebraic independence ensures that the base field embeds by evaluation, and every unital homomorphism from the enumerated field is injective.

The coefficients are finitely many and algebraic over the base field, so by item~\ref{item:tables} some table passes the test. We apply Theorem~\ref{thm:decision} to that symbolic table without choosing a witnessing embedding. By Lemma~\ref{lem:elimination} every radius test has the same truth value in the ambient field under every such embedding, so the decision and the integer bound apply to the original input.

The path test with the original parameters yields a Boolean description. To obtain equations on an affine chart, write the result in disjunctive form with pieces $\varpi_1=\dots=\varpi_\iota=0$, $\varpi_0\ne0$. The closure of each piece is defined by the elimination ideal of $(\varpi_1,\ldots,\varpi_\iota,1-\upsilon\varpi_0)$ in the original variables, $\upsilon$ being a new variable, by the Nullstellensatz, since a polynomial vanishing on the projection has a power in this ideal before contraction. Elimination commutes with extension of scalars by flatness, and finite unions of these closures recover the closed relation. Thus equations over the field of the named inputs exist. To find them, enumerate finite lists over that field and test equivalence on the chart by Lemma~\ref{lem:elimination}.
\end{proof}

Naming a transcendence basis is essential, and knowing only that the coefficient field is finitely generated does not suffice. Theorem~\ref{thm:opaque} in Section~\ref{sec:obstructions} shows that even a negative answer need not be semidecidable when the only named constants form a finite list and the field contains an element transcendental over them, with opaque arithmetic and first-order truth tests. In each characteristic there is also a computable algebraically closed field in which access to codes does not suffice for a decision, an assertion about the choice of presentation.

Theorem~\ref{thm:decision} concerns uniform boundedness. An infinite system may have finite exceptional classes, as scalar multiplication on the projective line shows. The action on points also differs from transport on a line or vector bundle. A scalar on the fibres of a line bundle over the identity may have infinite order while every point is fixed. In the examples of Section~\ref{sec:obstructions} the scalar acts directly on the points of the projective line, independently of any section ring or descent of sections.

\section{Two obstructions}\label{sec:obstructions}

This section proves Proposition~\ref{prop:obstructions}. Let $k$ be an algebraically closed field of characteristic $\chi$. On a finite disjoint union of projective curves over $k$ consider finitely many pairs of finite separable maps $a_e,b_e$ from a curve $D_e$ to specified components. For each algebraically closed extension $\Omega/k$ take the equivalence relation generated by
\[
a_e(w)\sim b_e(w),\qquad w\in D_e(\Omega).
\]
These are ordinary classes. Paths run in either direction, and no data on lines or vectors are retained. As in the Introduction, the input is finite if one integer bounds all class sizes for all $\Omega$. Equations and maps are given by finite expressions in coefficients. We consider valid inputs, so recognizing curves and checking the promises are not part of the problem. For the geometric antecedents see Bella\"iche~\cite{Be}, Theorem~2.2.1 and Remarks 2.2.4--2.2.5 and 3.2.2 (journal numbering), and for earlier work on the complexity of scalar torsion in computable fields see Stoltenberg-Hansen and Tucker~\cite{ST}, introduction and \S3.

\subsection{The reduction}\label{sec:reduction}

A single coefficient on the projective line suffices to encode the torsion problem.

\begin{lemma}\label{lem:scalar}
Let $u\in k^\times$. On one copy of $\mathbb P^1_k$ take the span $\mathbb P^1_k\leftarrow\mathbb P^1_k\to\mathbb P^1_k$ with legs $a=\mathrm{id}$ and $b=f_u$, where
\[
f_u([X:Y])=[uX:Y].
\]
Put $m_u=\ord(u)$, allowing $m_u=\infty$. Over every algebraically closed extension of $k$, the points $0$ and $\infty$ have singleton classes and every other class has size $m_u$. The least uniform bound, if finite, is $m_u$. A nonconstant morphism $\psi\colon \mathbb P^1_k\to\mathbb P^1$ with $\psi a=\psi b$ exists exactly when $m_u<\infty$, and then its least possible degree is $m_u$.
\end{lemma}

\begin{proof}
Both legs are isomorphisms, hence finite and separable. A step multiplies the affine coordinate by $u$ or $u^{-1}$, and both steps fix $0$ and $\infty$. For $z\ne0,\infty$ the class consists of the points $u^jz$ with $j\in\mathbb Z$, and $u^iz=u^jz$ precisely when $u^{j-i}=1$. No such equality changes under extension of scalars, which gives the claims on class sizes, including $u=1$. An equalizing morphism $\psi$ is constant on each class, so the class of $1$ lies in a single fibre. A nonconstant $\psi$ has at most $\deg\psi$ distinct points in each fibre, because a nonzero linear combination of the two coprime homogeneous forms of degree $\deg\psi$ defining $\psi$ cuts out the fibre. Hence $m_u<\infty$ and $\deg\psi\ge m_u$. For $m_u<\infty$ the map $[X:Y]\mapsto[X^{m_u}:Y^{m_u}]$ attains this bound.
\end{proof}

On this family the uniform bound, the finiteness of every class and the finiteness of the class of the point $1$ all hold exactly when $m_u<\infty$. Adding the inverse graph and the diagonal changes nothing. The two maps must land on the \emph{same} target. Between distinct labelled copies a single isomorphism pairs points into classes of size two. Allowing \emph{different} nonconstant maps $\psi_1,\psi_2$ with $\psi_1a=\psi_2b$ always succeeds here, with $\psi_1=f_u$ and $\psi_2=\mathrm{id}$. Thus the negative results also apply to the existence of a \emph{common} equalizing map but do not follow from a test for a core with two maps.

Every algebraically closed field contains infinitely many roots of unity. For every prime $r\ne\chi$ the derivative of $\theta^r-1$ is nonzero at each root, so there are $r$ distinct roots, all but $1$ of order $r$. Thus even the least bounds of finite inputs are unbounded at fixed genus and bidegree.

\subsection{Finite tests and terminating programs}\label{sec:opaque}

A terminating computation on a transcendental coefficient uses only finitely many tests. We show that some root of unity gives the same answers.

\begin{theorem}\label{thm:opaque}
Let $\mathcal A$ be a finite list of allowed constants in $k$, and write $F_{\rm par}$ for the field generated by $\mathcal A$ and the prime field. If $k$ has an element transcendental over $F_{\rm par}$, then no deterministic terminating program of the following kind decides finiteness on the inputs of Lemma~\ref{lem:scalar}. It may perform arbitrary discrete computation, copy field elements, use $+,-,\times,/$ (division by nonzero denominators), and ask equality or any finite first-order ring truth query with register parameters. Field elements are opaque. No other operation extracts discrete information or supplies new field constants.
\end{theorem}

\begin{proof}
Take $v\in k$ transcendental over $F_{\rm par}$ and the input of Lemma~\ref{lem:scalar} with $u=v$, given by a fixed template with coefficient $v$. Since roots of unity are algebraic over the prime field, a correct run halts with the answer no by Lemma~\ref{lem:scalar}. Follow this one finite run symbolically, replacing $v$ by a variable $\theta$. Every field element computed along the branch is a rational function in $\theta$ over $F_{\rm par}$. Require that $\theta\ne0$, that all denominators used are nonzero, and that all tests have their recorded results. Substituting the rational functions into a query gives a ring formula on this domain. A fraction $\alpha_1/\alpha_2$ is represented by a new variable $y$ with $\alpha_2y=\alpha_1$ and $\alpha_2\ne0$, existentially quantified around the query. A query answered false is negated. The resulting finite conjunction holds at $\theta=v$. By induction on the instructions, any value of $\theta$ satisfying it replays the whole branch, including the discrete choices of which formulas to ask next.

By Lemma~\ref{lem:elimination} this conjunction holds outside a finite subset of $k$, hence at some root of unity. There the program again answers no, whereas Lemma~\ref{lem:scalar} requires yes. The same argument rules out a program that halts with rejection on every negative instance and never rejects a positive instance.
\end{proof}

In a field of infinite transcendence degree the hypothesis of Theorem~\ref{thm:opaque} holds for every finite list $\mathcal A$. Such fields exist in every characteristic, for instance the algebraic closure of a rational function field in infinitely many indeterminates. This proves Proposition~\ref{prop:obstructions}\ref{item:opaque}, even for adaptive programs. After arbitrary discrete computation such a program may copy field elements, perform field arithmetic and choose its next equality or first-order ring test on the basis of all previous answers.

\subsection{A single computable field, even with visible codes}\label{sec:coded}

We now encode an undecidable set in the orders of a computable sequence of field elements. A computable presentation of a field has a decidable set of natural-number codes, one for each element, with computable field operations and equality. We construct such a presentation directly, in every characteristic, without deciding membership in an embedded subfield.

\begin{lemma}\label{lem:admissible}
Let $F_{\rm pr}$ be the prime field of characteristic $\chi$, and work in an algebraically closed field $\Omega_\chi$ of characteristic $\chi$. A finite constraint $\Theta$ is a conjunction of polynomial equations and inequations over $F_{\rm pr}$ in finitely many names. For an ordered sublist $\mathcal Y$ of these names, call $(\Theta,\mathcal Y)$ admissible if the projection of the solution set of $\Theta$ to the coordinates in $\mathcal Y$ contains
\[
\mathcal U_P=\{w\in\Omega_\chi^{|\mathcal Y|}:P(w)\ne0\}
\quad\text{for some }0\ne P\in F_{\rm pr}[\mathcal Y].
\]
For $\mathcal Y$ empty this means satisfiability. Admissibility is decidable. Assume for the two remaining assertions that $(\Theta,\mathcal Y)$ is admissible. One can decide any polynomial equation over $F_{\rm pr}$ in the names in one of the two directions while retaining admissibility. Moreover, for any $x\in\mathcal Y$ one can effectively find $n\ge1$ such that
\[
(\Theta\land x^n=1,\ \mathcal Y\setminus\{x\})
\]
is admissible.
\end{lemma}

\begin{proof}
A nonzero polynomial over an infinite field is nonzero somewhere, by induction on the number of variables using a nonzero coefficient and the univariate root bound. Consequently any two such principal opens intersect (take the product). Apply Lemma~\ref{lem:elimination} to existentially quantify all names outside $\mathcal Y$. In the resulting Boolean combination declare a polynomial zero just when it is identically zero in $F_{\rm pr}[\mathcal Y]$. This evaluation agrees with the formula throughout the principal open defined by the product of the finitely many nonzero test polynomials. Thus it is true exactly for admissible pairs, and it is computable by prime-field arithmetic. For an added equation or its negation, the union of the two new projections is the old projection. If both new evaluations were false, both new projections would miss the intersection of their two test opens, which itself meets the old open $\mathcal U_P$. Hence one side works.

For the specialization write $\mathcal Y=(x,\mathcal Y')$ up to permutation and take $P(x,\mathcal Y')$ as in the definition. Some coefficient of $P$ in its expansion in monomials in $\mathcal Y'$ is a nonzero polynomial in $x$. Choose a root of unity $\zeta\in\Omega_\chi$ avoiding its finitely many roots (Section~\ref{sec:reduction}). Then $P(\zeta,\mathcal Y')\ne0$ as a polynomial, and for $n=\ord(\zeta)$ the new projection contains the set where $P(\zeta,\mathcal Y')$ does not vanish. Although the coefficients of $P(\zeta,\mathcal Y')$ may lie in $\Omega_\chi$, this open meets every principal open defined by a nonzero polynomial over $F_{\rm pr}$. The new evaluation therefore cannot be false, so the new pair is admissible. Search $n=1,2,\ldots$ by the decision procedure, which needs no encoding of $\zeta$.
\end{proof}

\begin{theorem}\label{thm:coded}
For each $\chi$ there are a computably presented algebraically closed field $\mathbb L$ of characteristic $\chi$ and a computable sequence $u_i\in\mathbb L^\times$ such that
\[
u_i\text{ is torsion}\quad\Longleftrightarrow\quad
i\in\mathcal H\coloneqq\{i:\text{machine }i\text{ halts on input }i\}.
\]
In particular Proposition~\ref{prop:obstructions}\ref{item:codes} holds, even when the algorithm can compute witnesses for every satisfiable finite first-order request.
\end{theorem}

\begin{proof}
Use names $x_i$ for the desired elements, a disjoint infinite supply of auxiliary names $y_j$, and all formal ring terms in these names and $0,1$. Starting from the empty conjunction and the empty list $\mathcal Y$, we enlarge a finite constraint $\Theta$ while keeping $(\Theta,\mathcal Y)$ admissible. Whenever a name $x_i$ first appears, impose $x_i\ne0$ and append $x_i$ to $\mathcal Y$. This replaces the old open by its product with the punctured affine line. New auxiliary names impose no restrictions and never belong to $\mathcal Y$.

At stage $s=0,1,\ldots$ introduce $x_s$ if needed. Then take the $s$-th requirement in an effective enumeration of requirements of three kinds, introducing any names it mentions before acting. For a pair of terms, decide their equality or inequality by Lemma~\ref{lem:admissible} and append the chosen condition. For a term $\tau$, impose $\tau(\tau y-1)=0$ for a fresh auxiliary name $y$. For a monic polynomial of positive degree with term coefficients, impose that a fresh auxiliary name is a root. Fresh means unused anywhere so far, including in the current requirement. The last two kinds preserve the full old projection, because a zero element needs no inverse, a nonzero element has one, and a monic polynomial of positive degree has a root in $\Omega_\chi$. Finally simulate the machines $i\le s$ on their own indices for $s$ steps. For every observed halt with $x_i$ still in $\mathcal Y$, apply the specialization of Lemma~\ref{lem:admissible} and remove $x_i$ from $\mathcal Y$, one name at a time. Removed names never return to $\mathcal Y$. Each stage terminates, and every halt is eventually treated.

Every finite subset of the resulting constraints has a simultaneous realization in $\Omega_\chi$, since it lies in some admissible stage. Declare two terms equivalent when their equality is affirmed at their scheduled test. Every pair receives an answer effectively, by running the construction to that test. Contradictory answers, failures of transitivity or of compatibility with a ring operation would each be witnessed by finitely many conditions with no common solution in $\Omega_\chi$. Thus the relation is a decidable congruence. For the same reason the quotient satisfies every ring identity, has $1\ne0$ and characteristic $\chi$, and satisfies each imposed equation and inequation, since an opposite decision would already contradict a finite stage. It has no zero divisors, since $\tau\tau'=0$ with $\tau\ne0$ and $\tau'\ne0$ would likewise be a finite contradiction. The inverse requirements make the quotient a field, and the monic requirements, after division by the leading coefficient, give a root of every nonconstant polynomial. Hence the quotient $\mathbb L$ is algebraically closed.

Represent each congruence class by its least term code, found by scanning codes up to the code of a given term. This makes the set of representatives decidable and the arithmetic computable, and inverses of nonzero elements are found by enumeration. Let $u_i$ be the representative of $x_i$. All $u_i$ are nonzero. If machine $i$ halts, the specialization forces a power of $u_i$ to equal $1$. If machine $i$ never halts, $x_i$ remains in $\mathcal Y$ from its introduction on. Affirming $x_i^n=1$ for some $n\ge1$ would then confine the projection to the zero set of the nonzero polynomial $x_i^n-1$, which contains no nonempty principal open. Thus each such equality is denied, which proves the equivalence.

By Lemma~\ref{lem:elimination}, first-order formulas with parameters given by codes are decidable in $\mathbb L$. A witness request is answered by first testing existence and, if the answer is yes, enumerating tuples and testing the formula until a witness is found. These are computable operations, not extra oracles. The map from $i$ to the graph of $f_{u_i}$ is computable, so a decider for finiteness on these graphs would decide $\mathcal H$ by Lemma~\ref{lem:scalar}. This is impossible. A machine that on input $i$ loops if a putative decider says $i\in\mathcal H$ and halts otherwise contradicts the decider at its own index.
\end{proof}

\subsection{Consequences and boundaries}\label{sec:consequences}

The two obstructions concern different forms of access to the coefficient field.

\begin{corollary}\label{cor:semidecision}
With first-order tests one can semidecide finiteness of ordinary classes for the diagrams of this section. On the fixed presentation of Theorem~\ref{thm:coded}, even on the scalar family of Lemma~\ref{lem:scalar}, no total computable function of the input gives a valid upper bound for all finite inputs, with arbitrary output on the others.
\end{corollary}

\begin{proof}
For $N=1,2,\ldots$ test whether some vertex has $N+1$ distinct vertices, counting itself, within undirected distance $N$. This is a finite first-order test, obtained by quantifying vertices and arrow points along paths of length at most $N$, taking finite disjunctions over component labels and orientations, and using affine charts for projective coordinates. By Lemma~\ref{lem:elimination} it reduces to polynomial tests on the coefficients, so its truth is unchanged in algebraically closed extensions. A class of size greater than $N$ contains such a ball. If some point of the class lies outside the ball of radius $N$ about a vertex, the first $N$ steps of a shortest path to it exhibit $N+1$ distinct vertices, and otherwise the ball is the whole class. Conversely, such a ball lies in a class of size greater than $N$. Halt affirmatively at the first negative ball test. On scalar inputs one can enumerate powers of $u$ until one equals $1$. A total bound function would turn this last search into a decision, by testing the powers up to its output, contradicting Theorem~\ref{thm:coded}.
\end{proof}

On the fixed presentation the set of finite scalar inputs is computably enumerable and receives a many-one reduction from $\mathcal H$. Its complement admits no semidecision, since running the two searches in parallel would decide it. This is stronger than the absence of a bound in terms of genus and bidegree alone.

\begin{proposition}\label{prop:named-basis-torsion}
Suppose that $k$ is algebraic over $F_{\rm pr}(\mathbf t)$ for a \emph{given} finite transcendence basis $\mathbf t$. In fixed characteristic, torsion of $u\in k^\times$ is decidable by arithmetic and equality with $\mathbf t$ named. In particular, in finite transcendence degree the scalar obstruction does not apply if a basis may be hardwired.
\end{proposition}

\begin{proof}
Enumerate nonzero $Q(\mathbf T,X)\in F_{\rm pr}[\mathbf T,X]$ until $Q(\mathbf t,u)=0$. Algebraicity and clearing denominators guarantee termination. Choose a nonzero coefficient $q(X)\in F_{\rm pr}[X]$ of $Q$ in its expansion in monomials in $\mathbf T$. Write $\mathbf t=(t_1,\ldots,t_{\#\mathbf t})$. If $u$ is torsion, it is algebraic over $F_{\rm pr}$ and $\mathbf t$ stays algebraically independent over $F_{\rm pr}(u)$. Algebraicity of some $t_j$ over $F_{\rm pr}(u,t_1,\ldots,t_{j-1})$ would by transitivity imply algebraicity over $F_{\rm pr}(t_1,\ldots,t_{j-1})$. Hence torsion forces $q(u)=0$. If this fails, reject. Otherwise $e_q\coloneqq\deg q\ge1$ bounds $[F_{\rm pr}(u):F_{\rm pr}]$.

In characteristic $p$ the field $F_{\rm pr}(u)$ is then finite, so accept. In characteristic zero suppose that $u^{m_u}=1$. Every power $u^j$ then has a monic minimal polynomial over $\mathbb Q$ of degree at most $e_q$ dividing $X^{m_u}-1$ in $\mathbb Q[X]$. Both monic factors of such a factorization are integral. To see this, write each as a primitive integer polynomial divided by its positive leading coefficient. The product of primitive polynomials is primitive by reduction modulo each prime, so the product of the two denominators is $1$. All complex roots are $m_u$-th roots of unity, of modulus $1$, so by the elementary symmetric formulas each coefficient has absolute value at most $2^{e_q}$. There are at most $\sum_{i=1}^{e_q}(2^{e_q+1}+1)^i$ such monic polynomials, each with at most $e_q$ roots in $k$. Thus in the torsion case $u$ has at most $e_q$ times this many distinct powers, and we test powers through that bound.
\end{proof}

Over $\overline{\mathbb F}_p$ the scalar test always succeeds. For algebraic numbers given by their minimal polynomials over $\mathbb Q$, a degree bound suffices by the proof. Corollary~\ref{cor:named-basis} extends the named-basis test to arbitrary diagrams in fixed characteristic by searching for a joint presentation. It suffices to name an algebraically independent tuple over whose rational function field all the coefficients are algebraic.

The distinction here is between the field generated by the coefficients and the information available about its generators. Every finite list generates a finitely generated field, but even computable codes for its elements need not yield an effective presentation of that field. Indeed, the presentation of Theorem~\ref{thm:coded} admits no uniform extraction of an evaluable transcendence basis for the field generated by a single $u_i$. Such a basis would decide torsion by the proof of Proposition~\ref{prop:named-basis-torsion}, which uses only the algebraicity of $u_i$ over the basis field. In the joint presentation of Theorem~\ref{thm:decision}, in contrast, the basis and the arithmetic data are part of the input.

\section{Common fields}\label{sec:common-fields}

We prove Theorem~\ref{thm:common-field}, which relates the intersection $F$ of the pullback fields to the classes of the steps on $X_k$, and we compute $F$ in Theorem~\ref{thm:computing-field}. The classes determine the separable degree of $E/F$, whereas the inseparable degree has to be recovered from the individual maps. Throughout, $X$, $D_1,\dots,D_s$, $f_i$, $E$, $F_i$, $F$, $P_i$, $P$, $k$, steps and the generic class are as in the Introduction.

For the algorithms, $K$ is a specified finite extension of the rational function field of the prime field in a named finite transcendence basis, given by a basis and multiplication table or an equivalent effective tower. The equations, the maps and all further data are given in one joint presentation, or with compatible embeddings into one such field. We use the arithmetic of this table, the algorithms of Section~\ref{sec:paths}, and the computation of $F$ in Section~\ref{sec:computing-field}. Geometric operations take place in finite extensions inside one algebraic closure, and we may enlarge the presented field, updating its degree. For applications over a larger field of constants, the presentation maps into that field with the intended coefficients. The fact that finitely many unspecified complex numbers generate a finitely generated field does not supply these data, and by the example of the two reflections in the Introduction, separate abstract presentations need not determine even the answer.

\begin{proof}[Proof of Theorem~\ref{thm:common-field}]
By geometric integrality, $E\otimes_K K'$ is a domain for every extension $K'/K$. All the intermediate tensor products embed in it, and for algebraic $K'/K$ they are fields. In particular $K$ is relatively algebraically closed in $E$, since a nontrivial finite simple constant extension would split or acquire nilpotents over $k$. Tensoring the kernel of $E\to\bigoplus_i E/F_i$ with $k$ gives $kF=\bigcap_i kF_i$. For a finite inclusion of intermediate fields, a basis persists after tensoring and localizing at the nonzero elements of the smaller tensor product, because the resulting finite-dimensional domain over a field is a field. The separable and the purely inseparable parts of a tower keep these properties, so both indices persist under extension of constants.

Write $M=k(X)$. Over the perfect field $k$ there are subfields $L_i\subseteq M$ with $kF_i=L_i^{P_i}$ and $M/L_i$ separable. In characteristic $p>0$, let $r$ be the largest integer with $kF_i\subseteq M^{p^r}$, and let $L_i$ consist of the $p^r$-th roots in $M$ of the elements of $kF_i$. Every Frobenius index of a one-variable function field over $k$ equals $p$, and the maximality of $r$ leaves an element of $L_i$ with nonzero differential. Hence $M/L_i$ is separable and $p^r=P_i$. Purely inseparable maps are bijective on geometric points. The steps are therefore given by \emph{all} normalized reduced components of the self-fibre products of the separable maps with function fields $L_i\subseteq M$. Their two projections are separable by base change at the generic point, and they contain all special pairs because normalization is surjective. In computations the roots are taken on field generators over finite coefficient extensions, by testing successive power membership in $M$, and the number of extractions is bounded by the original degrees.

We next describe $L\coloneqq\bigcap_i L_i$ by embeddings. The argument uses only that $M$ is a finitely generated field of transcendence degree one over $k$ and that each $M/L_i$ is finite separable, so it applies also when $M/k$ is not geometrically integral. Fix an algebraic closure $\overline M$ of $M$, and join two $k$-embeddings $M\to\overline M$ when they agree on some $L_i$. Let $\mathcal C$ be the component of the identity. If $L$ contains an element $t$ transcendental over $k$, then every member of $\mathcal C$ fixes $t$, so $\mathcal C$ is finite because $M/k(t)$ is finite. Conversely, let $\mathcal C$ be finite. For $u\in M$ let $\mu_u$ be the monic polynomial whose roots are the \emph{distinct} values $\sigma(u)$, $\sigma\in \mathcal C$. An automorphism $\tau$ of $\overline M$ fixing some $L_i$ pointwise permutes $\mathcal C$, since $\tau|_M$ is a neighbour of the identity and composition with $\tau$ preserves adjacency. Each value $\sigma(u)$ is separable over every $L_i$. Indeed, along a chain $\mathrm{id}=\sigma_0,\sigma_1,\dots,\sigma_c=\sigma$ in $\mathcal C$, consecutive fields $\sigma_t(M)$ and $\sigma_{t+1}(M)$ are finite separable over a common subfield $\sigma_t(L_j)=\sigma_{t+1}(L_j)$, so by induction the compositum of $\sigma_0(M),\dots,\sigma_c(M)$ is finite separable over $M$, and hence over $L_i$. The coefficients of $\mu_u$ are therefore separable over $L_i$ and fixed by every automorphism of $\overline M$ over $L_i$, so they lie in $L_i$. Hence $\mu_u\in L[Z]$, and every $u\in M$ is a root of a separable polynomial over $L$ of degree at most $|\mathcal C|$. Consequently $M/L$ is finite separable and $L$ contains an element transcendental over $k$. Finally, $\mathcal C$ is the set of all $L$-embeddings of $M$. Every member of $\mathcal C$ fixes $L$, by induction along a chain, and for a primitive element $\theta$ of $M/L$ all $L$-conjugates of $\theta$ are roots of $\mu_\theta$.

For the steps on $X_k$, the members of $\mathcal C$ correspond exactly to the generic points reached from the geometric generic point. Lemmas~\ref{lem:path-spaces}, \ref{lem:stabilization} and~\ref{lem:class-curve} give stabilization and the exact separable class map. The reduced endpoint relations of words of bounded length are finite flat over the source, without vertical components, and equality on the generic fibre forces equality of the reduced relations. After stabilization the generic fibre is that of $L$, and the reduced relation agrees with the separable fibre product over the smooth model of $L$, since both are the closure of this generic fibre. Thus $L=q^*k(Q)$ and $[M:L]=n$, which also bounds the special classes. Now let $u\in\bigcap_i kF_i$, and choose $i_0$ with $P_{i_0}=P$. Then $u=v^P$ with $v\in L_{i_0}$. For each $i$ we have $u=w^{P_i}$ with $w\in L_i$, so $v^{P/P_i}=w$ by injectivity of Frobenius. As $v$ is purely inseparable over $L_i$ and $M/L_i$ is separable, $v\in L_i$. Hence $v\in L$ and $u\in L^P$. Conversely $L^P\subseteq L_i^{P_i}$ for every $i$, because $P_i$ divides $P$. This proves $kF=L^P$, and with the persistence of indices it proves \eqref{eq:indices}. If the generic class is infinite, then $F=K$, since a nonconstant common function would bound every class by its degree. The power formula holds only geometrically. For $K=\mathbb F_p(a)$, $E=K(x)$ and $f_1(x)=x^p$, the field $F=K(x^p)$ contains $a$, but $K(x)^p$ does not.

After any extension of constants, generic finiteness and the finite generic size persist, by the same reduced word relations over a common algebraically closed overfield, and a strict increase of a finite generic count would persist as well. The new intersection contains the extended old one. In the finite case both have index $nP$ by \eqref{eq:indices} and the basis argument, so they coincide. If the generic class is infinite, both are the new field of constants.

To find a common function, enumerate tuples of rational expressions on the targets over the original field $K$, testing definedness, nonconstancy and agreement of the pullbacks. A witness $u$ makes $E/K(u)$ finite. For each $i$, close the span of $1$ over $K(u)$ under multiplication by a list of generators of $F_i$, retaining the expressions. The stable finite-dimensional domain is a field, hence equal to $F_i$. Intersecting these spans by linear algebra gives a basis of $F$ over $K(u)$, of dimension $[E:K(u)]/(nP)$. The basis, the unit, the multiplication table and the recorded expressions give the presentation of $F$ and its inclusions, and the indices can also be read off from the finite extension so computed.

For the assertion on rational generators, let $K\subsetneq A\subseteq K(z)$, and choose $u=a_1(z)/a_2(z)\in A$ in reduced form of least positive degree $e$. Then $[K(z):K(u)]=e$, since $a_1(Z)-u\,a_2(Z)$ is primitive and linear in $u$. Clear denominators in the monic minimal polynomial of $z$ over $A$ to obtain a polynomial $G(z,Z)$ over $K[z]$, primitive in $Z$. By Gauss's lemma it divides $a_1(Z)a_2(z)-a_2(Z)a_1(z)$. Some ratio of a coefficient of $G$ to its leading coefficient is a nonconstant element of $A$, since otherwise $z$ would be algebraic over $K$. Hence $\deg_z G\ge e$, which forces the complementary factor into $K[Z]$, and this factor is constant because a root would be a common zero of $a_1$ and $a_2$. Thus $[K(z):A]=e$, and $u$ generates $A$. Apply this to $F\subseteq F_i$ when $F_i$ is rational, enumerating common elements $\gamma$ until $[E:K(\gamma)]=nP$.
\end{proof}

\subsection{Computing the common field}\label{sec:computing-field}

A decision for the geometric classes turns the search for a common function into a terminating computation of the whole intersection.

\begin{theorem}\label{thm:computing-field}
For the jointly presented inputs of Theorem~\ref{thm:common-field} there is an algorithm, valid also for wildly ramified maps, that computes the common field $F$. Its output is $K$ when $F=K$. When $F\ne K$, the output consists of the two indices in \eqref{eq:indices}, an element $u\in F$ transcendental over $K$, a finite extension table for $F/K(u)$, and rational expressions for the inclusions on $X$ and on every target. If a rational target is given with a coordinate, the algorithm also computes a generator of $F$ over $K$ and the corresponding outer expressions.
\end{theorem}

\begin{proof}
We need explicit arithmetic in finite extensions of function fields and tests on geometric points. We describe the computations and explain why each search terminates.

\begin{romanlist}
\item\label{item:basis} We work on nonempty affine charts with the defining prime ideals of the integral charts, since arbitrary equations for the geometric supports need not generate these prime ideals. Identities of functions are tested by clearing denominators and checking ideal membership, or by Lemma~\ref{lem:elimination} on a dense open, since the curves are geometrically integral.

Suppose that nonconstant rational functions $z_i$ on a curve specify a finite inclusion. To find a basis over the subfield they generate, adjoin the graph equations $Z_i=z_i$, clearing denominators and inverting their product with an auxiliary variable. The coordinate ring of the graph is a localization of a domain, and elimination of the curve variables gives the relations among the $Z_i$. Over the fraction field of the resulting image ring, the same graph equations define the generic fibre algebra. This algebra is a finitely generated domain, algebraic over the base field, hence a field, and so it is the whole finite extension. The standard monomials form a basis, in which inverses are found by solving multiplication systems.

These computations use polynomial division with a block elimination order. Each nonzero remainder of a pair polynomial that we adjoin strictly enlarges the ideal of leading monomials, so the ascending chain condition gives termination. For the Gr\"obner basis criterion, consider a representation of an element of the ideal whose largest monomial among the summands is as small as possible. A cancellation at that monomial is a sum of pair cancellations there, and reducing the pair polynomials would replace them by terms with smaller monomials, contrary to minimality. This proves the criterion and the standard monomial rule. The elimination rule follows because a leading monomial free of the eliminated variables is divisible only by leading monomials of basis elements free of those variables. In particular we obtain the degrees without prior degree information and without factorization over an unspecified function field.

\item\label{item:separable-degrees} The basis of~\ref{item:basis} gives the total degrees. The separable degrees are the maximal geometric fibre counts, which are computable by Lemma~\ref{lem:elimination}. Indeed, over $k$ the purely inseparable part is bijective on geometric points, and for the separable factor finite flatness bounds the counts by the degree, with equality on the étale open. The indices persist by Theorem~\ref{thm:common-field}, so the quotient of the two degrees is $P_i$.

For each generator of the image field we search, among rational functions over compatible finite extensions, for its $P_i$-th root. The existence proved in Theorem~\ref{thm:common-field} and the identity test of~\ref{item:basis} ensure termination. These roots generate the function field of the inverse Frobenius twist of the geometric target. Taking $P_i$-th roots of the coefficients of its equations and using the rooted coordinates gives this field, since powering recovers the original relations and generators. The maps from $X_k$ extend by smoothness and properness. Regular formulas on finite chart covers are found and checked with the certificates of Section~\ref{sec:bounded-radius}, item~\ref{item:models}. The resulting maps have the separable degrees just computed and induce separable extensions of function fields.

The differential criterion used here holds in positive characteristic for the following reason. A smooth curve over perfect constants has a separating parameter $z$, for instance a local parameter with nonzero differential. Comparing degrees over $k(z^p)$ gives $[M:M^p]=p$, and the basis $1,z,\dots,z^{p-1}$ shows that the differential has kernel $M^p$. A function with nonzero differential is separating, by the exact sequence of differentials and the separability criterion for finite extensions.

\item\label{item:self-fibres} For each separable map we use the whole reduced self-fibre relation. Before reduction both projections are finite flat by base change and generically étale. Every component dominates both factors, by Lemma~\ref{lem:path-spaces} applied to the two legs through the target. We split and normalize all geometric components with these certificates. Both legs of each normalization are finite, nonconstant and separable, since their generic extensions are factors of a finite étale algebra. Together the components realize all geometric pairs, including those over branch points.

We carry out these searches over one enlarged table, retaining the embedding of $K$ and using the new total degree as in Section~\ref{sec:bounded-radius}, item~\ref{item:tables}. The result is a pure one-label input to Theorem~\ref{thm:decision}. Here the purely inseparable maps occur on the targets of the original maps, so removing them preserves every geometric step.

\item\label{item:decide} Theorem~\ref{thm:decision} now distinguishes the two cases. If the generic class is infinite, then $F=K$ by Theorem~\ref{thm:common-field}. If it is finite, its cardinality $n$ is the maximal fibre count of the reduced relation, by Lemma~\ref{lem:class-curve}, and equals the degree of the separable class map. Theorem~\ref{thm:common-field} then guarantees that the search for $u$ over the original field $K$ terminates. Applying~\ref{item:basis} over $K(u)$ and intersecting the subspaces as in the proof of Theorem~\ref{thm:common-field}, we obtain a basis of $F$, in which we compute the unit and the multiplication table. The expressions retained for each set of generators give the inclusions into the pullback fields. For a rational target, the generator search terminates by the minimal-degree argument in that proof.
\end{romanlist}
\end{proof}

The auxiliary geometric computations below also use Galois closures. A Galois closure of a known separable map of degree $e$ is found by taking the closure of the open locus of ordered $e$-tuples of distinct points in its fibre power and normalizing one dominating component. Generically such a tuple lists all conjugates, and its residue field is the splitting field. The permutations preserving this component induce exactly the deck group, by the action on that list. A nontrivial automorphism has a finite fixed set, by separatedness and integrality. Its fixed points and their stabilizers are accessible by the chart tests and by enumeration over finite extensions, with completeness certified by elimination, so tameness can be tested. When a finite extension of a presented rational function field is used to hold the solutions of zero-dimensional separable equations, we use the table search of item~\ref{item:tables} after appending further independent variables, enumerating tuples and checking completeness and all identifications by elimination. These are the splitting operations used below.

\section{Stopping principles and polynomial composites}\label{sec:stopping-composites}

This section gives two decision procedures that avoid the general estimates for wild ramification, and applies them to polynomial and rational composites.

\subsection{Two unconditional stopping principles}\label{sec:stopping}

We work with a symmetric list of separable moves on one smooth projective connected curve $X$ of genus $g$ over $k$. Replace the moves by their distinct oriented off-diagonal images, normalized. Let $d\ge2$ bound the sum of their first degrees, and let $R$ bound the sum of the degrees of the differents of \emph{both} projections over these images, computed as in Lemma~\ref{lem:parameters}. If the system is finite, the normal closure of the separable class map has a curve $Y$ and a group $G$ acting faithfully and transitively on the $n$ embeddings, marked by the inclusion $v$. The moves form a connected simple graph of valency at most $d$. An ordered edge $(y,y')$ has field $k(Y)^{G_y\cap G_{y'}}$, the compositum of the two vertex fields, so its orbit is exactly one of the images counted in $R$ (Lemma~\ref{lem:normal-closure}). For a partition into the orbits of a normal subgroup, take the \emph{full} kernel $D$ on blocks, $W=Y/D$ and $J=G/D$, and write $m$ for the number of blocks, $h$ for the order of a vertex stabilizer in $J$, and $\ell=1+\lfloor\log_2 h\rfloor$. Lemma~\ref{lem:path-comparison} gives
\begin{equation}\label{eq:fibre-comparison}
 n\delta\le 2g-2+\tfrac12R\ell(\ell-1),\qquad \delta=\frac{2g(W)-2}{|J|},
\end{equation}
with the \emph{original} $n$ on the left. A bound $N$ on $n$, valid if the system is finite, gives a stopping test, namely a search of the generic ball of radius $N$. In a connected graph with more than $N$ vertices this ball has at least $N+1$ vertices. Otherwise the generic lists have stabilized, giving $n$ and the stable relation. Without such a bound, an overflow rejects only the proposed bound.

\begin{lemma}\label{lem:crossing-data}
Suppose that the geometric root and the set of moves carry the coefficient action over a presented field of degree $a$ over its prime rational function field. There is an effective $T=T_\chi(a,d)$, where $\chi=\Char K$, such that, when the generic class is finite with $n>T$, the above partition can be chosen with $m>T$, $g(W)\ge2$, and $1\ne A=S^\kappa\triangleleft J$ for a finite simple group $S$, with at most $T$ orbits of $A$. Moreover, one can compute $\bar h$ from $d$ and $T$ such that
\begin{equation}\label{eq:stopping-alternative}
 n\le (256T(2+2g+R))^{4/3}\qquad\text{or}\qquad h\le\bar h.
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemmas~\ref{lem:crossing-quotient} and~\ref{lem:stabilizer-alternative} with $g$ and $R$ in place of $\bar g$ and $\bar R$. Their proofs use only the descent of the whole set of moves over the perfect closure for the marked action. The cutoff $b_d$ used there is the one defined before Theorem~\ref{thm:stabilizer} and made explicit in \eqref{eq:cutoff}.
\end{proof}

\begin{theorem}\label{thm:stopping-tests}
For presented separable root data one can decide each of the following conditions.
\begin{arabiclist}
\item\label{item:tame-test} In characteristic zero, the system is finite. In positive characteristic, the system is finite and the normal closure is tame.
\item\label{item:small-class-test} In any characteristic, the system is finite and has a geometric class of size at most a supplied integer $r\ge1$.
\end{arabiclist}
In particular, by~\ref{item:small-class-test}, knowledge of one finite class suffices to decide finiteness.
\end{theorem}

\begin{proof}
In the first case $W\to W/J$ is tame. If $g(W)\ge2$, the tame Riemann--Hurwitz formula gives $\delta=2g(W/J)-2+\sum_j(1-1/e_j)>0$, with branch indices $e_j$, and so $\delta\ge1/42$. For positive base genus the positive values are at least $1/2$. On the sphere, five or more branch points give at least $1/2$, and four give at least $1/6$ if positive. For three indices $e_1\le e_2\le e_3$ the positive values of $1-\sum_j1/e_j$ are at least $1/12$ if $e_1\ge3$, and at least $1/20$ if $e_1=2$, $e_2\ge4$. For $(2,3,e_3)$ the value $1/6-1/e_3$ is positive only for $e_3\ge7$, and then at least $1/42$. For $e_1=e_2=2$ it is negative. Put $\ell_{\bar h}=1+\lfloor\log_2\bar h\rfloor$. By \eqref{eq:fibre-comparison} and Lemma~\ref{lem:crossing-data}, the ceiling of the maximum of $T$, the first bound in \eqref{eq:stopping-alternative} and $42(2g+R\ell_{\bar h}^2)$ is a stopping bound. After stabilization we test tameness, recovering the class field as the equalizer, or from the coefficients of generic fibre polynomials as in the next paragraph, or, for the fibre inputs of Theorem~\ref{thm:common-field}, as the computed intersection $\bigcap_i L_i$, and testing inertia orders in the normal closure by finite function-field operations. Overflow means that the system is infinite or its normal closure wild, so condition~\ref{item:tame-test} fails.

For the coefficient construction, let $w_1,\dots,w_\mu$ generate $M/k$, and take the product of $Z_0-\sum_j Z_j\,\sigma(w_j)$ over the embeddings $\sigma$ in the generic class, with indeterminates $Z_0,\dots,Z_\mu$. Its coefficients are invariant under the group of the normal closure, hence in the class field, and over the field $L'$ that they generate the product is separable in $Z_0$, its factors being distinct. Each $w_j$ also satisfies a separable polynomial over $L'$. To see this, specialize to the $j$-th coordinate and take the product over the distinct values, including the coefficients of these further orbit polynomials in $L'$ from the outset. All the products are computable by finite separable splitting and equality. Thus $M/L'$ is finite separable, and by the product identity every $L'$-embedding maps the tuple $(w_j)$ into the listed class. Hence $[M:L']\le n$, and $L'$ is exactly the class field.

For the second test, at a small class an inertia group $I$ on $Y$ has at most $r$ orbits on the $n$ vertices, since the points over a value on $Y/G_v$ correspond to the $I$-orbits on $G/G_v$. Its image $I'$ on the $m$ blocks therefore has an orbit of size at least $m/r$, and $[J:I']\le rh$. The inertia group $I$, and hence its image $I'$, is solvable. In a uniformizer the linear term gives a cyclic image, and the kernel, trivial in characteristic zero and a $p$-group otherwise, has a finite filtration with additive successive quotients given by the first higher coefficients. If $S$ is nonabelian, the core of $I'$ meets $A$ trivially, since a solvable normal subgroup projects to solvable normal subgroups of the simple factors of $A$. When $h\le\bar h$, the coset action on $J/I'$ thus gives $|A|\le(r\bar h)!$, and since $[J:A]\le T\bar h$ we get $|J|\le T\bar h(r\bar h)!$.

If $A$ is elementary abelian of exponent different from the characteristic, the tame estimate applied to $W\to W/A$ gives $\delta\ge1/(42T\bar h)$. For exponent $p=\chi>0$, choose orbit representatives for $A$, and for each neighbour of each representative choose one element of $A$ carrying the appropriate representative to it. These at most $dT$ labels generate a subgroup whose orbits of the representatives exhaust the graph, being closed under neighbours. Thus $m\le Tp^{dT}$ and $|J|\le\bar hTp^{dT}$. As $g(W)\ge2$, a bound on $|J|$ suffices. Hence one may replace $42$ in the preceding stopping bound by $T\bar h\max(42,(r\bar h)!,p^{dT})$, omitting the last term in characteristic zero. After stabilization, the existence of a class of size at most $r$ is a constructible test on the finite relation, excluding $r+1$ distinct endpoints at a point. This decides condition~\ref{item:small-class-test}.
\end{proof}

Rooting a connected finite labelled diagram by full words as in Lemma~\ref{lem:root} reduces it to one symmetric root, and if $N$ bounds the root classes, then $N\sum_i\deg_1\mathcal T_i$ bounds the block classes, where $\mathcal T_i$ are the chosen full path relations from the root to the labels, including the identity. The coefficient degree in Lemma~\ref{lem:crossing-data} is taken \emph{after} any necessary enlargement. For the self-fibre data of Theorem~\ref{thm:common-field} none is needed when the whole set of moves is coefficient-stable.

\subsection{A uniform bound from a singleton class for fibre moves}\label{sec:singleton}

A common singleton fibre gives an inertia group transitive on the generic class, and this action removes the arithmetic degree from the bound.

\begin{theorem}\label{thm:singleton}
In the setting of Theorem~\ref{thm:common-field}, suppose that some geometric point is the whole of its fibre under each $f_i$. In characteristic $p>0$ one can compute an upper bound for $n$, valid if the system is finite, from $p$, $g$, $d$, $R$ and the input degrees alone. The bound is independent of the field.
\end{theorem}

The proof uses neither the arithmetic threshold of Lemma~\ref{lem:crossing-data} nor Theorem~\ref{thm:decision} in the wild case.

\begin{proof}
We work geometrically and assume finiteness. Put $\nu_i=[M:L_i]$ and $\nu_f=\lcm_i\deg f_i$, so that $\nu_i\mid\deg f_i$. In the normal closure write $H_0=G_v$ and $G_i=\Gal(k(Y)/L_i)$. The moves at $v$ join it to the cosets in $G_i/H_0$. At the common singleton the inertia group $I$ acts transitively on $G/H_0$, since the class is the whole fibre of $q$. Let $I_0=I\cap H_0$ and $I_i=I\cap G_i$. Transitivity gives $G_i=I_iH_0$, so $[I_i:I_0]=\nu_i$. Moreover $I=\langle I_i\rangle$, since the $i$-neighbours of a vertex $\alpha v$ with $\alpha\in I$ are the vertices $\alpha I_iv$, the graph is connected, and $I_0\le I_i$.

Let $I_{\rm w}\triangleleft I$ be the wild inertia group, the kernel of the linear term, and let $\pi\colon I\to I/I_{\rm w}$ be the cyclic quotient of order prime to $p$. The number of $I_{\rm w}$-orbits on $G/H_0$ is
\begin{equation}\label{eq:wild-orbits}
 [I:I_{\rm w}I_0]=[\pi I:\pi I_0]=\lcm_i[\pi I_i:\pi I_0]\mid\nu_f.
\end{equation}
Indeed, the subgroups $\pi I_i$ generate the cyclic group $\pi I$, and $[\pi I_i:\pi I_0]$ divides $\nu_i$. In particular $n=[I:I_0]$ divides $\nu_f$ times a power of $p$.

Every prime divisor of $|H_0|$ is at most $d$, because the kernels fixing successive balls have subquotients in products of permutation groups of neighbours and end at the identity. All prime divisors of $|G|=n|H_0|$ are therefore at most $\max(d,\nu_f,p)$. The cutoff $b_*\coloneqq b_{\max(d,\nu_f,p)}$, defined before Theorem~\ref{thm:stabilizer}, made explicit in \eqref{eq:cutoff}, bounds the nonabelian composition factors of $G$, and since $b_*\ge\max(d,\nu_f,p)$ it bounds the cyclic ones as well. Set
\[
 T_0=\nu_f\max(24,p^{d\nu_f}),\qquad m_0=T_0\,b_*^{\,b_*^{dT_0}}.
\]
If $n>T_0$, apply the group construction of Proposition~\ref{prop:crossing} to the geometric group with threshold $T_0$. At the first crossing $m>T_0$, the normal power $A=S^\kappa$ has at most $T_0$ orbits, and $|S|\le b_*$. The representative-and-neighbour argument in the proof of Theorem~\ref{thm:stopping-tests} gives, for any subgroup with $t$ orbits, normal or not, at most $dt$ elements generating a subgroup transitive on each of those orbits. For $A$ these elements have at most $b_*^{dT_0}$ distinct columns of entries in the simple coordinates, and equal columns remain equal in every word. Keeping one coordinate of each kind embeds the generated subgroup into a product of at most $b_*^{dT_0}$ copies of $S$, which proves $m\le m_0$.

The image of $I_{\rm w}$ in $J$ fixes the image in $W$ of the chosen point of $Y$, and by \eqref{eq:wild-orbits} it has at most $\nu_f$ orbits on the blocks. If $g(W)=1$, the automorphism group of $W$ fixing this point as origin has order at most $24$ \cite[III.10.1 and Appendix~A]{S}. If $g(W)=0$, put the fixed point at infinity. A finite $p$-group of affine maps has trivial multipliers, so it is elementary abelian, and the at most $d\nu_f$ neighbour labels for its action generate a subgroup of order at most $p^{d\nu_f}$ that is transitive on each orbit. Either genus would give $m\le T_0$, which is impossible. Hence $g(W)\ge2$, and $|J|\le m_0!$ by faithfulness on the blocks. With $\ell_0=1+\lfloor\log_2(m_0!)\rfloor$, \eqref{eq:fibre-comparison} gives the bound
\begin{equation}\label{eq:singleton-bound}
 N=\max\{T_0,\ m_0!\,(2g+R\ell_0^2)\}.
\end{equation}
In characteristic zero the linear term embeds $I$ in the multiplicative group, and \eqref{eq:wild-orbits} directly gives $n\mid\nu_f$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:polynomial}]
The point at infinity satisfies the hypothesis of Theorem~\ref{thm:singleton}, and the field $k(Q)\subseteq k(x)$ is rational, by the argument for rational generators in the proof of Theorem~\ref{thm:common-field}. Choose a coordinate on $Q$ with a simple pole only at $q(\infty)$. Its pullback is a polynomial of degree $n$, whose $P$-th power lies in every $k(f_i)$. By B\'ezout, a reduced outer denominator remains coprime to the outer numerator after substitution, so a polynomial value requires a constant denominator. After normalizing the leading coefficient and the constant term, we therefore have a geometric solution of
\[
 x^{d_*}+\sum_{j=1}^{d_*-1}c_jx^j
   =\sum_{j=0}^{\lfloor d_*/\deg f_i\rfloor} a_{ij} f_i(x)^j \qquad(1\le i\le s).
\]
This is one linear system over $K$, so it has a solution $\gamma$ over $K$ since ranks persist, and $\deg\gamma=d_*=nP$ forces $F=K(\gamma)$ by \eqref{eq:indices}. The same B\'ezout argument gives $K[x]\cap K(\gamma)=K[\gamma]$, and an element of $K[\gamma]$ of degree $d_*$ is affine linear in $\gamma$, which proves uniqueness.

For an explicit field-independent choice take $g=0$, $d=\max(2,\sum_i\deg f_i)$ and $R=4\sum_i(\deg f_i)^2$. Indeed, an integral move image in $\mathbb P^1\times\mathbb P^1$ with projection degrees $c_1,c_2$ has normalization of genus at most $(c_1-1)(c_2-1)$. The exact sequence for its divisor gives arithmetic genus $(c_1-1)(c_2-1)$, since $\chi(\mathcal O(u_1,u_2))=(u_1+1)(u_2+1)$, and normalization subtracts a nonnegative singularity length. By Riemann--Hurwitz the two differents therefore sum to at most $4(c_1-1)(c_2-1)-4+2c_1+2c_2\le4c_1c_2$. In each self-fibre product both sums of projection degrees are at most $\deg f_i$, by counting generic fibres, and summing the products $c_1c_2$ gives $R$. Consequently $d_*\le N\max_i\deg f_i$ in positive characteristic, with $N$ as in \eqref{eq:singleton-bound}. In characteristic zero $d_*=\nu_f$ whenever a common composite exists, since $d_*=n$ divides $\nu_f$ and each input degree divides $d_*$. Without geometric operations we test the displayed systems in increasing degree up to the bound. With $n$ and $P$ in hand only one system is needed. For $x^2$ and $x^2+x$ in characteristic two, the geometric class is a translation pair but $P=2$, and the generator is $x^4+x^2$.
\end{proof}

Beals, Wetherell and Zieve \cite[\S4, pp.~9--10, before Proposition~4.3 and Example~4.4]{BWZ} ask about boundedness for a fixed field and for a fixed characteristic. For pairs, their Theorems~2.1, 3.1 and~4.1 and Corollary~3.2 give descent, describe the common algebra and field, and express the least degree in characteristic $p>0$ as $\lcm(n_1,n_2)$ times a power of $p$. Their test in characteristic zero already terminates.

For each fixed prime $p$ and degrees $n_1,n_2>1$, we can compute the supremum $\mathfrak n(n_1,n_2,p)$ of the least degrees over all pairs of those degrees admitting a common composite over fields of characteristic $p$. For each candidate degree up to the bound of Corollary~\ref{cor:polynomial}, require nonzero leading coefficients for the inputs, and impose the rank conditions for existence at the candidate degree and for nonexistence at every smaller positive degree. These are Boolean combinations of polynomial conditions over $\mathbb F_p$. Since ranks persist, existence over some field is equivalent to existence over an algebraically closed field. Writing them as a disjunction of conjunctions and encoding inequations by inverse variables, we test each conjunction for solvability by checking properness of its ideal with Gr\"obner bases and the Nullstellensatz. The largest feasible degree is the supremum, and monomials show that the set is nonempty. For a fixed finite field one may instead enumerate the inputs directly. In particular, the unbounded indices in \cite[Example~4.4]{BWZ} cannot all occur as least degrees for pairs of degrees two and three in characteristic three.

\subsection{Rational composites and two-target intersections}\label{sec:rational}

For rational targets the field computation gives a generator together with expressions in the inputs.

\begin{corollary}\label{cor:rational-composites}
On the presented inputs in either characteristic, the full common field, all inclusions and the finite indices in \eqref{eq:indices} are computable, with $K$ returned in the negative case. For rational functions on a line this decides common rational composition with no restriction on poles, and returns a rational generator of least degree and the outer functions. A supplied small class can instead be used with the bounds of Theorems~\ref{thm:stopping-tests} and~\ref{thm:singleton}.
\end{corollary}

\begin{proof}
Use Theorems~\ref{thm:common-field} and~\ref{thm:computing-field}, including the reduction to separable fibres. The degree of any nonconstant rational common element on the line is a multiple of $[E:F]$, with equality precisely for a generator. For two complex algebraic models whose pullback fields generate the source field, this also tests both questions of Pakovich \cite[\S1, (1), (2), (6)]{P}: nontriviality of the intersection, and equality of its finite index with the product of the two degrees. We compare the computed integers, and extension of constants is justified by Theorem~\ref{thm:common-field}. The compositum hypothesis there can itself be checked by closing the span of the joint generators over one target field in $E$.
\end{proof}

\section{Two coordinates}\label{sec:two-coordinates}

We apply the computation of common fields to separation of variables modulo a plane curve, to pair orbits on such a curve, and to walks on the generic level of a Laurent polynomial.

\subsection{Separation of variables and pair orbits}\label{sec:separation}

As in the Introduction, $C$ is algebraically closed of characteristic zero, $K_0\subseteq C$ is a presented field, and $\Psi\in K_0[X,Y]$ is absolutely irreducible and involves both variables. Let $Z$ be the normalization of the closure of $\{\Psi=0\}$ in $\mathbb P^1\times\mathbb P^1$, with coordinate maps $x,y$. The normalized model over $K_0$ is geometrically integral and smooth, since $\Psi$ is absolutely irreducible and $K_0$ is perfect. Put
\[
 R_\Psi=C[X,Y]_{(\Psi)},\qquad V=C(X)+C(Y),\qquad F=C(x)\cap C(y)\subset C(Z).
\]
The pairs $(u,v)$ of univariate rational functions with $u(X)-v(Y)\in\Psi R_\Psi$ form a field $\mathcal F(\Psi)$. We call a polynomial of the form $a(X)d(Y)-b(X)c(Y)$ near-separated. Buchacher \cite[Definition~2]{B1} uses the name for the narrower reduced form $f_{\rm n}(X)g_{\rm d}(Y)-g_{\rm n}(Y)f_{\rm d}(X)$. We address Problems~1--3 in \cite[\S3]{B1}.

\begin{theorem}\label{thm:separation}
On these inputs there are total algorithms for the homogeneous local-ideal problem (describing $I\cap V$ for the ideals $I$ of $R_\Psi$), for the generator problem for $\mathcal F(\Psi)$, and for the nonzero minimal near-separated multiple problem. The outputs describe the solutions over $C$.
\end{theorem}

\begin{proof}
No univariate denominator is divisible by $\Psi$, so $V\subset R_\Psi$. The residue field is $C(Z)$, and both univariate fields inject into it. The common residue $u(x)=v(y)$ identifies $\mathcal F(\Psi)$ with $F$. We apply Corollary~\ref{cor:rational-composites} over $K_0$ and extend constants. If $F=C$, the field of pairs consists of the diagonal constants, so a constant pair generates it over $C$ and $\Psi R_\Psi\cap V=0$. If $F\ne C$, we obtain a generating pair $(\theta_1,\theta_2)$. All pairs are then $(\phi(\theta_1),\phi(\theta_2))$ with $\phi\in C(T)$, and their differences describe $\Psi R_\Psi\cap V$. The other ideals of the discrete valuation ring are the whole ring, giving $V$, and the zero ideal and $\Psi^jR_\Psi$ with $j\ge2$, giving zero. For the latter it suffices to treat $\Psi^2R_\Psi\supseteq\Psi^jR_\Psi$. Differentiating in $X$ a difference in $\Psi^2R_\Psi$ gives $u'(X)\in\Psi R_\Psi$, hence $u'=0$ by injectivity, and similarly $v'=0$. In characteristic zero both are constants, and they agree because a nonzero constant is a unit. The ideal can be given by its exponent or by finitely many generators, through their minimum valuation.

In reduced form write $\theta_1=\theta_1^{\rm n}(X)/\theta_1^{\rm d}(X)$, $\theta_2=\theta_2^{\rm n}(Y)/\theta_2^{\rm d}(Y)$, and put
\[
 \mathcal S=\theta_1^{\rm n}(X)\theta_2^{\rm d}(Y)-\theta_1^{\rm d}(X)\theta_2^{\rm n}(Y).
\]
It is nonzero for a nonconstant generator and divisible by $\Psi$. A nonzero near-separated multiple of $\Psi$ gives on $Z$ an agreeing nonconstant pair of quotients, hence one $\phi$. Homogenize the reduced numerator and denominator of $\phi$ to forms $\phi^{\rm n},\phi^{\rm d}$ in $(T_0,T_1)$ of the same degree. They have no common projective zero, so their substitutions in each reduced pair remain coprime. The determinant $\phi^{\rm n}(T_0,T_1)\phi^{\rm d}(T_0',T_1')-\phi^{\rm d}(T_0,T_1)\phi^{\rm n}(T_0',T_1')$ vanishes on proportional vectors, whose locus has the irreducible equation $T_0T_1'-T_1T_0'$, so it is divisible by this equation. Substitution proves that $\mathcal S$ divides every such multiple, up to scalars. If $F=C$ there is \emph{no nonzero} such multiple. An irreducible univariate input to Problem~3 is itself near-separated, using zero on the other side. This removes the nontriviality promise used in \cite{B1}, \S\S5.2--5.3, Algorithm~2 and Theorem~2, without assuming the plane curve rational.
\end{proof}

The next consequence gives a partial answer to Problem~1 in \cite[\S3]{B2}.

\begin{corollary}\label{cor:residues}
For jointly presented $\varrho\in C(X,Y)$, membership in $R_\Psi$ is decidable. If $\varrho\notin R_\Psi$, then $(\varrho+\Psi R_\Psi)\cap V$ is empty. If $\varrho\in R_\Psi$ has residue $\varrho(x,y)=0$, this intersection is the homogeneous space $\Psi R_\Psi\cap V$ of Theorem~\ref{thm:separation}. When $F\ne C$, one can decide emptiness for every residue and, in the nonempty case, compute $v_0$ such that
\[
 (\varrho+\Psi R_\Psi)\cap V=v_0+(\Psi R_\Psi\cap V).
\]
This includes the case of \cite[\S5.1, Algorithm~2]{B2}.
\end{corollary}

\begin{proof}
The valuation at $\Psi$ determines membership in $R_\Psi$. Since $V$ and $\Psi R_\Psi$ lie in $R_\Psi$, a representative outside $R_\Psi$ cannot acquire a separated expression. Inside $R_\Psi$ the only condition is equality of residues, and a zero residue gives the homogeneous problem.

For $F\ne C$ the fields $C(x)$ and $C(y)$ are finite-dimensional subspaces of $C(Z)$ over $F$, so the residue equation
\[
 u(x)-v(y)=\varrho(x,y)
\]
is linear over $F$. In one $F$-basis of $C(Z)$, take as columns the coordinates of a basis of $C(x)$ and the negatives of the coordinates of a basis of $C(y)$. The image of the resulting matrix consists of the attainable residues, and consistency is a rank condition, computable in the joint presentation before extending constants because the tensor argument in the proof of Theorem~\ref{thm:common-field} preserves bases. Lifting one solution by the two univariate injections gives $v_0=u(X)-v(Y)$. The pairs in the kernel have a common residue, so their differences form the space of Theorem~\ref{thm:separation}. For $F=C$ the two subfields are infinite-dimensional over $F$, so this argument needs a nonconstant intersection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair-orbits}]
Each pair path lifts to $Z$ from any preimage, and each step upstairs projects to an allowed step. Thus every pair orbit is the image of one whole class on $Z$, including over singularities, and a finite pair orbit comes from a finite class since normalization has finite fibres. In the finite generic case, Theorem~\ref{thm:common-field} bounds every class by $n=[C(Z):F]$, and avoiding the finitely many branch values of $q$ and the images under $q$ of preimages of singularities gives $n$ distinct pairs.

In the infinite generic case, at most $\deg\Diff(x)+\deg\Diff(y)$ classes on $Z$ meet a ramified point, since each ramified point contributes at least one. Any other finite class $U$ is saturated under both maps with all multiplicities one, so
\[
 [U]=x^*[x(U)]=y^*[y(U)],
\]
where brackets denote sums of distinct points. If $U,U'$ were two such classes, $|U'|[U]-|U|[U']$ would be a nonzero divisor pulled back from degree-zero divisors on both lines, because degrees multiply under pullback. Both are principal, divisors of quotients of products of linear forms, and the two pullback functions have the same divisor, so they differ by a scalar on the projective integral curve. This gives a nonconstant common element, a contradiction.
\end{proof}

Theorem~\ref{thm:pair-orbits} proves the finite-orbit assertion of \cite[\S6, p.~15, Conjecture~2]{B2}, distinct from the multiplicity conjecture with the same number in \S5.2 of that work. The genus estimate in the proof of Corollary~\ref{cor:polynomial} bounds this number in terms of the bidegrees. Buchacher assumes normality of the embedded correspondence in \cite[\S\S3--5, Theorems~1--2]{B3}, and lifting paths to the normalization removes this assumption.

When $F\ne C$, every pair orbit has size at most $n$. In particular the orbit of the pairs with first coordinate $\infty$ is finite, as asked in \cite[\S6, Problem~4 and Definition~4]{B1}. For \cite[\S6, Problems~2--4]{B2}, every specified root has finite orbit and there is no cycle-free infinite path, even before requiring the first move to preserve the first coordinate and paths to avoid the prescribed finite set, including at the starting point. The same estimate gives the size bound asked for in \cite[\S5, Problem~1]{B3} in this case.

When $F=C$, the bound concerns the number of finite orbits, not their sizes. Breadth-first search from a jointly presented point terminates whenever its orbit is finite, but the count gives no stopping criterion for an infinite orbit, whether the starting point is specified separately or by the coordinate at infinity, and leaves the constrained path question open. The orbit at infinity can differ from the generic orbit. For $a\ne0,1$ put
\[
 \Psi_a=(Y-X)(aX-Y)-(a-1)^2.
\]
The curve is an irreducible hyperbola, since the linear factors are independent, parametrized by $X=z+1/z$, $Y=z+a/z$ with inverse $z=(aX-Y)/(a-1)$. Both projections have poles exactly at $z=0,\infty$, so the only pair over first coordinate $\infty$ is $(\infty,\infty)$, and its orbit is a singleton. Yet the fibre involutions $z\mapsto1/z,a/z$ compose to multiplication by $a$. For $a=2$ the generic orbit is infinite. If $a$ has finite order $m_a$, the generic orbit has the $2m_a$ distinct values $a^jz,a^j/z$, and $z^{m_a}+z^{-m_a}$ generates the common field by its degree. This separates a specified orbit from the generic decision, and transfers the scalar-torsion obstruction of Section~\ref{sec:obstructions} to rational common composites and, in characteristic zero, to homogeneous separation, with $a=1$ answered separately. In the model of Theorem~\ref{thm:opaque} with an element transcendental over the named constants there is thus no uniform terminating test by opaque arithmetic, equality or first-order queries. Neither this nor the fixed coded-field obstruction of Theorem~\ref{thm:coded} is an obstruction for our joint arithmetic presentations.

\subsection{Generic two-dimensional walks}\label{sec:walks}

We apply the intersection theorem to the generic level $\Phi(x,y)=\lambda$ of Theorem~\ref{thm:walks}, keeping the two copies of the coordinate line distinct.

\begin{proof}[Proof of Theorem~\ref{thm:walks}]
Put $K=K_0(\lambda)$. The torus level over $K$ is integral. Eliminating $\lambda$ identifies its ring with the localization of $K_0[X^{\pm1},Y^{\pm1}]$ at the nonzero polynomials in $\Phi$. Its field $E_0=K_0(x,y)$ is finite separable over each of $K(x),K(y)$, since both variables occur and the characteristic is zero. Close it in the product of two \emph{labelled} projective lines, without spurious components from clearing denominators, and normalize \emph{every} geometric component. Each dominates both lines. A vertical component would give a nonzero $u\in\overline K$ with $\Phi(u,Y)=\lambda$ identically. A coefficient of some $Y^j$, $j\ne0$, is a nonzero Laurent polynomial vanishing at $u$, so $u$ is algebraic over $K_0$, and then so is $\lambda$. Horizontal components are excluded likewise. Thus the projections on the normalizations are finite separable.

Treat pairs as edges between their labelled coordinates, ignoring repetitions from normalization. From a generic vertex over $\overline K$ every incident point and opposite vertex remains generic by finiteness and dominance, so the reachable edges are actual torus solutions. A zero coordinate cannot occur, even if evaluation allowed it, since $\Phi(u,0)=\lambda$ is impossible at a generic $u$. Pair moves are adjacency of edges, and every edge of the connected vertex component is reached along a vertex path to one of its endpoints.

Root on the $X$-line, the moves of the root relation being the two-step moves through a common $Y$-vertex, since every returning path has even length and decomposes into such moves. The initial $x$ is geometric generic, so by finite valencies its class is finite exactly when the pair orbit is finite. Theorem~\ref{thm:stopping-tests} applies over $K$ because the entire set of move images is coefficient-stable, whether or not the level splits. For a finite orbit, breadth-first search solves the two fixed-coordinate equations in finite extensions of $E_0$ and compares coordinates exactly. No additional values arise over $\mathbb C$, since every next value is algebraic over the previous ones and $E_0$, hence lies in the relative algebraic closure of $E_0$.

Apply the embedding argument in the proof of Theorem~\ref{thm:common-field}, which needs no geometric integrality, to $E_0/K$ and $K(x),K(y)$, not to one geometric component. A reached pair $(u,v)$ defines a $K$-embedding because $u,\lambda$ are independent over $K_0$ and $\lambda=\Phi(u,v)$, making $u,v$ independent over $K_0$. Conversely, agreement on the two fields gives exactly the two moves. This works over $\mathbb C$ too, since genericity over $\overline{\mathbb C(\lambda)}$ also propagates along the finite projections. Neither rational coordinate field has additional algebraic constants over its base. Thus in the finite case both indices count pairs, and in the infinite case the intersection is $\mathbb C(\lambda)$, since a nonconstant common element would make the component finite. Enumerate agreeing expressions over $K$ until their common value $\gamma$ has index $|\mathcal O|$ in $E_0$, which terminates by the rational-generator assertion of Theorem~\ref{thm:common-field}. The finite index persists on tensoring over \emph{$K_0$} with $\mathbb C$ and localizing, since $E_0/K_0$ is purely transcendental. Containment and equality of indices give $\mathbb C(\lambda)(\gamma)=\mathbb C(\lambda)(x)\cap\mathbb C(\lambda)(y)$.
\end{proof}

For instance $(X+Y)^2=\lambda$ splits into $X+Y=\pm(x+y)$. Each line alone gives singleton pair orbits, but the moves to $(x,-2x-y)$ and then to $(3x+2y,-2x-y)$ give an iterated translation. In contrast $(XY)^2$ gives the four independent sign choices.

\begin{corollary}\label{cor:walk-diameter}
With $n_X,n_Y$ the numbers of distinct labelled coordinates on a finite orbit,
\[
 |\mathcal O|\le n_Xn_Y\le\lfloor(n_X+n_Y)^2/4\rfloor,\qquad
 \diam\mathcal O\le n_X+n_Y-2.
\]
There is a computable uniform bound in the support and a bound on $[K_0:\mathbb Q(\mathbf t)]$ for a named transcendence basis $\mathbf t$. There is \emph{no} uniform diameter bound in the support alone for arbitrary positive algebraic weights.
\end{corollary}

\begin{proof}
The pair graph is the line graph of the simple bipartite component. For disjoint edges, a shortest path between their endpoint sets avoids both other endpoints, so it has length at most $n_X+n_Y-3$, and appending the edges adds one line-graph step. Adjacent and equal edges are immediate. The size inequalities count possible pairs and use $(n_X-n_Y)^2\ge0$.

Let $w_X,w_Y$ be the widths of the support in the two exponent directions after adding $(0,0)$. The level has bidegree at most $(w_X,w_Y)$, so a generic $X$ has at most $w_Y$ neighbours, each with at most $w_X$ neighbours in turn. By generic separability and distinct generic endpoints, the first projection degrees of the distinct root move images sum to at most $w_Xw_Y$, and by symmetry so do the second. The genus estimate in the proof of Corollary~\ref{cor:polynomial} gives $R\le4(w_Xw_Y)^2$. Take $d=\max(2,w_Xw_Y)$ and $g=0$ in Theorem~\ref{thm:stopping-tests}, noting that the arithmetic degree does not increase when $\lambda$ is appended to $\mathbf t$. This bounds $n_X$, and $n_Y\le w_Yn_X$. Unweighted integer models thus need no weight-dependent parameter.

For the negative assertion take $m\ge3$, $\eta_m=2\cos(\pi/m)$, $\hat X=X+X^{-1}$, $\hat Y=Y+Y^{-1}$ and
\[
 \Phi_m=\hat X^2+\eta_m\hat X\hat Y+\hat Y^2-4.
\]
The steps are $(\pm2,0),(0,\pm2)$ of weight one and $(\pm1,\pm1)$ of weight $\eta_m>0$. Project first to the pairs $(\hat X,\hat Y)$. There the only nonidentity moves are the involutions $(\hat X,\hat Y)\mapsto(\hat X,-\eta_m\hat X-\hat Y)$ and $(\hat X,\hat Y)\mapsto(-\eta_m\hat Y-\hat X,\hat Y)$. Their product has determinant one and trace $\eta_m^2-2=2\cos(2\pi/m)$, hence order $m$ by its distinct eigenvalues. The generated group has $2m$ elements, rotations and one reflection times a rotation, distinguished by determinant. A generic pair has trivial stabilizer by independence, so its two-regular connected graph is a $2m$-cycle. Each projected pair lifts to four distinct pairs by independent inversions, all joined by moves within that fibre, and every projected move lifts by retaining the unchanged coordinate and choosing a preimage of the changed one. Hence the full orbit has $8m$ pairs and diameter at least $m$, since each step projects to a step or an equality.
\end{proof}

For unweighted two-dimensional models with positive and negative steps in each direction, Bostan, Bousquet-M\'elou and Melczer \cite[\S3.2, Proposition~3.6]{BBM} give a procedure that halts precisely for finite orbits. Bonnet and Hardouin discuss the decision problem and the diameter of the orbit \cite[Definition~3.2 and the end of \S3.1, p.~15]{BH}, relate finiteness to the intersection of the two coordinate fields and to the finiteness of a group in \cite[Theorem~4.3]{BH}, and recover a generator from a finite orbit in \cite[\S4.3, Theorem~4.5 and its application]{BH}. In the finite case of Theorem~\ref{thm:walks}, substituting $\lambda=1/T$ in the two expressions for $\gamma$ passes to the kernel convention of Bonnet and Hardouin. At $T=1/\Phi(x,y)$ the two expressions have the same value $\gamma\notin\mathbb C(\lambda)$, so by \cite[Proposition~4.2]{BH} they form a nonconstant pair of Galois invariants.


\begin{thebibliography}{BWZ}
\bibitem[Atlas]{Atlas} J. H. Conway, R. T. Curtis, S. P. Norton, R. A. Parker and R. A. Wilson, \emph{Atlas of Finite Groups}, Clarendon Press, Oxford, 1985.
\bibitem[B1]{B1} M. Buchacher, \emph{Separating Variables in Bivariate Polynomial Ideals: the Local Case}, arXiv:2404.10377v3 (2025).
\bibitem[B2]{B2} M. Buchacher, \emph{Separated Variables on Plane Algebraic Curves}, arXiv:2411.08584v2 (2025).
\bibitem[B3]{B3} M. Buchacher, \emph{On finite orbits of infinite correspondences}, arXiv:2511.07172v1 (2025).
\bibitem[BBM]{BBM} A. Bostan, M. Bousquet-Mélou and S. Melczer, \emph{Counting walks with large steps in an orthant}, J. Eur. Math. Soc. \textbf{23} (2021), 2221--2297, doi:10.4171/JEMS/1053.
\bibitem[Be]{Be} J. Bellaïche, \emph{On self-correspondences on curves}, Algebra \& Number Theory \textbf{17} (2023), no. 11, 1867--1899, doi:10.2140/ant.2023.17.1867; arXiv:2004.09689.
\bibitem[BH]{BH} P. Bonnet and C. Hardouin, \emph{Galoisian structure of large steps walks in the quadrant}, arXiv:2405.03508v1 (2024).
\bibitem[BWZ]{BWZ} R. M. Beals, J. L. Wetherell and M. E. Zieve, \emph{Polynomials with a common composite}, Israel J. Math. \textbf{174} (2009), 93--117; arXiv:0707.1552v2.
\bibitem[Fa]{Fa} X. Faber, \emph{Finite $p$-irregular subgroups of $\mathrm{PGL}_2(k)$}, arXiv:1112.1999v4 (2024).
\bibitem[GLS]{GLS} D. Gorenstein, R. Lyons and R. Solomon, \emph{The Classification of the Finite Simple Groups}, No. 1, Mathematical Surveys and Monographs 40.1, AMS, 1994.
\bibitem[GM]{GM} M. Geck and G. Malle, \emph{Reductive groups and Steinberg maps}, arXiv:1608.01156v1 (2016).
\bibitem[H]{H} R. Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in Mathematics \textbf{52}, Springer, 1977.
\bibitem[LX]{LX} C. H. Li and B. Xia, \emph{Factorizations of almost simple groups with a solvable factor, and Cayley graphs of solvable groups}, arXiv:1408.0350v3 (2016).
\bibitem[MT]{MT} G. Malle and D. Testerman, \emph{Linear Algebraic Groups and Finite Groups of Lie Type}, Cambridge Studies in Advanced Mathematics \textbf{133}, Cambridge University Press, 2011.
\bibitem[MZ]{MZ} V. D. Mazurov and V. I. Zenkov, \emph{Intersections of Sylow subgroups in finite groups}, in R. T. Curtis and R. A. Wilson (eds.), \emph{The Atlas of Finite Groups: Ten Years On}, Cambridge University Press, 1998, 191--197, doi:10.1017/CBO9780511565830.019.
\bibitem[P]{P} F. Pakovich, \emph{On intersections of function fields}, arXiv:2603.29609v2 (2026).
\bibitem[Pa]{Pa} P. Parent, \emph{Bornes effectives pour la torsion des courbes elliptiques sur les corps de nombres}, arXiv:alg-geom/9611022v1 (1996).
\bibitem[Po]{Po} B. Poonen, \emph{Gonality of modular curves in characteristic $p$}, Math. Res. Lett. \textbf{14} (2007), 691--701; arXiv:math/0601141v2.
\bibitem[S]{S} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, second edition, Graduate Texts in Mathematics \textbf{106}, Springer, 2009.
\bibitem[ST]{ST} V. Stoltenberg-Hansen and J. V. Tucker, \emph{Computing roots of unity in fields}, Bulletin of the London Mathematical Society \textbf{12} (1980), 463--471, doi:10.1112/blms/12.6.463.
\bibitem[Z]{Z} A. V. Zavarnitsine, \emph{Finite simple groups with narrow prime spectrum}, Siberian Electronic Mathematical Reports \textbf{6} (2009), 1--12; arXiv:0810.0568v1.
\end{thebibliography}
\end{document}